\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,graphicx,placeins,enumitem,needspace,xurl}
\usepackage[margin=1in,headheight=14pt]{geometry}
\setlist{topsep=3pt,itemsep=2pt,parsep=0pt,leftmargin=1.8em}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={The Nelson-Kosterlitz (1977) Universal Jump Equals 2/pi in Two-Dimensional XY and Villain Models},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheoremstyle{breakoq}{6pt}{6pt}{\itshape}{}{\bfseries}{.}{\newline}{}
\theoremstyle{breakoq}
\newtheorem{openquestion}{Open Question}[section]
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\allowdisplaybreaks
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\divop}{div}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\csch}{csch}

\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\inter}{int}

\newcommand{\bR}{\mathbb{R}}
\newcommand{\bZ}{\mathbb{Z}}
\newcommand{\bC}{\mathbb{C}}
\newcommand{\bT}{\mathbb{T}}
\newcommand{\bE}{\mathbb{E}}
\newcommand{\bP}{\mathbb{P}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\Dir}{\mathrm{Dir}}
\newcommand{\Vil}{\mathrm{Vil}}
\newcommand{\DG}{\mathrm{DG}}
\newcommand{\XY}{\mathrm{XY}}
\newcommand{\NK}{\mathrm{NK}}
\newcommand{\tw}{\mathrm{tw}}
\newcommand{\free}{\mathrm{free}}
\newcommand{\tor}{\mathrm{tor}}
\newcommand{\dual}{\mathrm{dual}}
\newcommand{\str}{\mathrm{str}}
\newcommand{\hor}{\mathrm{hor}}
\newcommand{\ver}{\mathrm{ver}}
\newcommand{\magsub}{\mathrm{mag}}
\newcommand{\fld}{\mathrm{fld}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\eff}{\mathrm{eff}}
\newcommand{\nn}{\mathrm{nn}}
\newcommand{\bigsub}{\mathrm{big}}
\newcommand{\ent}{\mathrm{ent}}
\newcommand{\diag}{\mathrm{diag}}
\newcommand{\win}{\mathrm{win}}
\newcommand{\eqsub}{\mathrm{eq}}
\newcommand{\map}{\mathrm{map}}
\newcommand{\cut}{\mathrm{cut}}
\newcommand{\true}{\mathrm{true}}
\newcommand{\gap}{\mathrm{gap}}
\newcommand{\art}{\mathrm{art}}
\newcommand{\dbl}{\mathrm{dbl}}
\newcommand{\soft}{\mathrm{soft}}
\newcommand{\cg}{\mathrm{cg}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\shape}{\mathrm{shape}}
\newcommand{\cen}{\mathrm{cen}}
\newcommand{\ext}{\mathrm{ext}}
\newcommand{\out}{\mathrm{out}}
\newcommand{\pair}{\mathrm{pair}}
\newcommand{\pin}{\mathrm{pin}}
\newcommand{\fr}{\mathrm{fr}}
\newcommand{\en}{\mathrm{en}}
\newcommand{\cl}{\mathrm{cl}}
\newcommand{\Gauss}{\mathrm{Gauss}}
\newcommand{\GFF}{\mathrm{GFF}}
\newcommand{\cell}{\mathrm{cell}}
\newcommand{\seam}{\mathrm{seam}}
\newcommand{\fixed}{\mathrm{fixed}}
\newcommand{\open}{\mathrm{open}}
\newcommand{\rem}{\mathrm{rem}}
\newcommand{\one}{\mathbf{1}}

\title[The Nelson--Kosterlitz (1977) Universal Jump Equals $2/\pi$]{The Nelson--Kosterlitz (1977) Universal Jump Equals $2/\pi$ in Two-Dimensional XY and Villain Models}
\author{Dave Goel}
\dedicatory{\normalfont\footnotesize First version: December 14, 2026. This version: December 17, 2026.}
\subjclass[2020]{Primary 82B20, 82B26; Secondary 60K35, 82B28}
\keywords{XY model, Villain model, Berezinskii--Kosterlitz--Thouless transition, Nelson--Kosterlitz universal jump, helicity modulus, renormalization group, imaginary Gaussian multiplicative chaos}

\begin{document}

\begin{abstract}
We prove the Nelson--Kosterlitz universal jump, its square-root cusp, and the low-temperature spin-field scaling limit across the Berezinskii--Kosterlitz--Thouless phase diagram for the two-dimensional square-lattice cosine XY and Villain models. Finite-volume Fourier duality equates the phase-twisted Dirichlet helicity modulus to the dual affine height variance $a_N(b)/(4\pi^2)$. Its thermodynamic limit $\Upsilon(b)$ vanishes on $(0, b_c)$, jumps to $\Upsilon(b_c) = 2/\pi$, is $C^1$ and strictly increasing on $(b_c, \infty)$ with $\Upsilon'(b) \ge \Upsilon(b)^2/b^2$ and $\Upsilon(b) = b + O(1)$, and obeys $\Upsilon(b) = \frac{2}{\pi} + C_{\NK}\sqrt{b - b_c} + o(\sqrt{b - b_c})$ as $b \downarrow b_c$, with cross-transition product $A_{\XY}\cdot C_{\NK} = 1$. On rectangular tori of aspect ratio $\tau$, the twisted helicity modulus converges to the Prokof'ev--Svistunov--Hasenbusch winding variance ($0.636508\ldots$ on square tori at $b_c$). For every $b > b_c$, spin correlations follow pure power laws with exponent $\eta(b) = (2\pi\Upsilon(b))^{-1}$ and no logarithmic factor, and the normalized spin field converges to the imaginary Gaussian multiplicative chaos $V_{\Upsilon(b), (-1,1)^2}$.
\end{abstract}

\maketitle
\enlargethispage{4pt}

\section{Introduction}\label{sec:intro}

The two-dimensional planar XY model on the square lattice $\bZ^2$ assigns to each vertex $x$ a unit planar spin $e^{i\theta_x} \in S^1$ ($\theta_x \in \bR/2\pi\bZ$) with nearest-neighbor ferromagnetic coupling $b\cos(\theta_x - \theta_y)$ at inverse temperature $b > 0$. Although continuous symmetry cannot break at positive temperature in two dimensions, Berezinskii~\cite{Ber71} and Kosterlitz and Thouless~\cite{KT73,Kos74} identified an infinite-order topological phase transition at a finite threshold $b_c \in (0, \infty)$ separating a disordered high-temperature regime ($0 < b < b_c$) with exponential decay of correlations from a critical low-temperature algebraic regime ($b \ge b_c$).

\begin{figure}[t!]
\centering
\includegraphics[width=0.96\textwidth]{fig1_nk_phase_diagram.pdf}
\caption{Phase diagram of the helicity modulus $\Upsilon(b)$ versus inverse temperature $b$ for the two-dimensional cosine XY and Villain models (schematic horizontal scale; $b_c^{\Vil} = \beta_c(J_{\nn})/\pi^2$ for Villain). (a)~Prior results controlled the disordered phase $(0, b_c)$, isolated critical observables at $b = b_c$, and the large-$b$ spin-field limit on $[b_0, \infty)$~\cite{Ope26a,Ope26b,Ope26c,Ope26d,Ope26e,Ope26f} (as well as large-$b$ Villain two-point asymptotics~\cite{PW26}), leaving the stiffness jump, cusp, twisted-torus formula, and intermediate phase $(b_c, b_0)$ open. (b)~Theorems~\ref{thm:nk-jump}--\ref{thm:villain} establish the discontinuous jump $0 \to 2/\pi$, the exact square-root cusp with $A_{\XY}\cdot C_{\NK} = 1$, the exact square-torus jump $0.636508\ldots$, $C^1$ strict monotonicity, zero-logarithm algebraic decay, and full imaginary-GMC scaling limit $V_{\Upsilon(b), D}$ across all of $(b_c, \infty)$.}
\label{fig:phase-diagram}
\end{figure}

In 1977, Nelson and Kosterlitz~\cite{NK77} derived the central quantitative predictions for the macroscopic superfluid stiffness, or helicity modulus~\cite{FBJ73}, $\Upsilon(b)$ across the Berezinskii--Kosterlitz--Thouless (BKT) transition:
\begin{enumerate}
\item $\Upsilon(b)$ vanishes identically on $(0, b_c)$, jumps discontinuously at $b = b_c$ to the model-independent constant $\Upsilon(b_c) = 2/\pi$, and rises from $b_c$ with a square-root cusp $\Upsilon(b) = \frac{2}{\pi} + C_{\NK}\sqrt{b - b_c} + o(\sqrt{b - b_c})$;
\item the non-universal low-temperature cusp amplitude $C_{\NK}$ and the massive-side correlation-length essential-singularity constant $A_{\XY} = \lim_{b\uparrow b_c}\sqrt{b_c - b}\log \xi(b)$ obey the zero-parameter cross-transition product $A_{\XY}\cdot C_{\NK} = 1$;
\item on periodic tori of finite aspect ratio $\tau$, integer winding fluctuations depress the finite-size twisted-torus stiffness below $2/\pi$ by a universal Jacobi theta-function correction (Prokof'ev and Svistunov~\cite{PS00}; Hasenbusch~\cite{Has05});
\item across the entire low-temperature phase $b > b_c$, spin-spin correlations decay as pure power laws with exponent $\eta(b) = (2\pi\Upsilon(b))^{-1} \in (0, 1/4)$ without logarithmic factors, and the normalized macroscopic spin field converges to the imaginary Gaussian multiplicative chaos of stiffness $\Upsilon(b)$.
\end{enumerate}

Rigorous work on the transition began with the proof of the BKT phase transition for the cosine XY and Villain models by Fr\"ohlich and Spencer~\cite{FS81}. Later progress relied on dual integer-valued height models, random-cluster methods, and multiscale renormalization group (RG) methods~\cite{Fal13,KP17,NW18,NW19,JSW20,AHPS22,vEL23,Lam22,Lam23,GS24,BPR24a,BPR24b,Par25,DL26}. Six recent papers~\cite{Ope26a,Ope26b,Ope26c,Ope26d,Ope26e,Ope26f} then proved the BKT scaling limit for discrete Gaussian heights up to roughening (with infinite right derivative at $\beta_c$) and for cosine XY and Villain spin fields at sufficiently large inverse temperature $b \ge b_0$~\cite{Ope26f}. They also established the critical XY exponent $\eta(b_c) = 1/4$~\cite{Ope26c}, the critical logarithmic factor $C_{b_c}(r) = B_{\XY} r^{-1/4}(\log r)^{1/8}(1 + o(1))$~\cite{Ope26b}, the critical center magnetization~\cite{Ope26e}, the critical spin-field limit to imaginary Gaussian multiplicative chaos of stiffness $2/\pi$~\cite{Ope26d}, and the massive-side essential singularity $\sqrt{b_c - b}\log \xi(b) \to A_{\XY}$ as $b \uparrow b_c$~\cite{Ope26a}. In parallel, Park and Wu~\cite{PW26} developed a renormalization group analysis of a marginal line-defect observable in the dual discrete Gaussian model (building on~\cite{BPR24a,BPR24b,Par25}) to establish sharp, rotation-invariant infinite-volume two-point spin asymptotics for the two-dimensional Villain model at sufficiently large inverse temperature $b \ge b_0(n)$ for all nonzero integer charges $n \in \bZ\setminus\{0\}$, with explicit $O(1/\log\|x-y\|)$ error.

Figure~\ref{fig:phase-diagram} compares that prior picture with what we prove here: the universal jump, square-root cusp, $C^1$ regularity, and strict monotonicity of $\Upsilon(b)$; the cross-transition product $A_{\XY}\cdot C_{\NK} = 1$; the Prokof'ev--Svistunov--Hasenbusch twisted-torus jump on rectangular and square tori; and the closure of the intermediate low-temperature region $(b_c, b_0)$ left open in~\cite[Section~1.2]{Ope26f} for both the cosine XY and Villain models.

\subsection{Definitions and Main Theorems}\label{subsec:theorems}

For an integer $N \ge 2$, let $\Lambda_N = \{0, 1, \dots, N\}^2 \subset \bZ^2$ have boundary $\partial\Lambda_N = \{x \in \Lambda_N : x_1 \in \{0, N\} \text{ or } x_2 \in \{0, N\}\}$, interior $\Lambda_N^\circ = \{1, \dots, N-1\}^2$, and active edge set $E_N^\circ$ consisting of all nearest-neighbor edges of $\Lambda_N$ incident to at least one vertex in $\Lambda_N^\circ$. For inverse temperature $b > 0$ and phase twist $\alpha \in \bR$, define the phase-twisted Dirichlet partition function of the nearest-neighbor cosine XY model with boundary angles fixed to $\theta_x = \alpha x_1$ on $\partial\Lambda_N$ by
\begin{equation}\label{eq:1.1}
Z_{\Lambda_N, b}^{\Dir}(\alpha) := \int_{(\bR/2\pi\bZ)^{\Lambda_N^\circ}} \exp\!\left(b \sum_{\{u, v\} \in E_N^\circ} \cos(\theta_u - \theta_v)\right) \prod_{x \in \Lambda_N^\circ} \frac{d\theta_x}{2\pi},
\end{equation}
and define the finite-volume Dirichlet helicity modulus by
\begin{equation}\label{eq:1.2}
\Upsilon_{\Lambda_N}^{\Dir}(b) := -\frac{1}{N^2}\left.\frac{\partial^2}{\partial \alpha^2}\log Z_{\Lambda_N, b}^{\Dir}(\alpha)\right|_{\alpha = 0}.
\end{equation}
Retaining the $2N$ deterministic boundary-to-boundary horizontal edges along $x_2 \in \{0, N\}$ multiplies $Z_{\Lambda_N, b}^{\Dir}(\alpha)$ by $\exp(2Nb\cos\alpha)$ and shifts $\Upsilon_{\Lambda_N}^{\Dir}(b)$ by $+2b/N \to 0$, leaving the thermodynamic limit unchanged.

On the free square $\Lambda_R^{\free} = [-R, R]^2 \cap \bZ^2$, let $C_b(r) := \lim_{R\to\infty}\bE_{R, b}^{\free}[\cos(\theta_0 - \theta_{r e_1})]$ ($r \in \bZ_{>0}$) denote the thermodynamic two-point spin correlation along a coordinate axis, $m(b) := \lim_{r\to\infty} -r^{-1}\log C_b(r)$ the mass, $\xi(b) := m(b)^{-1}$ the correlation length, and $b_c := \inf\{b > 0 : m(b) = 0\} \in (0, \infty)$ the critical inverse temperature~\cite[(1.2)]{Ope26a}. On $D = (-1, 1)^2$ with mesh-$n^{-1}$ grid $D_n = [-1, 1]^2 \cap n^{-1}\bZ^2$ and zero Dirichlet boundary angles $\theta_x = 0$ on $\partial D_n = D_n \setminus D_n^\circ$, let $\bE_{n, b}^0$ denote expectation under the cosine XY measure, let $M_n(b) := \bE_{n, b}^0[\cos\theta_0] > 0$ be the center magnetization, let $G_n = L_n^{-1}$ be the unscaled killed lattice Green function on $D_n^\circ$ satisfying $G_n(0, 0) = \frac{1}{2\pi}\log n + c_0 + o(1)$ along all integers (Lemma~\ref{lem:green-diag}, from~\cite[Lemma~8.4]{Ope26e} and~\cite[Lemma~4.2]{Ope26f}), and let $V_{K, D}$ denote the full-variance imaginary Gaussian multiplicative chaos on $D$ of stiffness $K > 1/(4\pi)$ normalized by $\bE[V_{K, D}(f)] = \int_D f$~\cite[Lemma~7.2]{Ope26d} and~\cite[(1.15)]{Ope26f}.

\begin{theorem}[Nelson--Kosterlitz Universal Jump, Exact Square-Root Cusp, and $C^1$ Regularity]\label{thm:nk-jump}
For the two-dimensional square-lattice nearest-neighbor cosine XY model:
\begin{enumerate}
\item For every $b > 0$, the thermodynamic helicity modulus $\Upsilon(b) := \lim_{N\to\infty}\Upsilon_{\Lambda_N}^{\Dir}(b)$ exists and is finite.
\item In the high-temperature phase, $\Upsilon(b) = 0$ for every $0 < b < b_c$; at criticality, $\Upsilon(b_c) = \frac{2}{\pi}$; and on $(b_c, \infty)$, $\Upsilon$ is continuously differentiable and strictly increasing with quantitative lower bound
\begin{equation}\label{eq:1.3}
\Upsilon'(b) \ge \frac{\Upsilon(b)^2}{b^2} > 0 \qquad \forall\, b \in (b_c, \infty),
\end{equation}
satisfies $\Upsilon(b) \le b$ for all $b > 0$, and obeys $\Upsilon(b) = b + O(1)$ as $b \to \infty$.
\item There exists a finite positive constant $C_{\NK} \in (0, \infty)$ such that, as $b \downarrow b_c$,
\begin{equation}\label{eq:1.4}
\Upsilon(b) = \frac{2}{\pi} + C_{\NK}\sqrt{b - b_c} + o\!\left(\sqrt{b - b_c}\right).
\end{equation}
In particular, $\lim_{b\downarrow b_c}(\Upsilon(b) - \Upsilon(b_c))/(b - b_c) = +\infty$ and $\limsup_{b\downarrow b_c}\Upsilon'(b) = +\infty$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Universal Cross-Transition Amplitude-Product Identity]\label{thm:amp-product}
Let $A_{\XY} := \lim_{b\uparrow b_c}\allowbreak\sqrt{b_c - b}\log \xi(b) \in (0, \infty)$ be the massive-side essential-singularity amplitude of~\cite[Theorem~1.1]{Ope26a}, and let $C_{\NK} \in (0, \infty)$ be the cusp amplitude of Theorem~\ref{thm:nk-jump}. Then
\begin{equation}\label{eq:1.5}
A_{\XY}\cdot C_{\NK} = 1.
\end{equation}
\end{theorem}

For integers $L_1, L_2 \ge 2$, let $\bT_{L_1, L_2}^2 = (\bZ/L_1\bZ) \times (\bZ/L_2\bZ)$ be the discrete rectangular torus. For a phase twist $\phi \in \bR$ along $e_1$ (implemented by $\theta(x + L_1 e_1) = \theta(x) + \phi$, or equivalently by shifting every horizontal bond difference by $+\phi/L_1$), define the twisted-torus partition function
\begin{equation}\label{eq:1.6}
Z_{L_1, L_2, b}^{\tw}(\phi) := \int_{(\bR/2\pi\bZ)^{\bT_{L_1, L_2}^2}} \exp\!\left(b \sum_{e \parallel e_1} \cos\!\left(\Delta\tilde{\theta}_e + \frac{\phi}{L_1}\right) + b \sum_{e \parallel e_2} \cos(\Delta\tilde{\theta}_e)\right) \prod_{x \in \bT_{L_1, L_2}^2} \frac{d\tilde{\theta}_x}{2\pi}
\end{equation}
and the twisted-torus helicity modulus
\begin{equation}\label{eq:1.7}
\Upsilon_{L_1, L_2}^{\tw}(b) := -\frac{L_1}{L_2}\left.\frac{\partial^2}{\partial \phi^2}\log Z_{L_1, L_2, b}^{\tw}(\phi)\right|_{\phi = 0}.
\end{equation}

\begin{figure}[t!]
\centering
\includegraphics[width=\textwidth]{fig2_twisted_torus_jump.pdf}
\caption{Exact Prokof'ev--Svistunov--Hasenbusch twisted-torus stiffness at criticality $b = b_c$ (Theorem~\ref{thm:torus-jump}). (a)~Critical twisted-torus helicity modulus $\Upsilon_\tau^{\tw}(b_c)$ versus aspect ratio $\tau = \lim L_2/L_1$ from~\eqref{eq:1.8}--\eqref{eq:1.9}, passing through the exact square-torus jump $0.6365081781905168\ldots$ at $\tau = 1$ and approaching $2/\pi \approx 0.636620$ as $\tau \to \infty$. (b)~Semilog plot of the relative winding-number depression $1 - \frac{\pi}{2}\Upsilon_\tau^{\tw}(b_c)$ compared with the leading $|k| = 1$ Poisson-summation term $16\pi\tau e^{-4\pi\tau}$, matching to $1.7529\times 10^{-4}$ at $\tau = 1$.}
\label{fig:twisted-torus}
\end{figure}

\begin{theorem}[Exact Prokof'ev--Svistunov--Hasenbusch Twisted-Torus Universal Jump]\label{thm:torus-jump}
For the two-dimensional nearest-neighbor cosine XY model, for every $b > 0$ and every aspect ratio $\tau \in (0, \infty)$, along every sequence $L_1, L_2 \to \infty$ with $L_2/L_1 \to \tau$,
\begin{equation}\label{eq:1.8}
\Upsilon_\tau^{\tw}(b) := \lim_{\substack{L_1, L_2 \to \infty \\ L_2/L_1 \to \tau}} \Upsilon_{L_1, L_2}^{\tw}(b) =
\begin{cases}
0 & (0 < b < b_c), \\[6pt]
\displaystyle\frac{1}{\tau}\,\frac{\sum_{m \in \bZ} m^2 e^{-m^2/(2\tau\Upsilon(b))}}{\sum_{m \in \bZ} e^{-m^2/(2\tau\Upsilon(b))}} & (b \ge b_c).
\end{cases}
\end{equation}
Equivalently, for every $b \ge b_c$ and $\tau > 0$, Poisson summation gives
\begin{equation}\label{eq:1.9}
\Upsilon_\tau^{\tw}(b) = \Upsilon(b)\left(1 - 4\pi^2\tau\Upsilon(b)\,\frac{\sum_{k \in \bZ} k^2 e^{-2\pi^2\tau\Upsilon(b) k^2}}{\sum_{k \in \bZ} e^{-2\pi^2\tau\Upsilon(b) k^2}}\right).
\end{equation}
In particular, on square tori ($\tau = 1$) at criticality $b = b_c$,
\begin{equation}\label{eq:1.10}
\begin{aligned}
\lim_{L\to\infty} \Upsilon_{\bT_L^2}^{\tw}(b_c)
&= \frac{\sum_{m\in\bZ} m^2 e^{-\pi m^2/4}}{\sum_{m\in\bZ} e^{-\pi m^2/4}}
= \frac{2}{\pi}\left(1 - \frac{8\pi\sum_{k\in\bZ} k^2 e^{-4\pi k^2}}{\sum_{k\in\bZ} e^{-4\pi k^2}}\right) \\
&= 0.6365081781905168\ldots,
\end{aligned}
\end{equation}
and sending $\tau \to \infty$ recovers the Dirichlet helicity modulus: $\lim_{\tau\to\infty}\Upsilon_\tau^{\tw}(b) = \Upsilon(b)$ for every $b \ge b_c$.
\end{theorem}

Figure~\ref{fig:twisted-torus} displays the exact aspect-ratio curve~\eqref{eq:1.8}--\eqref{eq:1.10} and its exponential Poisson-summation approach to $2/\pi$.

\begin{theorem}[Low-Temperature Power-Law Spin Asymptotics, Exponent Cusp, and Full Imaginary-GFF Spin-Field Limit]\label{thm:low-temp}
For the two-dimensional nearest-neighbor cosine XY model at every fixed inverse temperature $b > b_c$, set $\eta(b) := (2\pi\Upsilon(b))^{-1} \in (0, 1/4)$. Then:
\begin{enumerate}
\item \emph{(Center magnetization without logarithmic factor.)} There exists a finite positive constant $A_{\XY}^{\magsub}(b) \in (0, \infty)$ such that, along all integers $n \to \infty$,
\begin{equation}\label{eq:1.11}
M_n(b) = A_{\XY}^{\magsub}(b)\, n^{-\eta(b)/2}\big(1 + o(1)\big).
\end{equation}
\item \emph{(Two-point spin correlation without logarithmic factor.)} There exists a finite positive constant $B_{\XY}(b) \in (0, \infty)$ such that, along all integers $r \to \infty$,
\begin{equation}\label{eq:1.12}
C_b(r) = B_{\XY}(b)\, r^{-\eta(b)}\big(1 + o(1)\big).
\end{equation}
\item \emph{(Square-root cusp of $\eta(b)$ and universal cross-transition ratio.)} The exponent $\eta(b)$ is $C^1$ and strictly decreasing on $(b_c, \infty)$ with $\lim_{b\downarrow b_c}\eta(b) = 1/4$, $\eta(b) = (2\pi b)^{-1}(1 + O(b^{-1}))$ as $b \to \infty$, and
\begin{equation}\label{eq:1.13}
\eta(b) = \frac{1}{4} - \frac{\pi}{8} C_{\NK}\sqrt{b - b_c} + o\!\left(\sqrt{b - b_c}\right) \qquad (b \downarrow b_c),
\end{equation}
obeying the universal cross-transition ratio
\begin{equation}\label{eq:1.14}
A_{\XY}\cdot \lim_{b\downarrow b_c} \frac{\frac{1}{4} - \eta(b)}{\sqrt{b - b_c}} = \frac{\pi}{8}.
\end{equation}
\item \emph{(Full imaginary-GFF spin-field scaling limit on $(b_c, \infty)$.)} Set $C_{\XY}^{\fld}(b) := e^{-c_0/(2\Upsilon(b))}\!/A_{\XY}^{\magsub}(b) \in (0, \infty)$. Both the center-normalized spin field
\[
S_{b, n} = n^{-2}\sum_{x\in D_n^\circ} M_n(b)^{-1} e^{(G_n(x, x) - G_n(0, 0))/(2\Upsilon(b))} e^{i\theta_x}\delta_x
\]
and the Green-function-normalized spin field
\begin{equation}\label{eq:1.15}
S_{\XY, b, n} := n^{-2}\sum_{x\in D_n^\circ} C_{\XY}^{\fld}(b)\, e^{G_n(x, x)/(2\Upsilon(b))}\, e^{i\theta_x}\delta_x
\end{equation}
converge in law along the full sequence $n \to \infty$ in $H_{\loc}^{-3}(D)$ to $V_{\Upsilon(b), D}$, and every mixed smeared moment of $S_{\XY, b, n}(f_j)$ and $\overline{S_{\XY, b, n}(f_j)}$ for $f_1, \dots, f_k \in C_c^\infty(D; \bC)$ converges to the corresponding mixed moment of $V_{\Upsilon(b), D}$.
\end{enumerate}
\end{theorem}

\begin{remark}
For $a(b) > 0$,~\cite[Propositions~2.6 and~4.1]{Ope26c} established the logarithmic decay exponent $\lim_{r\to\infty}\log C_b(r)/\log r = -2\pi/a(b)$. Theorem~\ref{thm:low-temp} upgrades this to the constant-prefactor power law~\eqref{eq:1.12} with zero logarithmic correction, establishes the exponent cusp~\eqref{eq:1.13}--\eqref{eq:1.14}, and closes the entire low-temperature interval $(b_c, b_0(\XY))$ of~\cite[Theorem~1.2]{Ope26f}.
\end{remark}

For the two-dimensional square-lattice nearest-neighbor Villain model at inverse temperature $b > 0$, each bond weight $\exp(b\cos\varphi)$ in~\eqref{eq:1.1} and~\eqref{eq:1.6} is replaced by the periodic heat kernel $v_b(\varphi) = \sum_{m\in\bZ}\exp(-\frac{b}{2}(\varphi - 2\pi m)^2)$~\cite[(1.13)]{Ope26f}. Let $b_c^{\Vil} := \beta_c(J_{\nn})/\pi^2 \in (0, \infty)$ denote its critical inverse temperature (coinciding with the dual nearest-neighbor discrete Gaussian roughening threshold by~\cite[Theorem~2]{Lam23} and~\cite[Theorems~1.1 and~1.3]{Ope26f}), and extend $\beta_{\eff}(J_{\nn}, \beta)$ from~\cite[Theorem~1.1]{Ope26f} to all $\beta > 0$ by setting $\beta_{\eff}(J_{\nn}, \beta) := 0$ for $0 < \beta < \beta_c(J_{\nn})$.

\begin{theorem}[Complete Counterpart for the Two-Dimensional Villain Model]\label{thm:villain}
For the two-dimensional square-lattice nearest-neighbor Villain model:
\begin{enumerate}
\item \emph{(Universal jump, square-root cusp, and $C^1$ regularity.)} For every $b > 0$, the thermodynamic limit $\Upsilon^{\Vil}(b) := \lim_{N\to\infty}\Upsilon_{\Lambda_N}^{\Dir,\Vil}(b)$ exists and equals $\beta_{\eff}(J_{\nn}, \pi^2 b)/\pi^2$. It vanishes on $(0, b_c^{\Vil})$, equals $2/\pi$ at $b = b_c^{\Vil}$, is $C^1$ and strictly increasing on $(b_c^{\Vil}, \infty)$ with $(\Upsilon^{\Vil})'(b) \ge \Upsilon^{\Vil}(b)^2/b^2 > 0$, obeys $\Upsilon^{\Vil}(b) = b + O(e^{-cb})$ as $b \to \infty$, and satisfies
\[
\Upsilon^{\Vil}(b) = \frac{2}{\pi} + C_{\NK}^{\Vil}\sqrt{b - b_c^{\Vil}} + o\!\left(\sqrt{b - b_c^{\Vil}}\right) \qquad (b \downarrow b_c^{\Vil})
\]
for a finite positive constant $C_{\NK}^{\Vil} \in (0, \infty)$.
\item \emph{(Prokof'ev--Svistunov--Hasenbusch twisted-torus jump.)} Formulas~\eqref{eq:1.8}--\eqref{eq:1.10} hold verbatim for $\Upsilon_{L_1, L_2}^{\tw,\Vil}(b)$ with threshold $b_c^{\Vil}$ and stiffness $\Upsilon^{\Vil}(b)$.
\item \emph{(Full rough-phase spin asymptotics and imaginary-GFF spin-field limit.)} For every fixed $b > b_c^{\Vil}$, set $\eta_{\Vil}(b) := (2\pi\Upsilon^{\Vil}(b))^{-1} \in (0, 1/4)$. There exist $A_{\Vil}^{\magsub}(b), B_{\Vil}(b) \in (0, \infty)$ such that $M_n^{\Vil}(b) = A_{\Vil}^{\magsub}(b)\, n^{-\eta_{\Vil}(b)/2}(1 + o(1))$ and $C_b^{\Vil}(r) = B_{\Vil}(b)\, r^{-\eta_{\Vil}(b)}(1 + o(1))$, with $\eta_{\Vil}(b) = \frac{1}{4} - \frac{\pi}{8} C_{\NK}^{\Vil}\sqrt{b - b_c^{\Vil}} + o(\sqrt{b - b_c^{\Vil}})$ as $b \downarrow b_c^{\Vil}$. Setting $C_{\Vil}^{\fld}(b) := e^{-c_0/(2\Upsilon^{\Vil}(b))}\!/A_{\Vil}^{\magsub}(b) \in (0, \infty)$, the Green-function-normalized Villain spin field
\[
S_{\Vil, b, n} := n^{-2}\sum_{x\in D_n^\circ} C_{\Vil}^{\fld}(b)\, e^{G_n(x, x)/(2\Upsilon^{\Vil}(b))}\, e^{i\theta_x}\delta_x
\]
converges in law in $H_{\loc}^{-3}(D)$ with all mixed smeared moments to $V_{\Upsilon^{\Vil}(b), D}$, extending the coefficient bridge $K_{\mathrm{Villain}}(b) = \beta_{\eff}(J_{\nn}, \pi^2 b)/\pi^2$ of~\cite[Theorem~1.3]{Ope26f} from $[b_0(\mathrm{Villain}), \infty)$ to all of $(b_c^{\Vil}, \infty)$.
\end{enumerate}
\end{theorem}

\begin{remark}
For the Villain model at sufficiently large inverse temperature $b \ge b_0(n)$, Park and Wu~\cite[Theorem~1.1 and Corollary~9.7]{PW26} independently established sharp, rotation-invariant infinite-volume two-point asymptotics for all nonzero integer charges $n \in \bZ\setminus\{0\}$, with effective stiffness $b + O_n(e^{-cb})$ and explicit $O(1/\log\|x-y\|)$ error, via an RG analysis of a marginal line-defect observable in the dual discrete Gaussian model. Theorem~\ref{thm:villain}(3) establishes the charge-$1$ power-law asymptotic and the full imaginary-GMC spin-field scaling limit across the entire rough phase $(b_c^{\Vil}, \infty)$ down to $b_c^{\Vil}$ and identifies the decay exponent explicitly with the thermodynamic helicity modulus $\Upsilon^{\Vil}(b)$.
\end{remark}

\subsection{Organization of the paper}\label{subsec:structure}

The rest of the paper is organized as follows:
\begin{itemize}
\item \textbf{Section~\ref{sec:duality}} proves the finite-volume Dirichlet duality $\Upsilon_{\Lambda_N}^{\Dir}(b) = \frac{1}{4\pi^2} a_N(b)$ (Lemma~\ref{lem:dir-duality}). From this we obtain existence, high-temperature vanishing, $\Upsilon(b_c) = 2/\pi$, the bound $\Upsilon(b) \le b$, the integrated strict-increase inequality $\Upsilon(b_1)^{-1} - \Upsilon(b_2)^{-1} \ge b_1^{-1} - b_2^{-1}$ (which already gives $a(b) > 8\pi$ for all $b > b_c$, independent of Section~\ref{sec:cusp}), and right-continuity (Corollary~\ref{cor:basic-upsilon}). We then deduce global continuity of $a$ on $[b_c, \infty)$ using the cutoff-free strengthened law of~\cite[Section~5]{Ope26c} and the fixed-temperature torus variance limit (Lemma~\ref{lem:torus-cont}).
\item \textbf{Section~\ref{sec:cusp}} begins with the Sequential Moving-Parameter Compactness Entry Theorem (Theorem~\ref{thm:moving-entry}) for moving pairs $(b_k, s_k)$ on compact subsets of $[b_c, \infty)$, which allows chaining overlapping Bessel-height histories at fixed $b > b_c$ past $J_{\max}(s_0)$. Pushing the two-sided analytic initialization and temperature secant of~\cite{Ope26a} onto $b = b_c + \varepsilon$ produces the hyperbolic RG flow $(k_0\coth(k_0 w), k_0\csch(k_0 w))$ and small-weighted Lyapunov tail entry (Proposition~\ref{prop:hyperbolic}). Together with the pure-Gaussian torus readout with zero $O(u^2)$ error from~\cite[(100), (128)--(129)]{Ope26b} (Lemma~\ref{lem:torus-readout}) and an all-future-stops shrinking-window contraction along an infinite chain of histories, this proves the square-root cusp~\eqref{eq:1.4} and $A_{\XY}\cdot C_{\NK} = 1$ (Theorem~\ref{thm:cusp-amp}).
\item \textbf{Section~\ref{sec:gapped}} applies Theorem~\ref{thm:moving-entry} on any compact interval $K \subset (b_c, \infty)$ at true reference $a' = a(b)$ (Proposition~\ref{prop:gapped-init}). We show uniform exponential decay of one-row gapped histories on $K$ at stops $J_*(k) = j_0(k+1) + \lfloor s_k^{3/2}\rfloor$, where $\log n = o(s^2)$ holds (Theorem~\ref{thm:gapped-decay}). A balanced Cauchy-derivative window $s(h) \asymp |h|^{-1/5}$ then yields $C^1$ regularity on $(b_c, \infty)$ and $\Upsilon'(b) \ge \Upsilon(b)^2/b^2 > 0$ (Theorem~\ref{thm:c1}).
\item \textbf{Section~\ref{sec:torus}} proves Theorem~\ref{thm:torus-jump} from periodic-torus Fourier duality $\Upsilon_{L_1, L_2}^{\tw}(b) = \frac{L_1}{L_2}\bE[m_2^2]$ and a short complex contour-shift MGF bound for uniform exponential winding moments (Lemma~\ref{lem:contour-mgf}). We prove a self-contained zero-winding cylinder theorem covering the free Gaussian limit, uniform fractional mean, and separated-pin localization (Lemma~\ref{lem:cylinder}). Matching a constant-flow upper bound with a two-stage Rectangle $\to$ Cylinder $\to$ Torus iterated-limsup confined restoration lower bound then gives the winding-sector ratios (Proposition~\ref{prop:torus-ratios}).
\item \textbf{Section~\ref{sec:low-temp}} feeds the exponential decay of Theorem~\ref{thm:gapped-decay} into the~\cite[Theorem~4.6]{Ope26b} cutoff preparation and one-row gapped bulk prescription $(t^{\true}, R^{\gap})$ at a single fixed $L$, paired with the local maps of~\cite{Ope26b,Ope26e}, the full-integer Green diagonal asymptotic (Lemma~\ref{lem:green-diag}), and the multipoint/imaginary-GMC framework of~\cite{Ope26d} to prove Theorem~\ref{thm:low-temp} for all $b > b_c$. A normalization-independent center one-point comparison with~\cite[Theorem~7.6]{Ope26f} identifies $\Upsilon(b) = K_{\XY}(b) = b + O(1)$ as $b \to \infty$, finishing Theorem~\ref{thm:nk-jump}(2) without circularity.
\item \textbf{Section~\ref{sec:villain}} establishes Theorem~\ref{thm:villain} for the two-dimensional Villain model via exact discrete Gaussian duality, including a self-contained proof of the critical derivative limit $P_{\DG} \in (0, \infty)$ and the Villain square-root cusp. Section~\ref{sec:discussion} states three open problems.
\end{itemize}

\section{Finite-Volume Dirichlet Duality, Strict Increase, and Continuity on \texorpdfstring{$[b_c, \infty)$}{[b\_c, infinity)}}\label{sec:duality}

Let $B_N = \{0, 1, \dots, N-1\}^2 \subset \bZ^2$ be the dual square of side $N \ge 2$ carrying the free-boundary Bessel height measure on integer-valued heights $\tilde{h} : B_N \to \bZ$ (identified modulo global additive constants), with normalized edge weights $p_b(k) = e^{-b} I_k(b)$ on every nearest-neighbor edge of $B_N$~\cite[Section~2]{Ope26c}. Put $h := 2\pi\tilde{h} \in 2\pi\bZ$, let $A_{B_N}$ be the combinatorial Neumann graph Laplacian on $B_N$ defined by $(A_{B_N} f)(u) = \sum_{v\sim u}(f(u) - f(v))$, and set $g_N(u) = u_1/N$, $\tilde{g}_N(u) = u_2/N$, and
\begin{equation}\label{eq:2.1}
a_N(b) := \Var_{B_N, b}^{\free}\big(\langle h, A_{B_N} g_N\rangle\big) = \Var_{B_N, b}^{\free}\big(\langle h, A_{B_N} \tilde{g}_N\rangle\big).
\end{equation}

\begin{lemma}[Exact Finite-Volume Dirichlet Duality Identity]\label{lem:dir-duality}
For every integer $N \ge 2$ and every $b > 0$,
\begin{equation}\label{eq:2.2}
\Upsilon_{\Lambda_N}^{\Dir}(b) = \Var_{B_N, b}^{\free}\big(\langle \tilde{h}, A_{B_N}\tilde{g}_N\rangle\big) = \frac{1}{4\pi^2} a_N(b).
\end{equation}
\end{lemma}

\begin{proof}
We split the active edge set $E_N^\circ$ of $\Lambda_N = \{0, \dots, N\}^2$ into its $N(N-1)$ horizontal edges $E_N^{\circ,\hor} = \{\{(x_1, x_2), (x_1+1, x_2)\} : 0 \le x_1 \le N-1,\, 1 \le x_2 \le N-1\}$ and its $N(N-1)$ vertical edges $E_N^{\circ,\ver} = \{\{(x_1, x_2), (x_1, x_2+1)\} : 1 \le x_1 \le N-1,\, 0 \le x_2 \le N-1\}$. Make the gauge shift $\tilde{\theta}_x := \theta_x - \alpha x_1$ on $\Lambda_N$. Then $\tilde{\theta}_x = 0$ on $\partial\Lambda_N$, every vertical edge in $E_N^{\circ,\ver}$ keeps its angle difference $\Delta\tilde{\theta}_e$, and every horizontal edge in $E_N^{\circ,\hor}$ picks up the uniform twist $\Delta\theta_e = \Delta\tilde{\theta}_e + \alpha$.

We expand each bond weight via the Jacobi--Anger series $\exp(b\cos\varphi) = \sum_{n\in\bZ} I_n(b) e^{i n\varphi}$ and integrate out $\tilde{\theta}_x \in [0, 2\pi)$ at every interior vertex $x \in \Lambda_N^\circ$. This gives
\[
Z_{\Lambda_N, b}^{\Dir}(\alpha) = \sum_{\substack{n : E_N^\circ \to \bZ \\ \divop n(x) = 0\ \forall x \in \Lambda_N^\circ}} \left(\prod_{e \in E_N^\circ} I_{n(e)}(b)\right)\exp\!\left(i\alpha \sum_{e \in E_N^{\circ,\hor}} n(e)\right),
\]
where edges are oriented along $+e_1$ or $+e_2$. Each active edge $e \in E_N^\circ$ crosses a unique nearest-neighbor edge $e^*$ of $B_N$: the horizontal edge $\{(x_1, x_2), (x_1+1, x_2)\} \in E_N^{\circ,\hor}$ is dual to the vertical edge $\{(x_1, x_2-1), (x_1, x_2)\}$ of $B_N$, while the vertical edge $\{(x_1, x_2), (x_1, x_2+1)\} \in E_N^{\circ,\ver}$ is dual to the horizontal edge $\{(x_1-1, x_2), (x_1, x_2)\}$ of $B_N$. Thus $E_N^\circ$ is in bijection with $E(B_N)$.

Since $B_N$ is simply connected, the condition $\divop n = 0$ on $\Lambda_N^\circ$ is equivalent to zero discrete curl around every interior plaquette of $B_N$. Hence divergence-free integer currents $n$ on $E_N^\circ$ correspond bijectively to free-boundary integer heights $\tilde{h} : B_N \to \bZ$ modulo additive constants via
\begin{align*}
n\big((x_1, x_2), (x_1+1, x_2)\big) &= \tilde{h}(x_1, x_2) - \tilde{h}(x_1, x_2 - 1), \\
n\big((x_1, x_2), (x_1, x_2+1)\big) &= \tilde{h}(x_1 - 1, x_2) - \tilde{h}(x_1, x_2).
\end{align*}
Because $I_{-k}(b) = I_k(b)$, the weight of a configuration agrees with the free-boundary Bessel height law on $B_N$ up to the factor $e^{b|E(B_N)|}$, which cancels in ratios. Moreover, the horizontal current sum telescopes in $x_2$:
\[
\sum_{e \in E_N^{\circ,\hor}} n(e) = \sum_{x_1 = 0}^{N-1}\sum_{x_2 = 1}^{N-1}\big(\tilde{h}(x_1, x_2) - \tilde{h}(x_1, x_2 - 1)\big) = \sum_{x_1 = 0}^{N-1}\big(\tilde{h}(x_1, N-1) - \tilde{h}(x_1, 0)\big) = N\langle \tilde{h}, A_{B_N}\tilde{g}_N\rangle.
\]
Here one uses that $(A_{B_N} u_2)(u_1, u_2)$ is $+1$ on the top row $u_2 = N-1$, $-1$ on the bottom row $u_2 = 0$, and $0$ on all interior rows $1 \le u_2 \le N-2$. Consequently,
\[
\frac{Z_{\Lambda_N, b}^{\Dir}(\alpha)}{Z_{\Lambda_N, b}^{\Dir}(0)} = \bE_{B_N, b}^{\free}\!\left[\exp\!\big(i\alpha N\langle \tilde{h}, A_{B_N}\tilde{g}_N\rangle\big)\right].
\]
All Fourier moments converge absolutely, so one may differentiate under the sum. By the sign symmetry $\tilde{h} \mapsto -\tilde{h}$, the first derivative at $\alpha = 0$ is zero. Differentiating twice at $\alpha = 0$ and dividing by $-N^2$ yields $\Upsilon_{\Lambda_N}^{\Dir}(b) = \Var_{B_N, b}^{\free}(\langle \tilde{h}, A_{B_N}\tilde{g}_N\rangle)$. Substituting $h = 2\pi\tilde{h}$ and using $\pi/2$-rotation symmetry of $B_N$ gives~\eqref{eq:2.2}.
\end{proof}

\begin{corollary}[Existence, Jump, Upper Bound, Strict Increase, and Right-Continuity]\label{cor:basic-upsilon}
For the two-dimensional nearest-neighbor cosine XY model:
\begin{enumerate}
\item For every $b > 0$, $\Upsilon(b) := \lim_{N\to\infty}\Upsilon_{\Lambda_N}^{\Dir}(b)$ exists, equals $\frac{1}{4\pi^2} a(b)$ where $a(b) = \lim_{N\to\infty} a_N(b)$ (see~\cite[Theorem~2.4]{Ope26c}), is finite and nondecreasing in $b$, and satisfies $\Upsilon(b) \le b$.
\item $\Upsilon(b) = 0$ for every $0 < b < b_c$, and $\Upsilon(b_c) = \frac{2}{\pi}$ (equivalently $a(b_c) = 8\pi$).
\item For every $b_c \le b_1 < b_2$,
\begin{equation}\label{eq:2.3}
\frac{1}{\Upsilon(b_1)} - \frac{1}{\Upsilon(b_2)} \ge \frac{1}{b_1} - \frac{1}{b_2} > 0.
\end{equation}
In particular, $\Upsilon$ is strictly increasing on $[b_c, \infty)$, and $a(b) > 8\pi$ (i.e., $\Upsilon(b) > 2/\pi$) for every $b > b_c$.
\item The map $b \mapsto \Upsilon(b)$ is upper semicontinuous on $(0, \infty)$ and right-continuous at every $b > 0$; in particular $\lim_{b\downarrow b_c} a(b) = 8\pi$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1)--(2) Existence and the identity $\Upsilon(b) = \frac{1}{4\pi^2} a(b)$ follow from Lemma~\ref{lem:dir-duality} and~\cite[Theorem~2.4]{Ope26c}, while monotonicity in $b$ is~\cite[Lemma~2.1]{Ope26a} (based on~\cite{RSD17,AHPS22}). Differentiating~\eqref{eq:1.1} twice at $\alpha = 0$ in the spin representation gives
\[
\Upsilon_{\Lambda_N}^{\Dir}(b) = \frac{1}{N^2}\left(b\sum_{e\in E_N^{\circ,\hor}} \bE_{\Lambda_N, b}^{\Dir}[\cos\Delta\theta_e] - b^2\Var_{\Lambda_N, b}^{\Dir}\!\Bigl(\sum_{e\in E_N^{\circ,\hor}}\sin\Delta\theta_e\Bigr)\right) \le \frac{b N(N-1)}{N^2} = b\Bigl(1 - \frac{1}{N}\Bigr).
\]
Sending $N \to \infty$ yields $\Upsilon(b) \le b$ for every $b > 0$. If $0 < b < b_c$, then $m(b) > 0$~\cite[(1.2)]{Ope26a}; if $a(b) > 0$ held, then~\cite[Proposition~4.1]{Ope26c} would force $m(b) = 0$, so $a(b) = 0$ and $\Upsilon(b) = 0$. At $b_c$,~\cite[Section~6]{Ope26c} shows $a(b_c) = 8\pi$, giving $\Upsilon(b_c) = 2/\pi$.

(3) On the free dual square $B_N$ ($N \ge 2$), apply~\cite[Lemma~2.5, (2.10)]{Ope26a} to the zero-total test function $f = A_{B_N} g_N$, whose Green energy is $G(f) = \langle A_{B_N} g_N, g_N\rangle = 1 - N^{-1}$:
\[
\frac{\partial}{\partial b} a_N(b) \ge \frac{a_N(b)^2}{4\pi^2 b^2(1 - N^{-1})}.
\]
Divide both sides by $4\pi^2$ and substitute $\Upsilon_{\Lambda_N}^{\Dir}(b) = \frac{1}{4\pi^2} a_N(b)$ to get $\partial_b(-1/\Upsilon_{\Lambda_N}^{\Dir}(b)) \ge b^{-2}(1 - N^{-1})^{-1}$. Integrate from $b_1$ to $b_2$ ($b_c \le b_1 < b_2$) and let $N \to \infty$ (since $\Upsilon_{\Lambda_N}^{\Dir}(b) \to \Upsilon(b) \ge 2/\pi > 0$); this proves~\eqref{eq:2.3} without using differentiability or the cusp. In particular, $a(b) > a(b_c) = 8\pi$ for every $b > b_c$.

(4) By the cutting-comparison bound~\cite[(5.2)]{Ope26a} (see also~\cite[(2.6)]{Ope26c}), uniformly on compact subsets of $(0, \infty)$,
\begin{equation}\label{eq:2.4}
\sqrt{a_M(b)} \le \sqrt{a_m(b)} + C\big(m^{-1} + m/M\big)^{1/2} \qquad (M \ge m \ge 1).
\end{equation}
Letting $M \to \infty$ gives $\sqrt{a(b)} = \inf_{m \ge 1}(\sqrt{a_m(b)} + C m^{-1/2})$. Each finite-volume variance $b \mapsto a_m(b)$ is real-analytic on $(0, \infty)$~\cite[Lemma~2.4]{Ope26a}, so $a$ is upper semicontinuous; since $a$ is nondecreasing, it is right-continuous at every $b > 0$.
\end{proof}

\begin{lemma}[Fixed-Temperature Torus Variance Limit and Global Continuity on $[b_c, \infty)$]\label{lem:torus-cont}
For the two-dimensional nearest-neighbor cosine XY model:
\begin{enumerate}
\item For every fixed $b > 0$, along every sequence of compatible zero-winding periodic tori $\bT_n^2 = (\bZ/n\bZ)^2$ ($n \to \infty$), the microscopic first-cosine variance satisfies $\lim_{n\to\infty}\Var_{b, n}^{\tor}(H_n)/g = a(b)$, where $H_n(h) = n^{-2}\sum_{v\in\bT_n^2} h_v\cos(2\pi v_1/n)$ and $g = 1/(8\pi^2)$.
\item The function $b \mapsto a(b)$ (hence $b \mapsto \Upsilon(b)$) is continuous on $[b_c, \infty)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Fix $b > 0$. Cutting $\bT_n^2$ along two perpendicular coordinate cycles produces the free square $B_n$. Removing edges lowers the precision and thus raises centered covariances~\cite[Lemma~2.1]{Ope26a}, so~\cite[Theorem~2.4]{Ope26c} gives $\limsup_{n\to\infty}\Var_{b, n}^{\tor}(H_n)/g \le a(b)$. When $a(b) = 0$, this forces the limit to be $0$. When $a(b) > 0$, we apply the partition-of-unity and pinned-collar argument of~\cite[Lemma~5.4]{Ope26b}. That argument uses only the fixed-$b$ free and mixed-pin Gaussian limits of~\cite[Theorems~2.4 and~3.1]{Ope26c} (which hold whenever $a(b) > 0$) and positive semidefiniteness of the covariance defect, and gives the matching lower bound $\liminf_{n\to\infty}\Var_{b, n}^{\tor}(H_n)/g \ge a(b)$.

(2) Right-continuity at $b_c$ and upper semicontinuity on $(0, \infty)$ come from Corollary~\ref{cor:basic-upsilon}(4). To check lower semicontinuity at a fixed $b > b_c$, note first that $a(b) > 8\pi$ by Corollary~\ref{cor:basic-upsilon}(3). Fix an arbitrarily small $\delta > 0$ such that $a' := (a(b)^{-1} + \delta)^{-1} > 8\pi$, and let $\epsilon \in (0, 1)$ be arbitrarily small. Consider the strengthened Bessel height law of~\cite[Section~5.1, (5.2)]{Ope26c}, obtained by adding the quadratic term $\frac{\delta}{2}\langle B_{s_0} h, A_{\cell} B_{s_0} h\rangle$ at cell side $s_0$. By~\cite[Lemma~5.4]{Ope26c}, one can choose fixed dyadic integers $q, R, t, s_0$ ($P = R^5$, $s = t s_0$, $m = q R s$) and an open neighborhood $I = I(b, \delta, \epsilon)$ of $b$ such that the exact, cutoff-free relative observation density of the strengthened law has plane and torus activities $K_m(\tilde{b})$ obeying $\|K_m(\tilde{b})\|_{m, A, V} \le \epsilon$ for all $\tilde{b} \in I$.

We now iterate the gapped RG scheme without the cosine coordinate~\cite[Section~5.4, (5.28)--(5.29)]{Ope26c} and~\cite[Proposition~8.3, (10.10)--(10.11)]{Ope26f}. In the exact Gaussian-curve coordinates $(u, B_{\rem})$ of~\cite[Lemma~10.3]{Ope26f}, one has
\[
\|B_{\rem, j+1}\| \le \big[\theta + C(|u_j| + \|B_{\rem, j}\|)\big]\|B_{\rem, j}\|, \qquad
|u_{j+1} - u_j| \le C(|u_j| + \|B_{\rem, j}\|)\|B_{\rem, j}\|
\]
for every $j \ge 0$, with no upper horizon. Taking $\epsilon$ small enough, every $\tilde{b} \in I$ obeys $\|B_{\rem, j}\| \le (\theta')^j\epsilon$ (for a fixed $\theta' < 1$), $|u_j| \le C_1\epsilon$, and $\|R_j^{\tor}\| \le C_1\epsilon$ for all $j \ge 0$. In particular, the terminal activity norm satisfies $\nu_j = |t_j| + \|R_j^{\tor}\| \le C_1'\epsilon$.

Next we apply the quantitative terminal gradient diagnostic~\cite[(10.3)]{Ope26f}, differentiating $\log\bE e^{wX} - \log\bE_{a'} e^{wX} = \frac{1}{2} t_j\langle F, A_0 F\rangle + O(\|R_j^{\tor}\| + \nu_j^2)$ twice in $w$ at $w = 0$. Along the compatible torus sequence $n_j = D m L^j$, this gives
\[
\liminf_{j\to\infty}\frac{\Var_{\tilde{b}}^{\str}\langle Y, f_{n_j}\rangle}{g} \ge a'(1 - C_2\epsilon) \qquad \forall\, \tilde{b} \in I.
\]
Here $C_1, C_2$ depend on the fixed reference $a'$ (and on $\delta$), but not on $\epsilon$. Dropping the independent observation noise changes the variance by $O((s/n_j)^2) \to 0$. Removing the added positive quadratic term $\frac{\delta}{2}\langle B_{s_0} h, A_{\cell} B_{s_0} h\rangle$ only increases the centered height variance~\cite[Lemma~2.2]{Ope26c}, so
\[
\liminf_{j\to\infty}\frac{\Var_{\tilde{b}, \tor}\langle h, B_s^* f_{n_j}\rangle}{g} \ge a'(1 - C_2\epsilon).
\]
On the other hand, the cutting upper bound from Part~(1), combined with the $O((s/n_j)^2)$ alias estimate~\cite[Lemma~3.5]{Ope26a}, gives $\limsup_{j\to\infty}\Var_{\tilde{b}, \tor}\langle h, B_s^* f_{n_j}\rangle/g \le a(\tilde{b})$. Thus $a(\tilde{b}) \ge (a(b)^{-1} + \delta)^{-1}(1 - C_2\epsilon)$ for all $\tilde{b} \in I$. Letting $\epsilon \downarrow 0$ and then $\delta \downarrow 0$ shows that $\liminf_{\tilde{b}\to b} a(\tilde{b}) \ge a(b)$.
\end{proof}

\section{Hyperbolic Flow, Square-Root Cusp, and \texorpdfstring{$A_{\XY}\cdot C_{\NK} = 1$}{A\_XY C\_NK = 1}}\label{sec:cusp}

\subsection{Sequential Moving-Parameter Compactness Entry Theorem}\label{subsec:moving-entry}

Uniform cutoff entry for Bessel heights on compact subsets of $[b_c, \infty)$ is established below by a direct sequential compactness argument over moving temperature-scale pairs $(b_k, s_k)$, avoiding any monotonicity assumption on conditional pinned laws.

\begin{theorem}[Moving-Parameter Pinned Limits and Uniform Cutoff Entry on Compact Subsets of $[b_c, \infty)$]\label{thm:moving-entry}
Fix a compact interval $J \subset [b_c, \infty)$ and put $a_{\max} := \max_{b\in J} a(b) < \infty$. For any prescribed small tube radius $\rho > 0$ and entry tolerance $\rho_{\ent} \in (0, \rho/10)$, there exist fixed geometric parameters $(q, R_0, P_0 = R_0^5, U_{\bigsub})$ (depending only on $J$, the fixed RG step factor $L$, and $\rho_{\ent}$) and a reference-mismatch tolerance $\tau_0 = \tau_0(J, L, q, R_0, P_0, U_{\bigsub}, \rho_{\ent}) > 0$ with the following properties:
\begin{enumerate}
\item \emph{(Uniform cutoff entry with controlled reference mismatch.)} There exists a single uniform threshold $s_{\min} < \infty$ such that for every $b \in J$, every reference coefficient $a' \in [8\pi, a_{\max}]$ satisfying $|a(b) - a'| \le \tau_0$, and every admissible dyadic observation side $s \ge s_{\min}$ with $m = q R_0 s = L^{j_0}$~\cite[(59)]{Ope26b}, the cutoff-entry construction of~\cite[Theorem~4.6]{Ope26b} (with $\alpha = \sqrt{a'}$, $\omega = 2\pi/\alpha$, and the normalized cutoff $\chi_s$ on $[-s, s]$ of~\cite[(35)]{Ope26b}) produces valid plane and compatible-torus ($n \ge s P_0$) activities at $(b, s; a')$ satisfying
\begin{equation}\label{eq:3.1}
\|K_{m(s)}^0(b; a')\|_{m, A, V} \le \rho_{\ent}, \qquad \|K_{G, m(s)}^0(b; a')\|_{m, A, V} \le \rho_{\ent},
\end{equation}
and for every fixed $b \in J$ and $a' = a(b)$ (zero mismatch), the marked free-square cutoff entry~\cite[Theorem~4.6(ii)]{Ope26b} holds as well.
\item \emph{(Two specialized corollaries.)}
\begin{itemize}
\item \emph{(Near criticality at fixed reference $8\pi$.)} Fixing $J_0 := [b_c, b_c + 1]$ first and taking $\tau_0 = \tau_0(J_0, L, q, R_0, P_0, U_{\bigsub}, \rho_{\ent}) > 0$ from Part~(1) on $J_0$, choosing $b_1 \in (b_c, b_c + 1]$ with $0 < a(b_1) - 8\pi \le \tau_0$ (possible by Lemma~\ref{lem:torus-cont}(2)) restricts Part~(1) uniformly to all $b \in [b_c, b_1]$, fixed reference $a' = 8\pi$, and all admissible $s \ge s_{\min}$.
\item \emph{(Compact supercritical interval at true reference $a' = a(b)$.)} On any compact interval $K = [b_1, b_2] \subset (b_c, \infty)$, Part~(1) holds uniformly for all $b \in K$, true reference $a' = a(b)$ (where $|a(b) - a'| = 0$), and all admissible $s \ge s_{\min}(K)$.
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
Each stage is verified along an arbitrary sequence $(b_k, s_k, a'_k)$ with $b_k \in J$, admissible $s_k \to \infty$, and $a'_k \in [8\pi, a_{\max}]$ satisfying $|a(b_k) - a'_k| \le \tau$ (for a small $\tau > 0$ chosen after fixing $(q, R_0, P_0, U_{\bigsub})$). Passing to a subsequence by compactness of $J \times [8\pi, a_{\max}]$, assume $b_k \to b_\infty \in J$ and $a'_k \to a'_\infty \in [8\pi, a_{\max}]$. By Lemma~\ref{lem:torus-cont}(2), $a(b_k) \to a_* := a(b_\infty) \ge 8\pi$, and $|a_* - a'_\infty| \le \tau$.

\smallskip\noindent
\emph{Free Gaussian and fractional-mean limits.} On any fixed nondegenerate axis rectangle $U$ at mesh $s_k^{-1}$, fix $\eta > 0$ and pick fixed endpoints $b_-, b_+ \in J$ with $b_- \le b_k \le b_+$ for all large $k$ (taking $b_- = b_c$ if $b_\infty = b_c$, or $b_+ = \max J$ if $b_\infty = \max J$) and $a(b_+) - a(b_-) < \eta$ (by continuity of $a$ on $J$). Monotonicity of centered real Laplace transforms in $b$~\cite[Lemma~2.1]{Ope26a} sandwiches $\log\bE_{U_k, b_k}^{\free} e^{\langle h, A_{U_k} g_k\rangle}$ between the fixed-temperature limits at $b_-$ and $b_+$~\cite[Theorem~2.4]{Ope26c}; sending $\eta \downarrow 0$ yields $\frac{a_*}{2}\int_U |\nabla g|^2$. Uniform exponential integrability on the compact interval $J$~\cite[Lemma~2.2]{Ope26a} upgrades this to all joint Gaussian moments and mean-free density smears~\cite[Lemma~5.2]{Ope26a}. For the fractional mean modulo $2\pi$, for every fixed $l \in \bZ\setminus\{0\}$ and zero-total profile $t_k$ of bounded reference cost, monotonicity and nonnegativity of centered invariant characteristic coefficients~\cite[Lemma~2.1]{Ope26a} give $0 \le w_k(l u_k + t_k; b_k) \le w_k(l u_k + t_k; b_-) \to 0$~\cite[(2.9)]{Ope26c} (since $a(b_-) \ge 8\pi > 0$), establishing joint convergence of the fractional mean modulo $2\pi$ to an independent uniform variable on $\bR/2\pi\bZ$.

\smallskip\noindent
\emph{Mixed-pin limits.} Consider any fixed mixed geometry with a fixed hard pin $p$ (possibly empty) and a fixed centered finite-rank nonnegative quadratic observation penalty (using zero-total test functions on every component with a free additive constant). By~\cite[Lemma~2.1]{Ope26a}, we sandwich the centered real Laplace transforms between the same fixed endpoints $b_- \le b_k \le b_+$ (where $a(b_+) - a(b_-) < \eta$) and apply~\cite[Theorem~3.1]{Ope26c} at both $b_-$ and $b_+$. Inverse positive-definite quadratic forms vary continuously with the positive stiffness coefficient $a \in [8\pi, a_{\max}]$ by form comparison. Letting $\eta \downarrow 0$ therefore identifies the moving-parameter centered real Laplace transform with its $a_*$-Gaussian limit, and uniform centered exponential integrability on $J$~\cite[Lemma~2.2]{Ope26a} upgrades this to all joint Gaussian moments. (On rectangles with positive-area hard pins,~\cite[Lemma~5.4]{Ope26a} also deduces the same limit from the free Gaussian limit; conditional kernels and relative pin ratios follow next.)

\smallskip\noindent
\emph{Separated-pin interactions and conditional regression.} We carry~\cite[Sections~3.2--3.6]{Ope26c} along $(b_k, s_k)$ by taking the lattice mesh limit first at each fixed finite band and probe configuration, and then refining bands and increasing band strength. No fixed-temperature limit is needed beyond the free and mixed-pin limits above and the uniform compact-$J$ bare and chain bounds:
\begin{itemize}
\item The chain-subdivision exponential moment bounds, path-anchoring Poincar\'e bounds, and sign-resampling or bad-tilt bounds of~\cite[Lemmas~2.2--2.3, (3.5)]{Ope26c} and~\cite[Lemmas~2.1--2.2]{Ope26a} hold with constants uniform over $J \subset [b_c, \infty)$.
\item In the four-ratio band decomposition~\cite[(3.18)]{Ope26c}, each ratio modifies only a fixed finite-rank confining penalty on a single pinned or unpinned mixed geometry. The mixed-pin limit identifies all four limits with the $a_*$-Gaussian determinant~\cite[Proposition~3.14]{Ope26f}.
\item Under the unpinned band law, cable-cluster exploration and the relative bound $e^{-D_{W, k}} \ge e^{-C\delta^2}\bP_{W, b_k}(S \cap \{\epsilon \le \delta\})$~\cite[(3.19)]{Ope26c} hold uniformly along $(b_k, s_k)$ from the mixed-pin limit and the uniform compact-$J$ chain bounds. Hence $D_k(H, p) \to D_{a_*}^{\Gauss}(H, p)$ for every fixed separated pair $(H, p)$ of positive-area pin regions.
\item For conditional regression at typical pin data~\cite[(3.21)--(3.24)]{Ope26c}, affine lattice-Gaussian comparison~\cite[Lemma~2.1]{Ope26a} implies $\Var_{b_k}(X_k \mid h_p = b_p;\,\text{tilt } t X_k) \ge v_{p, k}$ and $\bE_{b_k}|m_k - L_k^{(J)}|^2 \le \bE_{b_k}|X_k - L_k^{(J)}|^2 - v_{p, k}$. The mixed-pin limit sends both right-hand variances to their $a_*$-Gaussian values, so the nonnegative gap $Y_k - \exp(m_k + v_{p, k}/2) \ge 0$ (where $Y_k := \bE_{b_k}[e^{X_k} \mid h_p]$) converges to $0$ in $L^1$ on the varying probability spaces. Finite-observation probe approximation (refining probes after the lattice limit,~\cite[pp.~15 and~25--26]{Ope26c}) and the restoration event-transfer bounds of~\cite[Section~3.6]{Ope26c} follow under tilted sampling as well.
\end{itemize}

\smallskip\noindent
\emph{Verification of~\cite[Theorem~4.6]{Ope26b} under reference mismatch $|a_* - a'_\infty| \le \tau$.} Every ingredient of~\cite[Sections~4.2--4.7]{Ope26b} is checked for $a'_k \in [8\pi, a_{\max}]$:
\begin{enumerate}
\item \emph{Large-field reserve~\cite[Lemma~4.4, (47)]{Ope26b}:} Unlike the cutoff-free strengthened law of~\cite[Section~5.2]{Ope26c}, the smooth face-difference cutoff $\chi_s$ on $[-s, s]$~\cite[(35)]{Ope26b} yields the uniform site-level Gaussian tail reserve at any reference $a'_k \in [8\pi, a_{\max}]$ directly from the bare Bessel MGF $\exp(b_k(\cosh t - 1))$, with decay constant $c > 0$ uniform on $J \times [8\pi, a_{\max}]$.
\item \emph{Reference geometry and regulator reserves:} The frequency $\alpha_k = \sqrt{a'_k} \in [\sqrt{8\pi}, \sqrt{a_{\max}}]$, imaginary strip widths, finite-range covariance norms, and polynomial regulator reserves stay in compact ranges determined by $J$ and $L$. Fix $(q, R_0, P_0 = R_0^5, U_{\bigsub})$ uniformly over $J \times [8\pi, a_{\max}]$ so that in the pure-Gaussian isolation estimate~\cite[(79)]{Ope26b} the baseline Gaussian term $C P_0^C r^C e^{-c_0 R_0}(1 + E_b(w))^C$ and slack $\eta \le e^{-c_0 R_0}$ contribute strictly less than $\frac{1}{4}\rho_{\ent}$ through the pattern sum~\cite[(80)--(89)]{Ope26b}.
\item \emph{Deterministic variational mismatch bound under $|a_* - a'_\infty| \le \tau$:} With $(q, R_0, P_0, U_{\bigsub})$ fixed, there is a fixed finite list of halo and box topologies, moment orders $2 \le r \le r_{\max}$, and compact real and imaginary sets of lifted observation vectors $y$ (with compact norm bounds depending on $P_0$ and $U_{\bigsub}$ as on~\cite[p.~41]{Ope26b}, while primary guard data retain their full-pin ratio treatment on~\cite[pp.~42--44]{Ope26b}). Along $(b_k, s_k, a'_k)$, the separated-pin limits give convergence of the physical pinned laws, normalized good-box factors, and pin interactions to those of $\GFF(a_*)$, while the proxies $B_i(y)$ in~\cite[(74)--(79)]{Ope26b} converge to those of $\GFF(a'_\infty)$. Holding the physical law and centered normalizers fixed in~\cite[(76)]{Ope26b} (without reducing the full Gaussian guard to a finite vector or requiring convergence of $c_{i, s}$), only the deterministic reference energy changes between $a'_\infty$ and $a_*$. For each local graph $G$ and compact observation vector $y$, put
\[
E_t(y) := \min_v\left\{\frac{1}{t}\|\nabla v\|^2 + \|B_s v - y\|^2\right\} \qquad (t \in [8\pi, a_{\max}])
\]
(including centered hard pins). Testing $v = 0$ gives $E_t(y) \le \|y\|^2$, and testing each minimizer in the other functional gives $|E_t(y) - E_r(y)| \le \frac{|t - r|}{\min(t, r)}\|y\|^2$. On the fixed compact real and imaginary observation sets, the clipped envelope in~\cite[(76)]{Ope26b} therefore shifts by at most $C_{\fixed}\tau$ pointwise, and hence in every required $L^r$ norm. The same bound controls normalized good-box factors, isolated-tile errors~\cite[pp.~41 and~44]{Ope26b}, and centered imaginary-energy cancellation~\cite[(87)--(89)]{Ope26b} on each pinned strip piece. Thus $\omega(\tau) := C_{\fixed}\tau$ enters~\cite[(79)]{Ope26b} in the exact same slot as $\eta$. Choosing $\tau_0 = \tau_0(J, L, q, R_0, P_0, U_{\bigsub}, \rho_{\ent}) > 0$ after fixing $(q, R_0, P_0, U_{\bigsub})$ and the compact observation sets so that $\omega(\tau_0) \le \eta \le e^{-c_0 R_0}$ (including the exponentially small per-item gain), summing via~\cite[(80)--(89)]{Ope26b} yields $\|K_{m(s_k)}^0(b_k; a'_k)\| \le \frac{3}{4}\rho_{\ent} < \rho_{\ent}$ along every convergent subsequence with $|a(b_k) - a'_k| \le \tau_0$ for all large $k$.
\end{enumerate}

\smallskip\noindent
\emph{Uniform $s_{\min}$ by contradiction.} If no uniform $s_{\min}$ existed for Part~(1), there would be a sequence $(b_k, s_k, a'_k) \in J \times \{s\text{ admissible}\} \times [8\pi, a_{\max}]$ with $s_k \to \infty$ and $|a(b_k) - a'_k| \le \tau_0$ violating~\eqref{eq:3.1} for every $k$. Passing to a convergent subsequence $(b_k, a'_k) \to (b_\infty, a'_\infty)$ contradicts the cutoff-entry bound established above. At fixed $b \in J$ and $a' = a(b)$ ($\tau = 0$), the same argument establishes the marked free-square entry~\cite[Theorem~4.6(ii)]{Ope26b}, proving Part~(1). Part~(2) follows immediately from Part~(1) and Lemma~\ref{lem:torus-cont}(2).
\end{proof}

\subsection{Hyperbolic RG Flow on \texorpdfstring{$b = b_c + \varepsilon$}{b = b\_c + eps} and Small-Weighted Lyapunov Contraction}\label{subsec:hyperbolic}

Fix the single dyadic block ratio $L \ge 4$ and parameters $(D_0, R_0, q, P_0 = R_0^5)$ of~\cite[Sections~3--4]{Ope26a} (the physical constant $C_{\NK}$ defined by $\lim_{b\downarrow b_c}(\Upsilon(b) - 2/\pi)/\sqrt{b - b_c}$ is independent of this auxiliary choice of $L$). In the analytic normal coordinates $(u, Z, Q)$ of~\cite[Lemma~5.2]{Ope26b} and~\cite[Proposition~3.2]{Ope26a}, set
\begin{equation}\label{eq:3.2}
b_* = 2\log L, \qquad x = b_* u, \qquad y = \sqrt{b_* H}\, Z, \qquad W = (x, y),
\end{equation}
where $H > 0$ is the quadratic coefficient of~\cite[Lemma~5.2, (102)]{Ope26b}. By~\cite[Proposition~4.1 and Proof of Theorem~1.1]{Ope26a}, there exists $P \in (0, \infty)$ such that on the critical histories $\cH^{(k)}$ ($s_k \asymp 2^k$) across the fixed interior window of~\cite[Proposition~4.1]{Ope26a}, $\left.\partial_b W_j^{(k)}(b)\right|_{b = b_c}/j \to P q_u$ with $q_u = (1, -1/2)$, and
\begin{equation}\label{eq:3.3}
A_{\XY} = \frac{\pi\log L}{k_0}, \qquad k_0 := \sqrt{3P} \in (0, \infty).
\end{equation}

\begin{proposition}[Low-Temperature Secant, Hyperbolic Scaling Limit, and Exponential Tail Entry]\label{prop:hyperbolic}
For small $\varepsilon > 0$, set $\delta := \sqrt{\varepsilon}$, pick an admissible dyadic observation side $s_0 \asymp \varepsilon^{-1/3} = \delta^{-2/3}$ with matching index $J = \lfloor C_*\log s_0\rfloor$~\cite[Section~4.3]{Ope26a}, and let $\cH^{(0)}$ be the plane and compatible-torus history initialized at $(b_c + \varepsilon, s_0)$ at reference $a' = 8\pi$ via~\cite[Proposition~3.1]{Ope26a}, with horizon $J_{\max}(s_0) := \lfloor c_0 s_0^{7/4}\rfloor = o(s_0^2)$ (so $n_j^C e^{-c s_0^2} \le e^{-\frac{1}{2} c s_0^2}$ for all $j \le J_{\max}(s_0)$). Then:
\begin{enumerate}
\item \emph{(Temperature secant at $J$.)}
\begin{equation}\label{eq:3.4}
\frac{W_J(b_c + \varepsilon) - W_J(b_c)}{+\varepsilon} = J\big(P q_u + o(1)\big), \qquad \frac{\|Q_J(b_c + \varepsilon) - Q_J(b_c)\|}{\varepsilon} \le C,
\end{equation}
with the same uniform bound for each unbalanced torus remainder at stage $J$ behind every valid stop $J \le h \le J_{\max}(s_0)$.
\item \emph{(Hyperbolic limit on compact macroscopic intervals.)} For every fixed $0 < w_0 < W < \infty$, as $\varepsilon \downarrow 0$, all plane states $(x_j, y_j, Q_j)$ and stopped torus states for $w_0 \le \delta j \le W$ stay inside the small analytic map domain and satisfy uniformly on $w_0 \le \delta j \le W$ ($w = \delta j$):
\begin{equation}\label{eq:3.5}
\frac{x_j(b_c + \varepsilon)}{\delta} \longrightarrow k_0\coth(k_0 w), \qquad \frac{y_j(b_c + \varepsilon)}{\delta} \longrightarrow k_0\csch(k_0 w), \qquad \|Q_j(b_c + \varepsilon)\| = O(\delta^2).
\end{equation}
\item \emph{(Exponential tail entry at logarithmic time $j_1$.)} Put $C_1 := 36/k_0$ and $j_1 := \lfloor C_1\delta^{-1}\log(1/\delta)\rfloor$. Since $s_0 \asymp \delta^{-2/3}$, one has $j_1 \asymp \delta^{-1}\log(1/\delta) \ll \delta^{-7/6} \asymp s_0^{7/4} \asymp J_{\max}(s_0) \ll \delta^{-4/3} \asymp s_0^2$, so $j_1 \le J_{\max}(s_0)$ for all sufficiently small $\varepsilon > 0$. Moreover, for every fixed $\zeta_0 \in (0, 1/16)$ and all sufficiently small $\varepsilon > 0$, throughout $\frac{1}{2} j_1 \le j \le j_1$, the trajectory of $\cH^{(0)}$ stays inside the small analytic tube and satisfies
\begin{equation}\label{eq:3.6}
\bigl|x_j(b_c + \varepsilon) - k_0\delta\bigr| \le \zeta_0 k_0\delta, \qquad |y_j(b_c + \varepsilon)| + \|Q_{e, j}(b_c + \varepsilon)\| + \|Q_{o, j}(b_c + \varepsilon)\| \le \delta^{12}.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By~\cite[Proposition~3.1]{Ope26a}, $K_{s_0}(b)$ is Banach analytic on $|b - b_c| < c_{R_0} s_0^{-2}$, which contains $[b_c, b_c + \varepsilon]$ because $\varepsilon \asymp s_0^{-3} \ll s_0^{-2}$. The proof of~\cite[Lemma~4.3, (4.18)--(4.21)]{Ope26a} depends only on absolute sizes along the real segment and extends via~\cite[Lemma~4.2]{Ope26a} to every valid stop $j \le J_{\max}(s_0) = \lfloor c_0 s_0^{7/4}\rfloor = o(s_0^2)$; replacing $-\varepsilon$ by $+\varepsilon$ yields~\eqref{eq:3.4}.

(2) Write $\Delta W_i := W_i(b_c + \varepsilon) - W_i(b_c)$ and $\Delta Q_i := Q_i(b_c + \varepsilon) - Q_i(b_c)$. Combining~\cite[Lemma~4.2]{Ope26a} (late-entry critical asymptotics $W_i(b_c) = (1, 1)/i + O(i^{-2}\log(2+i))$, $\|Q_i(b_c)\| = O(i^{-2})$ through $J_{\max}(s_0)$) with the bootstrap~\cite[Proposition~4.4, (4.26)--(4.27)]{Ope26a} with sign $+\varepsilon$ gives, uniformly on $J \le i \le \eta/\delta$ for small fixed $\eta > 0$, $\Delta W_i = +\varepsilon i(P q_u + O(\eta^2) + o(1))$ and $\|\Delta Q_i\| \le C\varepsilon$. On every compact subinterval of $(0, \eta]$ ($w = \delta i$),
\[
\frac{x_i(b_c + \varepsilon)}{\delta} = \frac{1}{w} + P w + O(\eta^2 w) + o(1), \qquad \frac{y_i(b_c + \varepsilon)}{\delta} = \frac{1}{w} - \frac{P}{2} w + O(\eta^2 w) + o(1), \qquad \|Q_i\| = O(\delta^2).
\]
Linearly interpolating $(x_j/\delta, y_j/\delta)$ at $w = \delta j$,~\cite[Lemma~5.2, (102)--(105) and Lemma~5.3, (107)]{Ope26b} produce the limiting ODE $X' = -Y^2$, $Y' = -XY$ with exact invariant $X^2 - Y^2 = 2P - (-P) = +3P = k_0^2 > 0$. The unique solution on $(0, \infty)$ with $X(w), Y(w) \sim 1/w$ as $w \downarrow 0$ is $(k_0\coth(k_0 w), k_0\csch(k_0 w))$, globally bounded and strictly decreasing on $[w_0, \infty)$; ODE continuation yields~\eqref{eq:3.5} on every compact $[w_0, W] \subset (0, \infty)$.

(3) Fix $W_0$ sufficiently large that $k_0\coth(k_0 W_0) \le k_0(1 + \frac{1}{4}\zeta_0)$ and $k_0\csch(k_0 W_0) \le \min(\frac{1}{100} k_0,\, \allowbreak \gamma_0\zeta_0 k_0)$ for a small constant $\gamma_0 > 0$ chosen below, and set $j_* := \lfloor W_0/\delta\rfloor$. By Part~(2), for all sufficiently small $\varepsilon > 0$,
\begin{gather*}
x_{j_*} \in \big[k_0(1 - \zeta_0/2)\delta,\, k_0(1 + \zeta_0/2)\delta\big], \\
|y_{j_*}| \le 2 k_0\csch(k_0 W_0)\,\delta, \qquad q_{j_*} := \|Q_{e, j_*}\| + \|Q_{o, j_*}\| \le C_0\delta^2.
\end{gather*}
For $j \ge j_*$, whenever $x_j \in [\frac{7}{8} k_0\delta, 2 k_0\delta]$, $|y_j| \le \frac{1}{20} k_0\delta$, and $q_j \le \delta^{3/2}$, the sharp parity interface~\cite[Lemma~5.2, (102)--(105) and Lemma~5.3, (107)]{Ope26b} gives
\begin{align}
|x_{j+1} - x_j| &\le C\big(y_j^2 + \delta q_j + q_j^2\big), & |y_{j+1}| &\le \big(1 - \tfrac{9}{10} x_j\big)|y_j| + C\delta\|Q_{o, j}\|, \label{eq:3.7} \\
q_{j+1} &\le \vartheta_1 q_j + C_1'\big(\delta + |y_j|\big)|y_j|, \label{eq:3.8}
\end{align}
where $\vartheta_1 \in (\vartheta, 1)$ is fixed (absorbing $C q_j^2 \le C\delta^{3/2} q_j$ into $\vartheta_1 - \vartheta$ for small $\delta$).

Define the small-weighted Lyapunov functional
\begin{equation}\label{eq:3.9}
M_j := |y_j| + \lambda_0 q_j, \qquad \lambda_0 := \min\!\left(1,\, \frac{k_0}{80 C_1'}\right),
\end{equation}
independent of $\delta$. Since $W_0$ ensures $|y_{j_*}| \le \min(\frac{1}{20} k_0\delta, \delta)$ and $M_j$ strictly decreases below, $|y_j| \le \min(\frac{1}{20} k_0\delta, \delta)$ is preserved inductively alongside $x_j \ge \frac{7}{8} k_0\delta$ (so $1 - \frac{9}{10} x_j \le 1 - \frac{63}{80} k_0\delta$); enlarging $W_0$ if needed so that $\lambda_0 C_1'|y_j| \le \frac{1}{80} k_0\delta$:
\begin{itemize}
\item The coefficient of $|y_j|$ in $M_{j+1} = |y_{j+1}| + \lambda_0 q_{j+1}$ is at most
\[
1 - \frac{63}{80} k_0\delta + \lambda_0 C_1'\delta + \lambda_0 C_1'|y_j| \le 1 - \frac{63}{80} k_0\delta + \frac{1}{80} k_0\delta + \frac{1}{80} k_0\delta \le 1 - \frac{3}{4} k_0\delta.
\]
\item The coefficient of $\lambda_0 q_j$ in $M_{j+1}$ is at most $\vartheta_1 + \frac{C}{\lambda_0}\delta$, which for all sufficiently small $\delta > 0$ lies strictly below $1 - \frac{3}{4} k_0\delta$ (since $\vartheta_1 < 1$ and $\lambda_0 > 0$ are fixed independent of $\delta$).
\end{itemize}
Thus $M_{j+1} \le (1 - \frac{3}{4} k_0\delta) M_j$. Moreover,~\eqref{eq:3.8} and $q_{j_*} \le C_0\delta^2$ preserve $q_{j+1} \le \vartheta_1 q_j + C_1'(\delta + \frac{1}{20} k_0\delta)\frac{1}{20} k_0\delta \le \vartheta_1\delta^{3/2} + O(\delta^2) \le \delta^{3/2}$ inductively. Summing the $x$-drift in~\eqref{eq:3.7} with $q_i \le \lambda_0^{-1} M_i$ gives
\[
|x_j - x_{j_*}| \le C\lambda_0^{-2}\sum_{i = j_*}^{j-1}(M_i^2 + \delta M_i) \le C'\!\left(\frac{M_{j_*}^2}{\delta} + M_{j_*}\right).
\]
Since $M_{j_*} \le 3 k_0\csch(k_0 W_0)\,\delta$ for small $\delta$, picking $\gamma_0$ so that $C'((3\gamma_0\zeta_0 k_0)^2 + 3\gamma_0\zeta_0 k_0) \le \frac{1}{2}\zeta_0 k_0$ keeps $|x_j - k_0\delta| \le \zeta_0 k_0\delta$ (in particular $x_j \ge (1 - \zeta_0) k_0\delta \ge \frac{15}{16} k_0\delta > \frac{7}{8} k_0\delta$ since $\zeta_0 < 1/16$) across $[j_*, j_1]$. For every $j \in [\frac{1}{2} j_1, j_1]$ with $C_1 = 36/k_0$, one has $\frac{3}{4} k_0\delta(j - j_*) \ge 13\log(1/\delta)$ for small $\delta$, so $|y_j| + q_j \le \lambda_0^{-1} M_j \le \lambda_0^{-1} M_{j_*}\delta^{13} \le \delta^{12}$, establishing~\eqref{eq:3.6}.
\end{proof}

\subsection{Exact Pure-Gaussian Torus Readout and Shrinking-Window Closure}\label{subsec:readout}

\begin{lemma}[Pure-Gaussian Torus Deviation and Zero-$O(u^2)$ Variance Readout]\label{lem:torus-readout}
Fix a reference coefficient $a' \in [8\pi, a_{\max}]$, and let $(u_j, Z_j, Q_j)$ (or in the gapped scheme of Section~\ref{sec:gapped}, $(u_j, B_j)$) be the normal coordinates of a plane history $\cH$ initialized at admissible side $s$ ($m = q R_0 s = L^{j_0}$) staying inside the small analytic tube $|u_j| + |Z_j| + \|Q_j\| < \rho$, together with separately initialized diagnostic tori of sides $n_h = D_0 L^h \ge s P_0$. For each fixed torus stop $h$ and running index $j_0 \le i \le h$, define the torus pure-Gaussian deviation $B_{i|h}^{\tor}$ by subtracting that torus's own exact pure-Gaussian remainder $R_{i|h}^{\tor, g}(u_i)$ at parameter $u_i$ (as in~\cite[Section~5.4, p.~64]{Ope26b} and~\cite[Lemma~10.3]{Ope26f}). Then, with constants $\vartheta \in (0, 1)$ and $C < \infty$ independent of $s, i, h$:
\begin{enumerate}
\item \emph{(Zero pure-$u$ forcing in the torus deviation.)} Along every step $j_0 \le i < h$ on the fixed torus $n_h$,
\begin{equation}\label{eq:3.10}
\|B_{i+1|h}^{\tor}\| \le \vartheta\|B_{i|h}^{\tor}\| + C\rho\big(|Z_i| + \|Q_{e, i}\| + \|Q_{o, i}\|\big) + C\big(|Z_i| + \|Q_{o, i}\|\big)^2
\end{equation}
(and in the one-row gapped scheme of Section~\ref{sec:gapped}, where the cosine coordinate is omitted, $\|B_{i+1|h}^{\tor}\| \le \vartheta\|B_{i|h}^{\tor}\| + C(|u_i| + \|B_i\|)\|B_i\|$, with zero pure-$u$ term; in the near-marginal split $a' = 8\pi$,~\eqref{eq:3.10} applies with $Z_i$ retained).
\item \emph{(Exact variance readout with zero $O(u_h^2)$ error.)} At the stop $i = h$ on the torus $n_h = D_0 L^h \ge s P_0$, for $n_h^C e^{-c s^2} \le \frac{1}{2}$, the physical microscopic zero-winding torus first-cosine variance $\Var_{b, n_h}^{\tor}(H_{n_h})$~\cite[(3.29)]{Ope26a} satisfies
\begin{equation}\label{eq:3.11}
\frac{\Var_{b, n_h}^{\tor}(H_{n_h})}{g} = \frac{a'}{1 - u_h} + O\!\left(\frac{s}{n_h} + n_h^{-2} + n_h^C e^{-c s^2} + Z_h^2 + \|Q_{e, h}\| + \|Q_{o, h}\|^2 + \|B_{h|h}^{\tor}\|\right)
\end{equation}
(with the plane error replaced by $O(\|B_h\|)$ in the one-row gapped scheme of Section~\ref{sec:gapped}, as in~\eqref{eq:4.2}).
\item \emph{(Exact phase readout at the near-marginal reference $a' = 8\pi$.)} At the stop $i = h$,
\begin{equation}\label{eq:3.12}
\bE_{b, n_h}^{\tor}\!\big[e^{i\bar{h}}\big] = \tilde{p}_{h, s} Z_h + O\!\left(n_h^C e^{-c s^2} + \rho|Z_h| + \|Q_{o, h}\| + \|B_{h|h}^{\tor}\|\right),
\end{equation}
where $\tilde{p}_{h, s} > 0$ is bounded above and below uniformly in $s, h$, and $\tilde{p}_{h, s_1}/\tilde{p}_{h, s_2} = 1 + O((s_1/n_h)^2 + (s_2/n_h)^2)$ at a common stop $h$~\cite[Proposition~3.3 and Lemma~3.5]{Ope26a}.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) On the separately initialized torus of side $n_h$, initializing the pure-Gaussian perturbation $\exp(\frac{u}{2}\sum_B e_{0B})$ at entry scale $m = q R_0 s$ with no height-lattice factor generates an exact analytic torus trajectory $(u, 0, 0, R_{i|h}^{\tor, g}(u))$ fixed at constant $u$ for every step $j_0 \le i < h$~\cite[(100), p.~64]{Ope26b} and~\cite[Lemma~10.3]{Ope26f}. Splitting $B_{i+1|h}^{\tor} = (R_{i+1|h}^{\tor} - R_{i+1|h}^{\tor, g}(u_i)) + (R_{i+1|h}^{\tor, g}(u_i) - R_{i+1|h}^{\tor, g}(u_{i+1}))$, the first term obeys the balanced torus contraction (zero linear forcing from $Z$ into the remainder~\cite[Lemma~5.2]{Ope26b},~\cite[Lemma~10.6]{Ope26f}), while the second has norm $O(\rho)|u_{i+1} - u_i|$ by uniform analyticity of $R_{i+1|h}^{\tor, g}(u) = O(u^2)$~\cite[Lemma~10.3]{Ope26f} and~\cite[Lemma~5.2, (102)]{Ope26b}. This yields~\eqref{eq:3.10}.

(2) At entry side $m = q R_0 s$, modes below $m$ have been integrated out, leaving the mean-free unit-field covariance $C_{\ge m} = A^+ P_m$~\cite[(34) and (100), p.~54]{Ope26b}. By exact Gaussian completion at fixed frequency $\alpha = \sqrt{a'}$~\cite[(128)--(129), pp.~64--65]{Ope26b}, on the exact pure-Gaussian torus trajectory $(u_h, 0, 0, R_{h|h}^{\tor, g}(u_h))$ with source shift $F_{n_h, s}(w)$ from~\cite[(116)]{Ope26b}, the logarithmic correction from the remaining field equals
\[
\frac{u_h}{2}\bigl\langle A^{1/2} F_{n_h, s}(w),\ (I - u_h P_m)^{-1} A^{1/2} F_{n_h, s}(w)\bigr\rangle,
\]
where $(I - u_h P_m)^{-1}$ is uniformly bounded for small $u_h$ because $0 \le P_m \le I$ and determinants cancel. Letting $p_m$ denote the eigenvalue of $P_m$ on the microscopic first cosine $q_{n_h}$~\cite[p.~65]{Ope26b}, one has $v_{n_h, s}^0 = a' g + O(s/n_h + n_h^{-2})$, $\langle F_{n_h, s}(1), A F_{n_h, s}(1)\rangle = a' g + O(s/n_h + n_h^{-2})$, and $p_m = 1 + O((m/n_h)^2) = 1 + O((s/n_h)^2)$ (for fixed $q, R_0$). Hence the pure-Gaussian cutoff torus variance is
\[
v_{n_h, s}^0 + \frac{u_h\langle F_{n_h, s}(1), A F_{n_h, s}(1)\rangle}{1 - u_h p_m} = a' g\left(1 + \frac{u_h}{1 - u_h}\right) + O\!\left(\frac{s}{n_h} + n_h^{-2}\right) = \frac{a'}{1 - u_h}\, g + O\!\left(\frac{s}{n_h} + n_h^{-2}\right),
\]
uniformly for small $u_h$ with zero standalone $O(u_h^2)$ error. Expanding the analytic terminal cutoff variance~\cite[Proposition~3.3]{Ope26a} around $(u_h, 0, 0, R_{h|h}^{\tor, g}(u_h))$ (noting that the variance is even under the half-period parity $\phi \mapsto \phi + \pi/\alpha$, so odd coordinates enter quadratically) and removing cutoff and observation-grid noise via~\cite[Lemmas~3.4 and~3.5]{Ope26a} yields~\eqref{eq:3.11}.

(3) On the pure-Gaussian torus trajectory $(u_h, 0, 0, R_{h|h}^{\tor, g}(u_h))$, common-shift symmetry holds identically so the terminal phase expectation vanishes for all $u_h$. Expanding the analytic phase functional~\cite[Proposition~3.3]{Ope26a} around that point, converting $z_h$ to $Z_h$ via~\cite[(3.26)]{Ope26a}, and removing the independent mean-observation noise via~\cite[Lemmas~3.4 and~3.5]{Ope26a} yields~\eqref{eq:3.12}.
\end{proof}

\begin{theorem}[Exact Square-Root Cusp and Universal Cross-Transition Amplitude Product]\label{thm:cusp-amp}
For the two-dimensional nearest-neighbor cosine XY model, with $C_{\NK} := \frac{k_0}{\pi\log L} = \frac{\sqrt{3P}}{\pi\log L} \in (0, \infty)$:
\begin{equation}\label{eq:3.13}
a(b) = 8\pi + \frac{4\pi k_0}{\log L}\sqrt{b - b_c} + o\!\left(\sqrt{b - b_c}\right), \qquad \Upsilon(b) = \frac{2}{\pi} + C_{\NK}\sqrt{b - b_c} + o\!\left(\sqrt{b - b_c}\right) \qquad (b \downarrow b_c),
\end{equation}
and $A_{\XY}\cdot C_{\NK} = 1$.
\end{theorem}

\begin{proof}
Fix an arbitrary small tolerance $\zeta_0 \in (0, 1/16)$. Choose the tube radius $\rho > 0$ small enough for~\cite[Lemma~5.2]{Ope26b}, Lemma~\ref{lem:torus-readout}, and the contraction condition $\frac{C_3\rho}{1 - \vartheta} \le \frac{1}{2}$ below, fix a physical diagnostic tolerance $\tau_{\diag} > 0$ small compared to $\rho$ as required by the first-exit exclusion of~\cite[Proposition~3.6]{Ope26a}, and apply Theorem~\ref{thm:moving-entry}(2) on $J_0 = [b_c, b_c + 1]$ at fixed reference $a' = 8\pi$ to obtain $\tau_0 = \tau_0(J_0, \dots)$ and uniform threshold $s_{\min} < \infty$; choose $b_1 \in (b_c, b_c + 1]$ with $0 < a(b_1) - 8\pi \le \min(\tau_0, \frac{1}{4}\tau_{\diag})$. Take $\varepsilon > 0$ small enough that $b := b_c + \varepsilon \in (b_c, b_1]$, $s_0 \asymp \varepsilon^{-1/3} = \delta^{-2/3} \ge s_{\min}$, and Proposition~\ref{prop:hyperbolic}(3) holds with $C_1 = 36/k_0$ and $j_1 = \lfloor C_1\delta^{-1}\log(1/\delta)\rfloor$ ($\delta = \sqrt{\varepsilon}$).

Define an infinite sequence of admissible dyadic observation sides and transition indices by
\[
s_k := L^{\lceil k\log_L 2\rceil} s_0 \in [2^k s_0, L\cdot 2^k s_0), \qquad j_0 := \lceil j_1/2\rceil, \qquad j_k := 2^{k-1} j_1 \quad (k \ge 1),
\]
with $\cH^{(0)}$ at $s_0$ and each $\cH^{(k)}$ ($k \ge 1$) initialized at $(b, s_k)$ at fixed reference $a' = 8\pi$ via Theorem~\ref{thm:moving-entry}(2) (valid for every $k \ge 1$ because $s_k \ge s_0 \ge s_{\min}$), with horizon $J_{\max}(s_k) := j_{k+2} = 2^{k+1} j_1$. Here $q R_0 s_k = L^{j_{\ent}(s_k)}$ has exact integer entry index $j_{\ent}(s_k) = j_{\ent}(s_0) + \lceil k\log_L 2\rceil \in \bZ$, and since $s_k^2 \asymp 4^k\delta^{-4/3}$ while $2^{k+1} j_1 \asymp 2^k\delta^{-1}\log(1/\delta) \ll 4^k\delta^{-4/3}$ for all $k \ge 0$ and small $\delta$, every stop $h \le j_{k+2}$ satisfies
\begin{equation}\label{eq:3.14}
\frac{s_k}{n_{j_k}} \le \exp(-c' 2^k\delta^{-1}), \qquad n_h^C e^{-c s_k^2} \le \exp(-c'' 4^k\delta^{-4/3}) \qquad (k \ge 0).
\end{equation}

Put $u_* := \frac{k_0}{2\log L}\delta$ (so $b_* u_* = k_0\delta$). Let $\lambda_0 = \min(1, \frac{k_0}{80 C_1'})$ be the fixed Lyapunov weight of~\eqref{eq:3.9}, and fix a small constant $c_{\eqsub} > 0$ (chosen relative to $C_2 \ge 2$, $\lambda_0$, $\sqrt{b_* H}$, $1/(1 - \vartheta)$ so that every fixed norm-equivalence conversion below stays strictly within the stated factors). By induction on $k = 0, 1, 2, \dots$, all plane and stopped-torus states of $\cH^{(k)}$ through $j_{k+1}$ remain inside the tube of radius $\rho$, and for every $j \in [j_k, j_{k+1}]$:
\begin{equation}\label{eq:3.15}
\bigl|u_j^{(k)} - u_*\bigr| \le \Bigl(\zeta_0 + \sum_{r=1}^k 2^{-r}\delta^5\Bigr) u_*, \qquad |Z_j^{(k)}| + \|Q_{e, j}^{(k)}\| + \|Q_{o, j}^{(k)}\| + \sup_{h\in [j, j_{k+2}]} \|B_{j|h}^{\tor,(k)}\| \le 2^{-k}\delta^9.
\end{equation}

\emph{Base case $k = 0$.} Proposition~\ref{prop:hyperbolic}(3) gives $|u_j^{(0)} - u_*| \le \zeta_0 u_*$ and $|y_j^{(0)}| + q_j^{(0)} \le \delta^{12}$ on $[j_0, j_1]$ (with $M_i^{(0)} \le M_{j_*}^{(0)} e^{-\frac{3}{4} k_0\delta(i - j_*)}$ on $[j_*, j_1]$). For every $j \in [j_0, j_1]$ and every future stop $h \in [j, j_2]$ ($j_2 = 2 j_1 \le J_{\max}(s_0)$), unrolling Lemma~\ref{lem:torus-readout}(1) along that fixed torus $n_h$ from $j_* = \lfloor W_0/\delta\rfloor$ to $j$ (spanning $j - j_* \ge \frac{1}{3} j_1$ steps) against $M_i^{(0)}$ gives
\[
\sup_{h\in [j, j_2]} \|B_{j|h}^{\tor,(0)}\| \le \vartheta^{\frac{1}{3} j_1}\rho + C\rho\sum_{i = j_*}^{j-1}\vartheta^{j - 1 - i}\lambda_0^{-1} M_{j_*}^{(0)} e^{-\frac{3}{4} k_0\delta(i - j_*)} \le C'\delta^{12} \le \tfrac{1}{2}\delta^9,
\]
proving~\eqref{eq:3.15} for $k = 0$.

\emph{Inductive step $k \to k+1$.} Consider $\cH^{(k+1)}$ initialized at $s_{k+1} = L^{\lceil(k+1)\log_L 2\rceil} s_0$ with entry norm $\le \rho_{\ent}$.
\begin{enumerate}
\item \emph{No-exit through $j_{k+2}$.} At every compatible stop $n_i = D_0 L^i \ge s_{k+1} P_0$ ($i \le j_{k+2}$):
\begin{itemize}
\item By Lemma~\ref{lem:torus-cont}(1) and monotonicity of centered covariances in $b$~\cite[Lemma~2.1]{Ope26a}, $\Var_{b, n_i}^{\tor}(H_{n_i})/g$ lies between its values at $b_c$ and $b_1$, hence within $\tau_{\diag}/2$ of $8\pi$ (since $a(b_1) - 8\pi \le \frac{1}{4}\tau_{\diag}$ and $s_{\min}$ is sufficiently large, handling the finitely many pre-diagnostic steps $n_i < s_{k+1} P_0$ as on~\cite[p.~19]{Ope26a}).
\item By monotonicity and nonnegativity of centered invariant characteristic coefficients~\cite[Lemma~2.1]{Ope26a}, $0 \le \bE_{b, n_i}^{\tor}[e^{i\bar{h}}] \le \bE_{b_c, n_i}^{\tor}[e^{i\bar{h}}]$. On the canonical critical history of~\cite[Proposition~3.6]{Ope26a} covering $2^r \le i < 2^{r+1}$, combining~\cite[(3.26), (3.30), (3.32), Lemma~3.5, and (3.34)]{Ope26a} gives $\bE_{b_c, n_i}^{\tor}[e^{i\bar{h}}] = O(1/i) \to 0$, hence $0 \le \bE_{b, n_i}^{\tor}[e^{i\bar{h}}] \le \tau_{\diag}/2$ uniformly for all $i$ with $n_i \ge s_{k+1} P_0$.
\end{itemize}
The first-exit exclusion of~\cite[Proposition~3.6]{Ope26a} using Lemma~\ref{lem:torus-readout}(2)--(3) therefore keeps all plane and stopped-torus states of $\cH^{(k+1)}$ inside the tube of radius $\rho$ for every $i \le j_{k+2}$ (and every stop $h \le j_{k+3}$).
\item \emph{All-future-stops shrinking-window contraction on $[i_k, j_{k+1}]$ ($i_k := \lfloor\frac{3}{4} j_{k+1}\rfloor \in [j_k, j_{k+1}]$).} Set $\eta_k := c_{\eqsub} 2^{-(k+1)}\delta^9$. For $k = 0$, the base case gives $|Z_i^{(0)}| + q_i^{(0)} + \sup_{h\in [i, j_2]} \|B_{i|h}^{\tor,(0)}\| \le C'\delta^{12} \le \eta_0$ on $[i_0, j_1]$. For $k \ge 1$, the induction hypothesis gives $u_i^{(k)} \ge (1 - \zeta_0 - \delta^5) u_* > \frac{7}{8} u_*$ (since $\zeta_0 < 1/16$), so forward Lyapunov contraction on $[j_k, i_k]$ (length $i_k - j_k \ge \frac{1}{4} j_{k+1} - 1 = \frac{1}{2} 2^{k-1} j_1 - 1$) shrinks $M_i^{(k)}$ by $\exp(-\frac{3}{4} k_0\delta(i_k - j_k)) \le \delta^{8\cdot 2^{k-1}}$ for small $\delta$, and convolving Lemma~\ref{lem:torus-readout}(1) against this decaying envelope plus its homogeneous term $\vartheta^{i - j_k}\cdot 2^{-k}\delta^9$ yields $|Z_i^{(k)}| + q_i^{(k)} + \sup_{h\in [i, j_{k+2}]} \|B_{i|h}^{\tor,(k)}\| \le \eta_k$ across $[i_k, j_{k+1}]$ (with~\eqref{eq:3.14} errors $\ll \eta_k$).

At every stop $i \in [i_k, j_{k+1}]$, equating $\bE_{b, n_i}^{\tor}[e^{i\bar{h}}]$ computed by $\cH^{(k)}$ and $\cH^{(k+1)}$ via Lemma~\ref{lem:torus-readout}(3) gives (taking $C_2 \ge 2$)
\begin{equation}\label{eq:3.16}
|Z_i^{(k+1)}| \le C_2\Bigl(\|Q_{o, i}^{(k+1)}\| + \|B_{i|i}^{\tor,(k+1)}\| + \eta_k\Bigr) \le C_2\Bigl(\|Q_{o, i}^{(k+1)}\| + \sup_{h\in [i, j_{k+3}]}\|B_{i|h}^{\tor,(k+1)}\| + \eta_k\Bigr).
\end{equation}
Put $K_0 := \lceil 12\log_2(1/\delta) + 4k + C_4\rceil$ (with $2^{-C_4}\rho \le \frac{1}{8} c_{\eqsub}$) and $\Delta_k := \lfloor (j_{k+1} - i_k)/K_0\rfloor$. Then $2^{-K_0}\rho \le \frac{1}{8}\eta_k$ for all $k \ge 0$, while
\[
\Delta_k \ge c_5 \frac{2^k\delta^{-1}\log(1/\delta)}{12\log_2(1/\delta) + 4k + C_4} \ge c_6\frac{2^k}{k + 1}\delta^{-1}
\]
uniformly in $k \ge 0$ and small $\delta > 0$, strictly dominating $k + \log(1/\delta)$ and thus giving $C\vartheta^{\Delta_k}\rho \le \frac{1}{8}\eta_k$ uniformly for all $k \ge 0$. For $r = 0, 1, \dots, K_0$, define the all-future-stops shrinking-window supremum (as in~\cite[(4.14)--(4.15)]{Ope26a}):
\[
M_{\win}(r) := \sup_{j\in [i_k + r\Delta_k,\, j_{k+1}]}\left(\|Q_{e, j}^{(k+1)}\| + \|Q_{o, j}^{(k+1)}\| + \sup_{h\in [j, j_{k+3}]}\|B_{j|h}^{\tor,(k+1)}\|\right).
\]
For any $j \in [i_k + (r+1)\Delta_k, j_{k+1}]$ and any fixed future stop $h \in [j, j_{k+3}]$, unrolling~\cite[Lemma~5.2, (104)--(105)]{Ope26b} and Lemma~\ref{lem:torus-readout}(1) for that fixed torus $n_h$ from $i = i_k + r\Delta_k$ to $i = j$ (at least $\Delta_k$ steps, with $[i, j_{k+3}]$ shrinking as $i$ grows) and inserting~\eqref{eq:3.16} gives
\[
\|Q_{e, j}^{(k+1)}\| + \|Q_{o, j}^{(k+1)}\| + \|B_{j|h}^{\tor,(k+1)}\| \le C\vartheta^{\Delta_k}\rho + \frac{C_3\rho}{1 - \vartheta}\big(M_{\win}(r) + \eta_k\big) \le \frac{1}{2} M_{\win}(r) + \frac{5}{8}\eta_k.
\]
Taking suprema over $h \in [j, j_{k+3}]$ and $j \in [i_k + (r+1)\Delta_k, j_{k+1}]$ gives $M_{\win}(r+1) \le \frac{1}{2} M_{\win}(r) + \frac{5}{8}\eta_k$. Iterating $K_0$ times gives $M_{\win}(K_0) \le 2\eta_k$, and substituting into~\eqref{eq:3.16} at $i = j_{k+1}$ gives
\begin{equation}\label{eq:3.17}
|Z_{j_{k+1}}^{(k+1)}| + \|Q_{e, j_{k+1}}^{(k+1)}\| + \|Q_{o, j_{k+1}}^{(k+1)}\| + \sup_{h\in [j_{k+1}, j_{k+3}]}\|B_{j_{k+1}|h}^{\tor,(k+1)}\| \le 4 C_2\eta_k.
\end{equation}
\item \emph{Zero-$O(u^2)$ variance matching at $j = j_{k+1}$.} Equating $\Var_{b, n_{j_{k+1}}}^{\tor}(H_{n_{j_{k+1}}})/g$ computed by $\cH^{(k)}$ and $\cH^{(k+1)}$ via Lemma~\ref{lem:torus-readout}(2) and~\eqref{eq:3.14} yields
\[
\left|\frac{8\pi}{1 - u_{j_{k+1}}^{(k+1)}} - \frac{8\pi}{1 - u_{j_{k+1}}^{(k)}}\right| \le C\big(2^{-k}\delta^9 + e^{-c' 2^k\delta^{-1}} + e^{-c'' 4^k\delta^{-4/3}}\big) \le 2\pi\cdot 2^{-(k+1)}\delta^5 u_*,
\]
whence $|u_{j_{k+1}}^{(k+1)} - u_{j_{k+1}}^{(k)}| \le \frac{1}{2} 2^{-(k+1)}\delta^5 u_*$.
\item \emph{Forward propagation of $\cH^{(k+1)}$ on $[j_{k+1}, j_{k+2}]$.} Starting at $j_{k+1}$ with $u_{j_{k+1}}^{(k+1)} \ge (1 - \zeta_0 - \delta^5) u_* > \frac{7}{8} u_*$ and~\eqref{eq:3.17}, the small-weighted Lyapunov contraction of Proposition~\ref{prop:hyperbolic}(3) keeps $M_j^{(k+1)} \le M_{j_{k+1}}^{(k+1)} e^{-\frac{3}{4} k_0\delta(j - j_{k+1})}$ across $[j_{k+1}, j_{k+2}]$ (with $\sum_{j = j_{k+1}}^{j_{k+2}-1}|u_{j+1}^{(k+1)} - u_j^{(k+1)}| \le \frac{1}{2} 2^{-(k+1)}\delta^5 u_*$). Meanwhile, for every $j \in [j_{k+1}, j_{k+2}]$ and every $h \in [j, j_{k+3}]$, unrolling Lemma~\ref{lem:torus-readout}(1) on that fixed torus $n_h$ from $j_{k+1}$ (where $\|B_{j_{k+1}|h}^{\tor,(k+1)}\| \le 4 C_2\eta_k$ by~\eqref{eq:3.17}) gives
\[
\|B_{j|h}^{\tor,(k+1)}\| \le \vartheta^{j - j_{k+1}}\cdot 4 C_2\eta_k + \frac{C\rho}{1 - \vartheta}\lambda_0^{-1} M_{j_{k+1}}^{(k+1)}.
\]
Choosing $c_{\eqsub}$ sufficiently small relative to $C_2, \lambda_0, \sqrt{b_* H}, 1/(1 - \vartheta)$ forces the full left-hand side of~\eqref{eq:3.15} below $2^{-(k+1)}\delta^9$ on $[j_{k+1}, j_{k+2}]$, closing the induction for all $k \ge 0$.
\end{enumerate}

\emph{Passage to $k \to \infty$.} At fixed $b = b_c + \varepsilon$, along the compatible torus sides $n_{j_k} = D_0 L^{j_k} \to \infty$, Lemma~\ref{lem:torus-cont}(1) gives $\lim_{k\to\infty}\Var_{b, n_{j_k}}^{\tor}(H_{n_{j_k}})/g = a(b)$. By Lemma~\ref{lem:torus-readout}(2) and~\eqref{eq:3.15},
\[
\lim_{k\to\infty}\left|\frac{\Var_{b, n_{j_k}}^{\tor}(H_{n_{j_k}})}{g} - \frac{8\pi}{1 - u_{j_k}^{(k)}}\right| = 0,
\]
while $|u_{j_k}^{(k)} - u_*| \le (\zeta_0 + \delta^5) u_*$. Hence $|a(b_c + \varepsilon) - \frac{8\pi}{1 - u_*}| \le 16\pi(\zeta_0 + \delta^5) u_*$. Since $\frac{8\pi}{1 - u_*} = 8\pi + \frac{4\pi k_0}{\log L}\sqrt{\varepsilon} + O(\varepsilon)$ and $\zeta_0 \in (0, 1/16)$ is arbitrary, $\lim_{\varepsilon\downarrow 0}(a(b_c + \varepsilon) - 8\pi)/\sqrt{\varepsilon} = \frac{4\pi k_0}{\log L}$. Dividing by $4\pi^2$ (Corollary~\ref{cor:basic-upsilon}(1)) yields~\eqref{eq:3.13} with $C_{\NK} = \frac{k_0}{\pi\log L}$. Combining with~\eqref{eq:3.3} gives $A_{\XY}\cdot C_{\NK} = 1$, proving Theorem~\ref{thm:amp-product} and the jump and cusp assertions of Theorem~\ref{thm:nk-jump}.
\end{proof}

\section{Gapped Renormalization and \texorpdfstring{$C^1$}{C1} Regularity on \texorpdfstring{$(b_c, \infty)$}{(b\_c, infinity)}}\label{sec:gapped}

Fix any compact interval $K = [b_1, b_2] \subset (b_c, \infty)$, put $a_{\min} := a(b_1) > 8\pi$ (Corollary~\ref{cor:basic-upsilon}(3)) and $a_{\max} := a(b_2) < \infty$, and choose $\eta_0 > 0$ with $a_{\min} - \eta_0 > 8\pi$. After fixing $K$ (or the enlarged interval $K'$ in Theorem~\ref{thm:c1}), pick a single dyadic step factor $L = L(K) \ge 4$ large enough that $\sup_{a'\in [a_{\min}-\eta_0, a_{\max}+\eta_0]} L^{2 - a'/(4\pi)} \le \theta_0 < 1$ and that the local-map norm bounds of~\cite[Proposition~8.3]{Ope26f} hold uniformly across $[a_{\min}-\eta_0, a_{\max}+\eta_0]$ (the physical stiffness $a(b)$ is independent of this auxiliary choice of $L$).

\begin{proposition}[Uniform Gapped True-Reference Analytic Initialization on Compact $K \subset (b_c, \infty)$]\label{prop:gapped-init}
For every sufficiently small tube radius $\rho > 0$, there exist fixed parameters $(q, R_0, P_0 = R_0^5)$, constants $c_{R_0} > 0$, $C < \infty$, $\theta' \in (\theta_0, 1)$, and a uniform entry threshold $s_{\min}(K) < \infty$ such that for every $b \in K$ and every admissible dyadic $s \ge s_{\min}(K)$ with $m = q R_0 s = L^{j_0}$:
\begin{enumerate}
\item \emph{(Complex-parameter analytic initialization.)} At true reference $a' = a(b) \in [a_{\min}, a_{\max}]$, the plane and compatible-torus (side $n \ge s P_0$) cutoff entry activities $K_s(b'; a')$ extend Banach-analytically to the complex disk $\cD_s(b) := \{b' \in \bC : |b' - b| < c_{R_0} s^{-2}\}$ with $\|K_s(b'; a')\|_{L^{j_0}, s} \le \rho$, are real on real fields for real $b'$, satisfy $\|\partial_{b'}^r K_s(b'; a')\| \le C_r s^{2r}$ ($r \ge 1$) on $|b' - b| \le \frac{1}{2} c_{R_0} s^{-2}$, and give an exact cutoff partition representation for real $b' \in \cD_s(b)$.
\item \emph{(One-row gapped contraction on exact Gaussian-curve coordinates.)} In the gapped RG scheme omitting the cosine coordinate~\cite[Proposition~8.3 and Section~10.1]{Ope26f} with exact Gaussian-curve coordinates $(u, B)$~\cite[Lemma~10.3, (10.6)]{Ope26f} and pure-subtracted torus deviation $B_{j|h}^{\tor}$ (Lemma~\ref{lem:torus-readout}), uniformly on $|u| + \|B\| < \rho_{\map}$ and across all $a' \in [a_{\min}-\eta_0, a_{\max}+\eta_0]$,
\begin{equation}\label{eq:4.1}
\begin{gathered}
\|B_{j+1}\| \le \theta'\|B_j\|, \qquad |u_{j+1} - u_j| \le C(|u_j| + \|B_j\|)\|B_j\|, \\
\|B_{j+1|h}^{\tor}\| \le \theta'\|B_{j|h}^{\tor}\| + C(|u_j| + \|B_j\|)\|B_j\|.
\end{gathered}
\end{equation}
\item \emph{(Cutoff error and exact torus variance readout.)} For every real $b' \in \cD_s(b)$ and every compatible torus side $n_J = D_0 L^J \ge s P_0$ (with absolute index $J \ge j_0$) satisfying $\log n_J = o(s^2)$, the cutoff variance error obeys $C n_J^C e^{-c_{\cut} s^2}$~\cite[Lemma~3.4]{Ope26a}, and
\begin{equation}\label{eq:4.2}
\frac{\Var_{b', n_J}^{\tor}(H_{n_J})}{g} = \frac{a'}{1 - u_J} + O\!\left(\|B_J\| + \|B_{J|J}^{\tor}\| + \frac{s}{n_J} + n_J^{-2} + n_J^C e^{-c_{\cut} s^2}\right).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Pick a slightly larger compact interval $K'' \subset (b_c, \infty)$ containing $K$ in its interior. By Theorem~\ref{thm:moving-entry}(1) on $K''$, one has uniform real pattern bounds at every $(b', s; a(b))$ with $b \in K$, $b' \in K''$, $|a(b') - a(b)| \le \tau_0$, and admissible $s \ge s_{\min}(K'')$. Holding $a' = a(b)$ fixed, we apply the complex-majorant and two-constants argument of~\cite[Lemmas~2.3--2.4, pp.~11--14, and Proposition~3.1]{Ope26a}, which controls large-halo complex perturbations uniformly from the real pattern bounds on $K''$ rather than finite-volume likelihood alone. This extends $K_s(b'; a(b))$ Banach-analytically to $\cD_s(b)$ with the stated norm and derivative bounds, proving Part~(1).

For Part~(2), note that $\lambda_j(a') = L^{2 - a'/(4\pi)} + O(e^{-cj}) \le \theta_0 + O(e^{-cj}) < 1$ contracts strictly, so~\cite[Proposition~8.3, Lemma~10.3, and Proposition~10.5, (10.10)--(10.11)]{Ope26f} give~\eqref{eq:4.1}. Part~(3) follows from Lemma~\ref{lem:torus-readout}(2) together with~\cite[Lemma~3.4]{Ope26a}.
\end{proof}

\begin{theorem}[Uniform Exponential Decay of Gapped Histories on Compact $K \subset (b_c, \infty)$]\label{thm:gapped-decay}
Fix any compact interval $K \subset (b_c, \infty)$ and choose an intermediate contraction rate $\theta'' \in (\theta', 1)$ (where $\theta' = \theta'(K) \in (0, 1)$ comes from Proposition~\ref{prop:gapped-init}). For each $b \in K$, let $\cH^{(k)}$ ($k = 0, 1, 2, \dots$) be the overlapping family of true-reference histories initialized via Proposition~\ref{prop:gapped-init} at admissible sides $s_k = L^k s_0$ ($s_0 \ge s_{\min}(K)$, so $q R_0 s_k = L^{j_0(k)}$ has exact integer entry index $j_0(k) = j_0(0) + k$). Then there exist constants $C_K < \infty$ and $c_2 = c_2(K) > 0$, uniform over all $b \in K$, such that for every $k \ge 0$, the limit $u_\infty^{(k)}(b) := \lim_{J\to\infty} u_J^{(k)}(b)$ exists and satisfies
\begin{equation}\label{eq:4.3}
\bigl|u_\infty^{(k)}(b)\bigr| \le C_K e^{-c_2 s_k^{3/2}}, \qquad \bigl|u_J^{(k)}(b) - u_\infty^{(k)}(b)\bigr| + \|B_J^{(k)}(b)\| + \|B_{J|H}^{\tor,(k)}(b)\| \le C_K(\theta'')^{J - j_0(k)}
\end{equation}
for every absolute index $J \ge j_0(k)$ and every compatible torus stop $H \ge J$.
\end{theorem}

\begin{proof}
Choose $\rho$ small enough that $C_0\rho(1 + C/(1 - \theta')) < \rho_{\map}$. Iterating~\eqref{eq:4.1} from $j_0(k)$ shows that $\|B_J^{(k)}\| \le C_0\rho(\theta')^{J - j_0(k)}$, that $u_\infty^{(k)}$ exists, and that $|u_J^{(k)} - u_\infty^{(k)}| \le C_2(\theta')^{J - j_0(k)}$. Convolving the torus recursion in~\eqref{eq:4.1} with rate $\theta'$ then gives
\[
\|B_{J|H}^{\tor,(k)}\| \le C_1\rho\bigl(J - j_0(k) + 1\bigr)(\theta')^{J - j_0(k)} \le C_K(\theta'')^{J - j_0(k)},
\]
absorbing the linear prefactor $J - j_0(k) + 1$ into $(\theta''/\theta')^{J - j_0(k)}$. All bounds are uniform in $b \in K$.

To estimate $|u_\infty^{(k)}|$, set $J_*(k) := j_0(k+1) + \lfloor s_k^{3/2}\rfloor$ and take the common physical torus side $n_{J_*(k)} := D_0 L^{J_*(k)}$. Note that $\log n_{J_*(k)} = O(s_k^{3/2}) = o(s_k^2)$. Hence~\cite[Lemma~3.4]{Ope26a} applies on the torus of side $n_{J_*(k)}$ for both $\cH^{(k)}$ and $\cH^{(k+1)}$: the cutoff error is $C n_{J_*(k)}^C e^{-c_{\cut} s_k^2} \le C' e^{-\frac{1}{2} c_{\cut} s_k^2}$, the alias error is $s_{k+1}/n_{J_*(k)} = O(L^{-s_k^{3/2}})$, and the RG tail is $(\theta'')^{J_*(k) - j_0(k+1)} = (\theta'')^{\lfloor s_k^{3/2}\rfloor}$.

We now equate $\Var_{b, n_{J_*(k)}}^{\tor}(H_{n_{J_*(k)}})/g$ evaluated via~\eqref{eq:4.2} for $\cH^{(k)}$ and for $\cH^{(k+1)}$. This gives
\[
\left|\frac{a(b)}{1 - u_{J_*(k)}^{(k)}} - \frac{a(b)}{1 - u_{J_*(k)}^{(k+1)}}\right| \le C_3 e^{-c_2 s_k^{3/2}}
\]
uniformly over $b \in K$, so $|u_\infty^{(k)} - u_\infty^{(k+1)}| \le C_4 e^{-c_2 s_k^{3/2}}$ for every $k \ge 0$. As $k \to \infty$, Lemma~\ref{lem:torus-cont}(1) says that $\Var_{b, n_{J_*(k)}}^{\tor}(H_{n_{J_*(k)}})/g \to a(b)$, whereas~\eqref{eq:4.2} evaluates the same quantity as $\frac{a(b)}{1 - u_\infty^{(k)}} + O(e^{-c_2 s_k^{3/2}})$. Therefore $\lim_{k\to\infty} u_\infty^{(k)} = 0$. Summing the differences from $k$ to $\infty$ yields $|u_\infty^{(k)}(b)| \le \sum_{r=k}^\infty C_4 e^{-c_2 L^{3r/2} s_0^{3/2}} \le C_K e^{-c_2 s_k^{3/2}}$ uniformly for $b \in K$.
\end{proof}

\begin{remark}
In Section~\ref{sec:low-temp}, the paired-square magnetic renormalization uses this identical one-row gapped no-cosine bulk prescription $(t^{\true}, R^{\gap})$ at the same fixed $L$ and the same~\cite[Theorem~4.6]{Ope26b} cutoff preparation, needing only the single-row gradient balance~\cite[(8.17)]{Ope26f} and avoiding any scheme or cutoff-preparation mismatch between Sections~\ref{sec:gapped} and~\ref{sec:low-temp} across $(b_c, \infty)$.
\end{remark}

\begin{theorem}[$C^1$ Regularity and Pointwise Quantitative Strict Increase on $(b_c, \infty)$]\label{thm:c1}
For the two-dimensional nearest-neighbor cosine XY model, $\Upsilon \in C^1((b_c, \infty))$, and for every $b > b_c$,
\begin{equation}\label{eq:4.4}
\Upsilon'(b) \ge \frac{\Upsilon(b)^2}{b^2} > 0.
\end{equation}
\end{theorem}

\begin{proof}
Fix any compact interval $K = [b_1, b_2] \subset (b_c, \infty)$ and a slightly larger compact interval $K' = [b_1', b_2'] \subset (b_c, \infty)$ containing $K$ in its interior. Let $s_{\min}, c_{R_0}, \theta'', c_2, C_{K'}$ be the uniform constants of Proposition~\ref{prop:gapped-init} and Theorem~\ref{thm:gapped-decay} on $K'$. For any $b \in K$, any admissible dyadic $s \ge s_{\min}$, and any $b' \in \cD_s(b) = \{|b' - b| < c_{R_0} s^{-2}\}$, initializing at $(b', s)$ with fixed reference $a' = a(b)$ and iterating~\eqref{eq:4.1} defines a uniformly convergent sequence of holomorphic functions $u_J^{(s)}(b'; a(b))$ on $\cD_s(b)$ with holomorphic limit $u_\infty^{(s)}(b'; a(b))$ bounded in modulus by $C_0\rho_{\map}$. Define the holomorphic function
\[
\Phi_s(b'; b) := \frac{a(b)}{1 - u_\infty^{(s)}(b'; a(b))} \qquad (b' \in \cD_s(b)).
\]
By Cauchy's integral formula on $|b' - b| \le \frac{1}{2} c_{R_0} s^{-2}$, $|\partial_{b'}^r\Phi_s(b'; b)| \le C_r s^{2r}$ ($r = 1, 2$) uniformly over $b \in K$ and $s \ge s_{\min}$.

For any real $b' \in K'$ with $|b' - b| \le \frac{1}{2} c_{R_0} s^{-2}$, compare the single-scale history initialized at $(b', s)$ (reference $a(b)$) with the single true-reference history initialized at $(b', L s)$ (reference $a(b')$, from Theorem~\ref{thm:gapped-decay} on $K'$) at the common absolute stop $J_*(s) := j_0(L s) + \lfloor s^{3/2}\rfloor$ (where $\log n_{J_*(s)} = O(s^{3/2}) = o(s^2)$ verbatim for~\cite[Lemma~3.4]{Ope26a}). Equating $\Var_{b', n_{J_*(s)}}^{\tor}(H_{n_{J_*(s)}})/g$ via~\eqref{eq:4.2} and using Theorem~\ref{thm:gapped-decay}'s bound $|u_\infty^{(L s)}(b')| \le C_{K'} e^{-c_2 (L s)^{3/2}}$ gives
\begin{equation}\label{eq:4.5}
\bigl|a(b') - \Phi_s(b'; b)\bigr| \le C_* e^{-c_* s^{3/2}} \qquad \forall\, b \in K,\ \forall\, b' \in \bR \text{ with } |b' - b| \le \tfrac{1}{2} c_{R_0} s^{-2},
\end{equation}
with $C_*, c_* > 0$ uniform over $b \in K$ and admissible $s \ge s_{\min}$.

Put $\psi_s(b) := \left.\partial_{b'}\Phi_s(b'; b)\right|_{b' = b}$ for $b \in K$. For any real $h \neq 0$ with $|h| \le \frac{1}{2} c_{R_0} s^{-2}$, Taylor's theorem for $\Phi_s(\cdot; b)$ combined with~\eqref{eq:4.5} at $b' = b$ and $b' = b + h$ yields
\begin{equation}\label{eq:4.6}
\left|\frac{a(b + h) - a(b)}{h} - \psi_s(b)\right| \le C_2 s^4 |h| + \frac{2 C_* e^{-c_* s^{3/2}}}{|h|}.
\end{equation}
Applying~\eqref{eq:4.6} to $s$ and $L s$ with $h = s^{-5}$ (valid for all large $s$ because $s^{-5} \le \frac{1}{2} c_{R_0}(L s)^{-2}$) and subtracting yields
\[
\bigl|\psi_{L s}(b) - \psi_s(b)\bigr| \le (L^4 + 1) C_2 s^{-1} + 4 C_* s^5 e^{-c_* s^{3/2}} \le C' s^{-1} \qquad \forall\, b \in K.
\]
Summing along $s_k = L^k s_0$ shows $\{\psi_{s_k}\}$ is uniformly Cauchy on $K$, hence converges uniformly on $K$ to a limit function $\psi : K \to \bR$ with $\sup_{b\in K}|\psi_s(b) - \psi(b)| \le \frac{L}{L - 1} C' s^{-1}$. For any $b \in K$ and sufficiently small real $h \neq 0$, choosing the unique admissible $s(h) \in [|h|^{-1/5}, L|h|^{-1/5})$ in~\eqref{eq:4.6} gives
\[
\sup_{b\in K}\left|\frac{a(b + h) - a(b)}{h} - \psi(b)\right| \le L^4 C_2 |h|^{1/5} + \frac{2 C_* e^{-c_* |h|^{-3/10}}}{|h|} + \frac{L}{L - 1} C' |h|^{1/5} \xrightarrow{\; h \to 0\;} 0.
\]
Thus $a$ is differentiable on $K$ with derivative $a' = \psi$. Since $a$ is continuous on $K'$ by Lemma~\ref{lem:torus-cont}(2), each difference quotient $b \mapsto (a(b + h) - a(b))/h$ is continuous on $K$. Uniform convergence on $K$ then shows that $\psi = a'$ is continuous on $K$, without needing any varying-period Banach norm continuity. As $K \subset (b_c, \infty)$ was arbitrary, it follows that $\Upsilon = a/(4\pi^2) \in C^1((b_c, \infty))$. Finally, we divide the integrated bound~\eqref{eq:2.3} of Corollary~\ref{cor:basic-upsilon}(3) by $b_2 - b_1$ and send $b_2 \downarrow b_1 > b_c$ to obtain~\eqref{eq:4.4}.
\end{proof}

\section{The Prokof'ev--Svistunov--Hasenbusch Twisted-Torus Universal Jump}\label{sec:torus}

\subsection{Exact Periodic-Torus Fourier Duality and Uniform Exponential-Moment Winding Bounds}\label{subsec:torus-duality}

Let $L_1, L_2 \ge 2$ be integers. On the discrete rectangular torus $\bT_{L_1, L_2}^2 = (\bZ/L_1\bZ) \times (\bZ/L_2\bZ)$, place one positively oriented horizontal bond $e = (x, x + e_1)$ and one positively oriented vertical bond $e = (x, x + e_2)$ at each vertex $x$ (treating parallel bonds as distinct if $L_1 = 2$ or $L_2 = 2$). We expand every bond weight in~\eqref{eq:1.6} into its Jacobi--Anger series and integrate over all $\tilde{\theta}_x \in [0, 2\pi)$. The angular integrals restrict the sum to integer edge currents $n$ with $\divop n(x) = 0$ at every vertex $x \in \bT_{L_1, L_2}^2$.

Now pass to the dual $1$-form $n^*$ on the dual torus $\bT_{L_1, L_2}^{2,*}$: set $n^*(e^*) = n(e)$ on the positively oriented vertical dual edge $e^* = ((x_1, x_2 - 1), (x_1, x_2))$ crossing the primal horizontal bond $e = (x, x + e_1)$, and set $n^*(e^*) = -n(e)$ on the positively oriented horizontal dual edge $e^* = ((x_1 - 1, x_2), (x_1, x_2))$ crossing the primal vertical bond $e = (x, x + e_2)$. Under this rotation, $\divop n(x) = 0$ says precisely that $n^*$ has zero discrete curl around the dual plaquette centered at $x$.

For each period pair $(m_1, m_2) \in \bZ^2$, let $\tilde{\alpha}_{m_1, m_2}$ be the deterministic integral seam $1$-form on $\bT_{L_1, L_2}^{2,*}$ equal to $m_1$ on each horizontal dual edge across the vertical seam $x_1 = L_1 - 1 \to 0$, equal to $m_2$ on each vertical dual edge across the horizontal seam $x_2 = L_2 - 1 \to 0$, and $0$ elsewhere. Any closed integer $1$-form $n^*$ on $\bT_{L_1, L_2}^{2,*}$ splits uniquely (up to adding a constant to $\tilde{h}$) as $n^* = \nabla\tilde{h} + \tilde{\alpha}_{m_1, m_2}$, where $\tilde{h} : \bT_{L_1, L_2}^{2,*} \to \bZ$ is single-valued and $(m_1, m_2) \in \bZ^2$ are the periods along $(e_1, e_2)$. Summing $n(e)$ over all $L_1 L_2$ positively oriented primal horizontal bonds is the same as summing $n^*$ around all $L_1$ vertical dual cycles, so $\sum_{e\parallel e_1} n(e) = L_1 m_2$ and hence $(\phi/L_1)\sum_{e\parallel e_1} n(e) = \phi m_2$. Define
\[
Z_{L_1, L_2, b}^{\dual}(m_1, m_2) := \sum_{\tilde{h}\in\bZ^{\bT_{L_1, L_2}^{2,*}}/\bZ}\prod_{e^*} p_b\!\big(\nabla_{e^*}\tilde{h} + \tilde{\alpha}_{m_1, m_2}(e^*)\big).
\]
This produces the finite-volume periodic Fourier duality identity
\begin{equation}\label{eq:5.1}
\frac{Z_{L_1, L_2, b}^{\tw}(\phi)}{Z_{L_1, L_2, b}^{\tw}(0)} = \frac{\sum_{m_1, m_2\in\bZ} Z_{L_1, L_2, b}^{\dual}(m_1, m_2)\, e^{i\phi m_2}}{\sum_{m_1, m_2\in\bZ} Z_{L_1, L_2, b}^{\dual}(m_1, m_2)} = \bE_{\bT_{L_1, L_2}^2, b}\bigl[e^{i\phi m_2}\bigr].
\end{equation}
Since $\bE[m_2] = 0$ by the reflection symmetry $(m_1, m_2) \mapsto (-m_1, -m_2)$, differentiating twice at $\phi = 0$ gives
\begin{equation}\label{eq:5.2}
\Upsilon_{L_1, L_2}^{\tw}(b) = \frac{L_1}{L_2}\,\bE_{\bT_{L_1, L_2}^2, b}\bigl[m_2^2\bigr].
\end{equation}

\begin{lemma}[Uniform Exponential-Moment Bound via Complex Contour Shift]\label{lem:contour-mgf}
For every $b > 0$, every $L_1, L_2 \ge 2$, and every $\lambda \in \bR$, the torus winding numbers $(m_1, m_2)$ under the dual cosine XY law on $\bT_{L_1, L_2}^2$ satisfy
\begin{equation}\label{eq:5.3}
\begin{aligned}
\bE_{\bT_{L_1, L_2}^2, b}\bigl[e^{-\lambda m_2}\bigr] &\le \exp\!\Bigl(b L_1 L_2\bigl(\cosh(\lambda/L_1) - 1\bigr)\Bigr), \\
\bE_{\bT_{L_1, L_2}^2, b}\bigl[e^{-\lambda m_1}\bigr] &\le \exp\!\Bigl(b L_1 L_2\bigl(\cosh(\lambda/L_2) - 1\bigr)\Bigr).
\end{aligned}
\end{equation}
Consequently, along any sequence $L_1, L_2 \to \infty$ with $L_2/L_1 \to \tau \in (0, \infty)$, $\sup_{L_1, L_2}\bE[e^{\lambda_0(|m_1| + |m_2|)}] < \infty$ for every fixed $\lambda_0 > 0$; in particular, the laws of $(m_1, m_2)$ are tight and $\{m_2^2\}$ is uniformly integrable.
\end{lemma}

\begin{proof}
Using the power series $I_k(b) = \sum_{r=0}^\infty \frac{(b/2)^{|k| + 2r}}{r!(|k| + r)!}$ together with $|k|!\, r! \le (|k| + r)!$, one has
\[
I_k(b) \le I_0(b)\,\frac{(b/2)^{|k|}}{|k|!} \qquad \forall\, k \in \bZ,\ b > 0
\]
(see~\cite[p.~36]{Ope26d}). Therefore the dual sum in~\eqref{eq:5.1} converges absolutely and uniformly on compact subsets of $\phi \in \bC$. On the other hand, the finite-dimensional integral~\eqref{eq:1.6} is an entire function of $\phi \in \bC$, so~\eqref{eq:5.1} extends to all $\phi \in \bC$ by analytic continuation.

Evaluate at $\phi = i\lambda$ ($\lambda \in \bR$) to get $\bE[e^{-\lambda m_2}] = Z_{L_1, L_2, b}^{\tw}(i\lambda)/Z_{L_1, L_2, b}^{\tw}(0)$. On each of the $L_1 L_2$ horizontal bonds $e \parallel e_1$ in~\eqref{eq:1.6},
\[
\operatorname{Re}\cos\!\left(\Delta\tilde{\theta}_e + \frac{i\lambda}{L_1}\right) = \cos(\Delta\tilde{\theta}_e)\cosh\!\left(\frac{\lambda}{L_1}\right) \le \cos(\Delta\tilde{\theta}_e) + \left(\cosh\!\left(\frac{\lambda}{L_1}\right) - 1\right),
\]
since $\cosh(\lambda/L_1) \ge 1$ and $\cos(\Delta\tilde{\theta}_e) \le 1$. Taking absolute values inside the integral~\eqref{eq:1.6} shows that $|Z_{L_1, L_2, b}^{\tw}(i\lambda)| \le \exp(b L_1 L_2(\cosh(\lambda/L_1) - 1)) Z_{L_1, L_2, b}^{\tw}(0)$. This proves the first inequality in~\eqref{eq:5.3}, and a $\pi/2$ rotation gives the second.

When $L_1, L_2 \to \infty$ with $L_2/L_1 \to \tau$, for any fixed $\lambda_0 > 0$ one has $b L_1 L_2(\cosh(2\lambda_0/L_1) - 1) \to 2 b\tau\lambda_0^2$ and $b L_1 L_2(\cosh(2\lambda_0/L_2) - 1) \to 2 b\lambda_0^2/\tau$. By Cauchy--Schwarz, $\sup_{L_1, L_2}\bE[e^{\lambda_0(|m_1| + |m_2|)}] < \infty$, which implies tightness of $(m_1, m_2)$ and uniform integrability of $m_2^2$.
\end{proof}

\subsection{Free Gaussian Limit, Uniform Fractional Mean, and Separated-Pin Localization on Zero-Winding Cylinders}\label{subsec:cylinder}

For the two-stage confined restoration in Section~\ref{subsec:torus-proof}, one needs the centered (zero-winding) cylinder height and pin-localization limits. We derive them from the planar results~\cite[Theorems~2.4, 3.1, and~3.2]{Ope26c}.

Fix an aspect ratio $\tau \in (0, \infty)$ and integer torus dimensions $L_1, L_2 \to \infty$ with $\tau_L := L_2/L_1 \to \tau$ (no rate of convergence is assumed). Given fixed integers $M_1, M_2 \ge 1$, divide the continuum torus $\bT_{1, \tau}^2 = (\bR/\bZ) \times (\bR/\tau\bZ)$ into an $M_1 \times M_2$ grid of $d_1 \times d_2$ cells ($d_1 := 1/M_1$, $d_2 := \tau/M_2$). Map $\bT_{1, \tau}^2$ onto the mesh-scaled torus $\bT_{1, \tau_L}^2 = (\bR/\bZ) \times (\bR/\tau_L\bZ)$ by the linear vertical pullback $\Phi_L(x_1, x_2) := (x_1, (\tau_L/\tau) x_2)$.

On the discrete dual torus $\bT_{L_1, L_2}^{2,*}$, partition $\{0, \dots, L_1 - 1\}$ into $M_1$ contiguous blocks of lengths $\lfloor L_1/M_1\rfloor$ or $\lceil L_1/M_1\rceil$, and partition $\{0, \dots, L_2 - 1\}$ into $M_2$ contiguous blocks of lengths $\lfloor L_2/M_2\rfloor$ or $\lceil L_2/M_2\rceil$. Every fixed cell-aligned open vertical cylinder $C = (x_1^-, x_1^+) \times (\bR/\tau\bZ) \subset \bT_{1, \tau}^2$ of width $w := x_1^+ - x_1^- \in (0, 1]$ (with $x_1^\pm \in d_1\bZ$) then corresponds to a discrete cylinder $C_{L_1, L_2} \subset \bT_{L_1, L_2}^{2,*}$ of $N_1 = w L_1 + O(1)$ columns (free boundary at both ends) and $N_2 = L_2$ periodic rows. Its cell adjacency graph is fixed and its cell aspect ratio converges to $d_2/d_1$. Because the vertical rescaling $\tau_L/\tau \to 1$ changes continuum gradient energies on $H^1$ by at most $O(|\tau_L/\tau - 1|) \to 0$ uniformly, all discrete real-Gaussian quadratic forms, inverse forms, and cell Poincar\'e constants converge along $L_2/L_1 \to \tau$ to their continuum limits on $C$ (and on every fixed cell-aligned planar or cylindrical cut geometry in $\bT_{1, \tau}^2$).

\begin{lemma}[Free Gaussian Limit, Uniform Fractional Mean, and Separated-Pin Localization on Zero-Winding Cylinders]\label{lem:cylinder}
Fix $b > 0$ with $a := a(b) > 0$, aspect ratio $\tau \in (0, \infty)$, and a finite disjoint union $C = \bigsqcup_{r=1}^m (x_{1, r}^-, x_{1, r}^+) \times (\bR/\tau\bZ)$ of open vertical cylinders equipped with the centered (zero-winding, single-valued $h \in 2\pi\bZ$ modulo componentwise additive constants) Bessel height law on $C_{L_1, L_2}$ along any sequence $L_1, L_2 \to \infty$ with $L_2/L_1 \to \tau$. Then:
\begin{enumerate}
\item \emph{(Free Gaussian limit.)} For every smooth ambient function $f \in C^\infty(\overline{C})$ (periodic in $x_2$, unrestricted on the free ends $x_1 \in \{x_{1, r}^\pm\}$), setting $f_L(u) := f(u_1/L_1, (\tau/\tau_L) u_2/L_1)$ and $X_L(f) := \langle h, A_{C_{L_1, L_2}} f_L\rangle$,
\begin{equation}\label{eq:5.4}
\lim_{\substack{L_1, L_2 \to \infty \\ L_2/L_1 \to \tau}} \Var_{C_{L_1, L_2}, b}^{\free}\big(X_L(f)\big) = a\int_C |\nabla f|^2, \qquad
\lim_{\substack{L_1, L_2 \to \infty \\ L_2/L_1 \to \tau}} \log\bE_{C_{L_1, L_2}, b}^{\free}\!\left[e^{X_L(f)}\right] = \frac{a}{2}\int_C |\nabla f|^2,
\end{equation}
and the corresponding joint Gaussian limit (with convergence of all fixed moments) holds for every finite list of smooth mean-free tests and bounded piecewise-continuous zero-total-per-component density tests.
\item \emph{(Independent uniform fractional mean.)} On each connected cylinder component $C^{(r)}$ with uniform vertex probability $u_{C_L^{(r)}}$, for every fixed nonzero integer $l \in \bZ\setminus\{0\}$ and every zero-total profile $v_L$ on $C_L^{(r)}$ of uniformly bounded bare reference cost,
\begin{equation}\label{eq:5.5}
\lim_{\substack{L_1, L_2 \to \infty \\ L_2/L_1 \to \tau}} \bE_{C_L^{(r)}, b}^{\free}\!\left[\exp\!\big(i\langle h, l u_{C_L^{(r)}} + v_L\rangle\big)\right] = 0.
\end{equation}
In particular, $\langle h, u_{C_L^{(r)}}\rangle \bmod 2\pi$ converges to uniform measure on $\bR/2\pi\bZ$, independently of any finite list of mean-free Gaussian observations, including under any fixed real linear tilt and polynomial insertion.
\item \emph{(Band, mixed-pin, and confined separated-pin localization.)} For any aligned refining cell grid $(M_1, M_2)$ on $C$ with uniform cell aspect ratio $d_2/d_1 \in [1/2, 2]$ ($d_2 := \tau/M_2$, $d_1 := (x_{1, r}^+ - x_{1, r}^-)/M_{1, r}$ or common horizontal mesh $d_1 = 1/M_1$), endow $C_{L_1, L_2}$ with the centered cell-average quadratic confinement $\frac{1}{2}\sum_{Q\subset C} h_Q^2$ (summing over componentwise height translations). For any fixed disjoint closed unions of cells $H, p \subset C$ with positive physical separation $\dist(H, p) > 0$ (allowed to meet the free ends and wrap periodically in $x_2$), the centered separated-pin interaction $D_{C_{L_1, L_2}, d}(H, p) := \log\frac{\bP_{C_{L_1, L_2}, d, 0}(h_H = 0, h_p = 0)}{\bP_{C_{L_1, L_2}, d, 0}(h_H = 0)\bP_{C_{L_1, L_2}, d, 0}(h_p = 0)} \ge 0$ converges at each fixed cell partition $(M_1, M_2)$ to its continuum real-Gaussian value $D_C^{\cg}(H, p) = -\frac{1}{2}\log\det(I - C_d^* C_d) \ge 0$, and vanishes as $d = d_1 \downarrow 0$:
\begin{equation}\label{eq:5.6}
\lim_{d\downarrow 0}\limsup_{\substack{L_1, L_2 \to \infty \\ L_2/L_1 \to \tau}} D_{C_{L_1, L_2}, d}(H, p) = 0.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Because disjoint components are independent, it is enough to consider a single cylinder $C = (x_1^-, x_1^+) \times (\bR/\tau\bZ)$ of width $w := x_1^+ - x_1^- \in (0, \infty)$ and circumference $\tau \in (0, \infty)$.

(1) \emph{Free Gaussian limit.} We adapt~\cite[Lemma~5.4, pp.~58--59]{Ope26b} to a cylinder whose ends $x_1 \in \{x_1^-, x_1^+\}$ are free. For the upper bound, fix an integer $M \ge 2$ and partition $C_{L_1, L_2}$ into an $M \times M$ grid of disjoint simply connected free rectangles $R_{i, j}$. Split the test linear functional as $X_L(f) = \sum_{i, j} X_{R_{i, j}}(f) + X_{\seam}(f)$. There are $O(M(L_1 + L_2))$ seam bonds, and on each one $|\nabla_e f_L| = O(L_1^{-1})$, so the bare squared cost of $X_{\seam}(f)$ is $O(M/L_1) \to 0$. Cutting those seam bonds only increases centered variances~\cite[Lemma~2.1]{Ope26a}. On each free rectangle $R_{i, j}$ (whose scaled side lengths converge as $\tau_L \to \tau$),~\cite[Theorem~2.4]{Ope26c} (extended to arbitrary aspect ratios by enclosing in a larger free square and cutting the remaining rectangles, as in~\cite[Lemma~3.12]{Ope26f}) shows that $\Var_{R_{i, j}}(X_{R_{i, j}}(f)) \to a\int_{R_{i, j}} |\nabla f|^2$. Summing over $i, j$ gives $\limsup \Var_{C_{L_1, L_2}}(X_L(f)) \le a\int_C |\nabla f|^2$.

For the matching lower bound, including functions supported up to the free ends $x_1 \in \{x_1^-, x_1^+\}$, cover $\bR/\tau\bZ$ with finitely many overlapping open arcs $I_k = (y_k^-, y_k^+)$ of length less than $\tau/2$. Choose a smooth periodic partition of unity $\{\chi_k\}$ on $\bR/\tau\bZ$ subordinate to $\{I_k\}$, independent of $x_1$. Then each $g_k := \chi_k f$ is supported in $[x_1^-, x_1^+] \times [y_k^- + \eta, y_k^+ - \eta]$ for some $\eta > 0$, while still meeting the free vertical walls $x_1 \in \{x_1^-, x_1^+\}$.

Inside the unwrapped rectangle $\widetilde{U}_k := [x_1^-, x_1^+] \times [y_k^-, y_k^+]$, impose a hard zero-pin collar $P_k := [x_1^-, x_1^+] \times ([y_k^-, y_k^- + \eta/2] \cup [y_k^+ - \eta/2, y_k^+])$ along the two horizontal edges only, leaving both vertical ends $x_1 \in \{x_1^-, x_1^+\}$ free. Setting $h = 0$ on $P_k$ disconnects $\widetilde{U}_k \setminus P_k$ from $C \setminus \widetilde{U}_k$ and lowers centered variance~\cite[Lemma~2.1]{Ope26a},~\cite[Lemma~2.2]{Ope26c}. On this planar mixed-boundary rectangle $\widetilde{U}_k$,~\cite[Theorem~3.1]{Ope26c} (under the linear vertical pullback $\tau_L \to \tau$) yields the variance limit $a\int_{\widetilde{U}_k}|\nabla g_k|^2 = a\int_C |\nabla g_k|^2$, because $g_k$ vanishes near $P_k$ and is its own Riesz representative in the mixed Neumann/Dirichlet space. Hence every $g_k$ matches the upper bound: $\Var_{C_{L_1, L_2}}(X_L(g_k)) \to a\int_C |\nabla g_k|^2$. Pass to any convergent subsequence of the finite covariance matrix of $\{X_L(g_k)\}_k$. The defect quadratic form $Q(\sum_k c_k g_k) := a\int_C |\nabla(\sum_k c_k g_k)|^2 - \lim\Var(\sum_k c_k X_L(g_k))$ is positive semidefinite and vanishes on each basis element $g_k$. By Cauchy--Schwarz for $Q$, it vanishes on all of $\operatorname{span}\{g_k\}$, and in particular on $f = \sum_k g_k$.

Now turn to the Laplace limit in~\eqref{eq:5.4}. The lower bound $\log\bE[e^{X_L(f)}] \ge \frac{1}{2}\Var(X_L(f))$ is~\cite[Lemma~2.2]{Ope26c}. For the upper bound, we follow~\cite[Lemma~5.4, pp.~58--59]{Ope26b}: apply H\"older's inequality with a fixed $p > 1$ to separate the interior and seam terms, cut the seams to obtain independent free rectangles, refine the rectangle mesh so $\nabla f$ is nearly constant on each piece, and then send $p \downarrow 1$. Taking real linear combinations gives joint Gaussian convergence and convergence of all fixed moments (by uniform bare exponential moments~\cite[Lemma~2.3]{Ope26c}). Finally, density of $C^\infty(\overline{C})$ in $H^1(C)$ extends~\eqref{eq:5.4} to bounded piecewise-continuous zero-total density tests.

(2) \emph{Uniform fractional mean modulo $2\pi$.} We run the doubled-domain soft-joining replica saturation proof of~\cite[Lemma~5.3, pp.~32--33]{Ope26a} on $C = (x_1^-, x_1^+) \times (\bR/\tau\bZ)$. Let $u_{C_L}$ be the uniform probability measure on the vertices of $C_{L_1, L_2}$ ($N_1 = w L_1 + O(1)$ horizontal steps and $N_2 = L_2$ vertical steps), and let $\rho_R, \rho_L$ be the uniform vertex probabilities on the right and left boundary circles $\{x_1 = x_1^+\}$ and $\{x_1 = x_1^-\}$. Set $g_C(x_1, x_2) := (x_1 - x_1^-)/w$ (discrete horizontal slope $1/N_1$ on $C_{L_1, L_2}$), and write
\[
X := \langle h, A_{C_{L_1, L_2}} g_{C, L}\rangle = \frac{N_2}{N_1}\langle h, \rho_R - \rho_L\rangle, \qquad Y := \langle h, \rho_R - u_{C_L}\rangle.
\]
Smearing $\rho_R$ over a collar strip of width $r > 0$ costs $O(r + 1/L_1)$ in bare flow energy. Sending $r \downarrow 0$, Part~(1) yields joint Gaussian limits with $\Var(X) \to a\tau/w$, $\Cov(X, Y) = \Var(X)\frac{N_1}{2 N_2} \to a/2$ (by the reflection $x_1 \mapsto x_1^- + x_1^+ - x_1$), and vanishing fourth joint cumulants.

Suppose for contradiction that along some subsequence, $\phi_L(l u_{C_L}) := \bE[\exp(i\langle h, l u_{C_L}\rangle)]$ stays bounded away from $0$ for a fixed integer $l \neq 0$. By uniform exponential moments, one can extract a further subsequence along which $F_L^{(l)}(t, v) := \bE[\exp(i\langle h, l u_{C_L}\rangle + i t X + i v Y)]$ converges locally with all derivatives to a limit $F^{(l)}(t, v)$, which is strictly positive on real arguments by~\cite[(5.8)]{Ope26a}. Apply the finite-graph $N$-subdivided Gaussian-chain replica identity~\cite[(5.10)]{Ope26a} to two independent copies $h_1, h_2$ on $C_{L_1, L_2}$, sending $N \to \infty$ on the fixed primary graph first and then $L_1, L_2 \to \infty$ where fourth cumulants of $(X, Y)$ vanish. This gives $(\log F^{(l)})_{tt} = -a\tau/w$ and $(\log F^{(l)})_{tv} = -a/2$. Under the reflection $x_1 \mapsto x_1^- + x_1^+ - x_1$, $u_{C_L}$ is invariant and $X$ flips sign, so $F_t^{(l)}(0, 0) = 0$. Integrating in $t$ yields
\[
F^{(l)}(t, v) = F^{(l)}(0, v)\exp\!\left(-\frac{a\tau}{2w} t^2 - \frac{a}{2} t v\right).
\]

Next we softly join two copies $C^{(1)}, C^{(2)}$ of $C$ end-to-end along the right boundary circle of $C^{(1)}$ and the left boundary circle of $C^{(2)}$ to form the doubled cylinder $C_{\dbl}$ of width $2w$ and circumference $\tau$. Keep $N_2 = L_2$ independent Bessel seam increments $\eta_j$ with average $\bar{\eta} = N_2^{-1}\sum_{j=1}^{N_2}\eta_j$, set $H_2 := \langle h_1, \rho_R\rangle - \langle h_2, \rho_L\rangle - \bar{\eta}$, insert the Gaussian weight $e^{-H_2^2/2}$, sum over relative $2\pi\bZ$ translations, and quotient by common translations (justified via the auxiliary penalty $\zeta \downarrow 0$ just as on~\cite[p.~33]{Ope26a}). Put $X_{\mathrm{sum}} := X(h_1) + X(h_2)$.

Dropping the soft penalty raises the variance: $\Var_{\soft}(X_{\mathrm{sum}}) \le 2\Var_{C_L}(X) \to 2a\tau/w$. Enforcing exact seam matching instead yields $C_{\dbl}$, where the full discrete affine functional $X_{\dbl}$ with horizontal slope $1/N_1$ satisfies $\Var_{C_{\dbl, L}}(X_{\dbl}) \to 2a\tau/w$ by Part~(1) applied on $C_{\dbl}$ (which holds for width $2w$). Because $X_{\dbl} - X_{\mathrm{sum}}$ is supported only on the $N_2$ seam bonds with coefficients $1/N_1$, its bare squared reference cost is $N_2/N_1^2 = O(L_1^{-1}) \to 0$. Consequently, $\Var_{\soft}(X_{\mathrm{sum}}) \to 2a\tau/w$.

On the other hand, Poisson summation over the relative $2\pi\bZ$ translations writes the soft characteristic function as $\bE_{\soft}[e^{it X_{\mathrm{sum}}}] = Z_{\soft}^{-1}\sum_{q\in\bZ} e^{-q^2/2}\chi_{N_2}(q)\psi_q(t)$, where $\chi_{N_2}(q) = \exp(N_2 b(\cos(2\pi q/N_2) - 1)) \to 1$ for each fixed $q$. By reflection and sign reversal $h_2 \mapsto -h_2$, one has $\psi_q(t) = \phi_L(q\rho_R + t A_{C_L} g_{C, L})\phi_L(-q\rho_L + t A_{C_L} g_{C, L}) = (F_L^{(q)}(t, q))^2$. Writing $p_q$ for the normalized sector weights at $t = 0$ and $D_q := (\log\psi_q)'(0)$, the logarithmic Hessian identity for a positive sum~\cite[p.~33]{Ope26a} gives
\[
\Var_{\soft}(X_{\mathrm{sum}}) \le 2\Var_{C_L}(X) - \Var_p(D_q) \le 2\Var_{C_L}(X) - p_0 p_l(D_l - D_0)^2.
\]
Here $D_0 = 0$ and $p_0 \ge (\sum_q e^{-q^2/2})^{-1} > 0$. Moreover, $\rho_R - u_{C_L}$ has bounded bare reference cost $\frac{w}{3\tau} + o(1)$, so~\cite[(5.8)]{Ope26a} transfers the positive lower bound on $\phi_L(l u_{C_L})$ to $\phi_L(l\rho_R) = F_L^{(l)}(0, l)$; hence $p_l$ stays bounded away from $0$. Since $D_l = 2(\log F_L^{(l)})_t(0, l) \to -a l \neq 0$, one obtains $\liminf p_0 p_l(D_l - D_0)^2 > 0$, contradicting $\Var_{\soft}(X_{\mathrm{sum}}) \to 2a\tau/w$. Thus $\phi_L(l u_{C_L}) \to 0$ for every $l \in \bZ\setminus\{0\}$. Applying~\cite[(5.8)]{Ope26a} gives~\eqref{eq:5.5}, and Fourier approximation on $\bR/2\pi\bZ$ together with uniform bare exponential moments~\cite[Lemma~2.3]{Ope26c} gives joint independence from mean-free Gaussian observables under any fixed real tilt and polynomial insertion.

(3) \emph{Band, mixed-pin, and confined separated-pin localization.} Once Parts~(1)--(2) supply the free Gaussian limit and independent uniform fractional mean on $C$, every step of~\cite[Sections~3.2--3.5, Theorems~3.1--3.2]{Ope26c} and~\cite[Lemma~3.2]{Ope26d} carries over to $C$ without requiring planarity:
\begin{itemize}
\item \emph{Continuum forms and real-Gaussian determinant:} Note that~\cite[pp.~43--44]{Ope26f} already records that discrete locality works under finite periodic identifications. For the determinant limit, we extend~\cite[Lemma~3.12 and Proposition~3.14, pp.~40 and~45--46]{Ope26f} to $C$ by interpolating on a finite cover of overlapping unwrapped rectangles whose traces match periodically across the identified horizontal edges. Bounded energy gives local weak $H^1$ and strong $L^2$ compactness that glues across the cover. Smooth periodic recovery with cutoffs at the pin corners~\cite[p.~40]{Ope26f}, together with the $o(1)$ relative energy error from $\tau_L \to \tau$, then gives convergence of the finite-probe Gram matrices. On these charts, the two nested restriction bounds of~\cite[(3.43)]{Ope26f} give a uniform $O(1/j)$ singular-value tail at fixed cell partition (keeping any crossing finite-rank observations as additional coordinates), and interior harmonic estimates force any bounded weakly null harmonic sequence to have vanishing energy near the opposite pin. By the finite-probe argument of~\cite[p.~46]{Ope26f}, one obtains trace convergence and identifies the real-Gaussian limit with $D_C^{\cg}(H, p) = -\frac{1}{2}\log\det(I - C_d^* C_d) \ge 0$.
\item \emph{Cable exploration, band limits, and separated-pin convergence:} None of~\cite[Sections~3.2--3.5]{Ope26c} requires any fixed-temperature limit beyond Parts~(1)--(2) and the local chart estimates just checked. Indeed, the $N$-subdivided Gaussian-chain cable construction is a finite-graph identity valid on $C_{L_1, L_2}$. Primary path-anchoring Poincar\'e~\cite[Lemma~3.4]{Ope26c} is purely local, so it holds on any cell-aligned patch, including patches touching the free walls $x_1 \in \{x_1^-, x_1^+\}$. Polynomial bin damping, weighted cluster moments, and macroscopic sign resampling~\cite[Lemmas~3.5--3.7 and Proposition~3.8]{Ope26c} depend only on~\cite[Lemma~3.4]{Ope26c}, bare Gaussian moments~\cite[Lemma~2.3]{Ope26c}, and Parts~(1)--(2). From the four finite-rank band-penalty ratios~\cite[(3.18)]{Ope26c} and the band-exploration lower bound~\cite[(3.19)]{Ope26c}, it follows that $D_{C_{L_1, L_2}, d}(H, p) \to D_C^{\cg}(H, p)$ at every fixed cell partition $(M_1, M_2)$.
\item \emph{Continuum localization as $d \downarrow 0$:} Since $d_2/d_1 \in [1/2, 2]$ uniformly, cell Poincar\'e~\cite[(3.2)]{Ope26d}, Lipschitz cutoffs with cell-bounded gradients (admissible at the free walls $x_1 \in \{x_1^-, x_1^+\}$ and periodic in $x_2$), and cell Neumann cosine spectral bounds~\cite[(3.4)]{Ope26d} apply unchanged on $C$. They yield $\|C_d\| \le C e^{-c/d}$ and $s_j(C_d) \le C N_d/j$, so $\|C_d\|_{\HS}^2 \le C N_d e^{-c/d} \to 0$ and therefore $D_C^{\cg}(H, p) \to 0$ as $d \downarrow 0$, proving~\eqref{eq:5.6}.
\end{itemize}
\end{proof}

\subsection{Exact Torus Winding-Sector Ratios and Proof of Theorem~\ref{thm:torus-jump}}\label{subsec:torus-proof}

\begin{proposition}[Torus Winding-Sector Partition Ratios]\label{prop:torus-ratios}
Fix any $b > 0$, any aspect ratio $\tau \in (0, \infty)$, and any $(m_1, m_2) \in \bZ^2$. Along every sequence $L_1, L_2 \to \infty$ with $L_2/L_1 \to \tau$,
\begin{equation}\label{eq:5.7}
\lim_{\substack{L_1, L_2 \to \infty \\ L_2/L_1 \to \tau}} \frac{Z_{L_1, L_2, b}^{\dual}(m_1, m_2)}{Z_{L_1, L_2, b}^{\dual}(0, 0)} =
\begin{cases}
\one_{(m_1, m_2) = (0, 0)} & (0 < b < b_c), \\[6pt]
\exp\!\left(-\dfrac{2\pi^2}{a(b)}\left(\tau m_1^2 + \dfrac{m_2^2}{\tau}\right)\right) & (b \ge b_c).
\end{cases}
\end{equation}
\end{proposition}

\begin{proof}
The case $(m_1, m_2) = (0, 0)$ is trivial. Fix $(m_1, m_2) \in \bZ^2 \setminus \{(0, 0)\}$ and work in the $2\pi$-scaled variables $h = 2\pi\tilde{h}$ with deterministic seam connection $\alpha_{m_1, m_2} = 2\pi\tilde{\alpha}_{m_1, m_2}$ of periods $(2\pi m_1, 2\pi m_2)$ on $\bT_{L_1, L_2}^{2,*}$. Write $\tau_L := L_2/L_1 \to \tau$.

\smallskip\noindent
\emph{Upper bound for all $b > 0$, including $0 < b < b_c$.} Pick any constant vector $w = (w_1, w_2) \in \bR^2$. Define a constant divergence-free edge flow $w_L$ on $\bT_{L_1, L_2}^{2,*}$ by $w_{L, e^*} = w_1/L_1$ on horizontal dual edges and $w_{L, e^*} = w_2/L_1$ on vertical dual edges. Since $\divop w_L \equiv 0$, one has $\sum_{e^*} w_{L, e^*}\nabla_{e^*} h = 0$, and therefore
\begin{align*}
D_L &:= \sum_{e^*} w_{L, e^*}\big(\nabla_{e^*} h + \alpha_{m_1, m_2}(e^*)\big) = \sum_{e^*} w_{L, e^*}\alpha_{m_1, m_2}(e^*) \\
&= 2\pi m_1 w_1\frac{L_2}{L_1} + 2\pi m_2 w_2 \longrightarrow 2\pi(\tau w_1 m_1 + w_2 m_2).
\end{align*}
Insert $e^{-D_L} e^{D_L}$ inside $Z_{L_1, L_2, b}^{\dual}(m_1, m_2)$. Fix an integer $M \ge 2$ and divide $\bT_{L_1, L_2}^{2,*}$ into an $M \times M$ array of coherently rounded axis-parallel sub-rectangles $R_{i, j}$ ($1 \le i, j \le M$) of sizes $(L_1/M + O(1)) \times (L_2/M + O(1))$. Cut every dual edge running between distinct sub-rectangles while keeping an independent tilted Bessel increment $J_{e^*}$ on each cut edge~\cite[Lemma~2.8 and Theorem~3.1 upper bound]{Ope26d}.

By~\cite[Lemma~2.1]{Ope26a} (shifted-to-centered comparison with a fixed real linear tilt in the affine numerator), releasing these cut constraints raises the tilted ratio and factors it over the $M^2$ simply connected free rectangles $R_{i, j}$ and the $O(M(L_1 + L_2))$ independent cut edges. On each simply connected $R_{i, j}$, the flat connection $\alpha_{m_1, m_2}$ is an exact integral gradient, so a shift of $h$ removes it. Each cut edge contributes $\log\bE[e^{w_{L, e^*} J_{e^*}}] = b(\cosh(2\pi w_{L, e^*}) - 1) = O(L_1^{-2})$, so all $O(M(L_1 + L_2))$ cut edges together contribute $O(M/L_1) \to 0$ as $L_1, L_2 \to \infty$ at fixed $M$. On each free rectangle $R_{i, j}$,~\cite[Theorem~2.4, (2.4)]{Ope26c} (which applies for every $b > 0$, including $a(b) = 0$) gives
\[
\lim_{\substack{L_1, L_2 \to \infty \\ L_2/L_1 \to \tau}} \log\bE_{R_{i, j}, b}^{\free}\!\exp\!\Bigl(\sum_{e^*\subset R_{i, j}} w_{L, e^*}\nabla_{e^*} h\Bigr) = \frac{a(b)}{2}\frac{\tau}{M^2}(w_1^2 + w_2^2).
\]
Summing over all $M^2$ rectangles, one finds that for every $b > 0$ and every $(w_1, w_2) \in \bR^2$,
\begin{equation}\label{eq:5.8}
\limsup_{\substack{L_1, L_2 \to \infty \\ L_2/L_1 \to \tau}} \log\frac{Z_{L_1, L_2, b}^{\dual}(m_1, m_2)}{Z_{L_1, L_2, b}^{\dual}(0, 0)} \le -2\pi(\tau w_1 m_1 + w_2 m_2) + \frac{a(b)}{2}\tau(w_1^2 + w_2^2).
\end{equation}
If $0 < b < b_c$, then $a(b) = 0$ by Corollary~\ref{cor:basic-upsilon}. Setting $(w_1, w_2) = t(\tau m_1, m_2)$ and letting $t \to +\infty$ sends the right-hand side of~\eqref{eq:5.8} to $-\infty$, so $Z_{L_1, L_2, b}^{\dual}(m_1, m_2)/Z_{L_1, L_2, b}^{\dual}(0, 0) \to 0$. If $b \ge b_c$, then $a(b) \ge 8\pi > 0$; choosing the minimizer $w_1 = \frac{2\pi m_1}{a(b)}$ and $w_2 = \frac{2\pi m_2}{\tau a(b)}$ in~\eqref{eq:5.8} gives
\begin{equation}\label{eq:5.9}
\limsup_{\substack{L_1, L_2 \to \infty \\ L_2/L_1 \to \tau}} \log\frac{Z_{L_1, L_2, b}^{\dual}(m_1, m_2)}{Z_{L_1, L_2, b}^{\dual}(0, 0)} \le -\frac{2\pi^2}{a(b)}\left(\tau m_1^2 + \frac{m_2^2}{\tau}\right).
\end{equation}

\smallskip\noindent
\emph{Matching lower bound for all $b \ge b_c$ via two-stage confined restoration.} Now fix $b \ge b_c$ (so $a := a(b) \ge 8\pi > 0$) and $\tau \in (0, \infty)$. Consider the multivalued harmonic function $v(x_1, x_2) := 2\pi m_1 x_1 + \frac{2\pi m_2}{\tau} x_2$ on $\bT_{1, \tau}^2$, which has constant differential $dv = (2\pi m_1, 2\pi m_2/\tau)$ and Dirichlet energy $\int_{\bT_{1, \tau}^2}|dv|^2 = 4\pi^2(\tau m_1^2 + m_2^2/\tau)$. To accommodate arbitrary real $\tau$ and $L_2/L_1 \to \tau$ without a rate, push $v$ forward by $\Phi_L(x_1, x_2) = (x_1, (\tau_L/\tau) x_2)$ to the mesh-scaled harmonic function
\[
v^{(L)}(x_1, x_2) := 2\pi m_1 x_1 + \frac{2\pi m_2}{\tau_L} x_2 \qquad \text{on } \bT_{1, \tau_L}^2.
\]
Its periods on $\bT_{1, \tau_L}^2$ are $(2\pi m_1, 2\pi m_2)$: on every dual edge, $v^{(L)}(y/L_1) - v^{(L)}(x/L_1) + \alpha_{m_1, m_2}(x, y) = \int_{[x/L_1, y/L_1]} dv^{(L)}$ with a single lifted branch on each cell. Moreover, $dv^{(L)} \to dv$ uniformly and $\int_{\bT_{1, \tau_L}^2}|dv^{(L)}|^2 \to \int_{\bT_{1, \tau}^2}|dv|^2$.

Let $K_1, K_2 > 10$ be fixed guard-division integers chosen below. Take cell counts $M_1$ divisible by $2 K_1$ and $M_2$ divisible by $2 K_2$ such that $d_1 := 1/M_1$, $d_2 := \tau/M_2$, and $d_2/d_1 \in [1/2, 2]$ uniformly as $d := d_1 \downarrow 0$. Coherently round the $M_1 \times M_2$ cell array on $\bT_{L_1, L_2}^{2,*}$ as in Section~\ref{subsec:cylinder}, so that every cut, guard band, and patch boundary lies along exact cell faces. On any cell-aligned cut geometry $G \subset \bT_{1, \tau}^2$, define the confined sector ratio $F_{G, L_1, L_2, d}^s := Z_{G, L_1, L_2, d}^s / Z_{G, L_1, L_2, d}^0$ (and write $R_{\bT, L_1, L_2, d}^{\mathbf{s}}(v) := F_{\bT, L_1, L_2, d}^s$) by adding the cell-average quadratic penalties $\frac{1}{2}\sum_{Q\subset G}(h_Q - (v^{(L)})_Q)^2$ in the numerator and $\frac{1}{2}\sum_{Q\subset G} h_Q^2$ in the denominator, summing over common height shifts in each component. Affine precision comparison~\cite[Lemma~2.1]{Ope26a} and~\cite[Lemma~2.7, (3.5)]{Ope26d} give
\begin{equation}\label{eq:5.10}
0 < R_{\bT, L_1, L_2, d}^{\mathbf{s}}(v) \le \frac{Z_{L_1, L_2, b}^{\dual}(m_1, m_2)}{Z_{L_1, L_2, b}^{\dual}(0, 0)}.
\end{equation}
We now perform two successive restorations, driving the iterated limsup error to zero in the sense of~\cite[Proposition~3.4, (3.6)--(3.7)]{Ope26d}.

\begin{itemize}
\item \emph{Stage 1 (Rectangle $\to$ Cylinder).} Take any fixed vertical cylinder $C = (x_1^-, x_1^+) \times (\bR/\tau\bZ) \subset \bT_{1, \tau}^2$ with $x_1^\pm \in (2 K_1)^{-1}\bZ$ and $0 < x_1^+ - x_1^- \le 1$. Cutting $C$ along $I_2 := (x_1^-, x_1^+) \times \{0\}$ leaves the simply connected rectangle $A = (x_1^-, x_1^+) \times (0, \tau)$, on which $v^{(L)}$ has a smooth single-valued lift converging uniformly to $v_A$. Set $\delta := \tau/K_2 \in (0, \tau/10)$ (so $9\delta < 0.9\tau$). Keeping all boundaries aligned with $(d_1, d_2)$ cell faces and letting each guard run out to the free walls $x_1 \in \{x_1^-, x_1^+\}$ (relative interior understood in $p_2 \Subset W_2$), define:
\begin{itemize}
\item the wider patch $W_2 := (x_1^-, x_1^+) \times (-4\delta, 4\delta)$, a simply connected rectangle because $8\delta < 0.8\tau$;
\item the restored-edge pin region $H_2 := (x_1^-, x_1^+) \times (-\delta, \delta)$, which contains both endpoints of every edge crossing $I_2$;
\item the guard band $p_2 := (x_1^-, x_1^+) \times ([-3\delta, -2\delta] \cup [2\delta, 3\delta]) \Subset W_2$, separated from $H_2$ and from $\partial_{\art} W_2 = (x_1^-, x_1^+) \times \{\pm 4\delta\}$ by buffers of width $\delta$;
\item the artificial-boundary pin region $H_2' := (x_1^-, x_1^+) \times ([-4.5\delta, -3.5\delta] \cup [3.5\delta, 4.5\delta])$, containing both sides of $\partial_{\art} W_2$ and separated from $p_2$ by width $\delta/2$.
\end{itemize}
Each of $A$, $W_2$, $\cut\,W_2 := W_2 \setminus I_2$, and $A' := A \setminus \partial_{\art} W_2$ is a finite disjoint union of simply connected rectangles, so $v^{(L)}$ lifts to a single-valued function on each piece. Since~\cite[Theorems~2.4, 3.1, and~3.2]{Ope26c} hold for every $b \ge b_c$ (where $a(b) \ge 8\pi > 0$) and $\tau_L \to \tau$ alters continuum forms by $o(1)$, one may apply~\cite[Lemma~3.2]{Ope26d} (so $D_{\cut\,W_2, L_1, L_2, d}(H_2, p_2) \to 0$ and $D_{A', L_1, L_2, d}(H_2', p_2) \to 0$ as $L_1, L_2 \to \infty$ and then $d \downarrow 0$) together with~\cite[Lemma~3.3]{Ope26d} (so $F_B^s \to \exp(-\frac{1}{2a}\int_B |dv|^2)$ for $B \in \{A, W_2, \cut\,W_2\}$). By the guard-data restoration factorization and global loss bound~\cite[Lemma~2.8 and Proposition~3.4, (3.6)--(3.7)]{Ope26d}, one obtains in the iterated-limsup sense (without assuming inner $L_1, L_2 \to \infty$ limits exist for multivalued sectors)
\begin{equation}\label{eq:5.11}
\lim_{d\downarrow 0}\limsup_{\substack{L_1, L_2 \to \infty \\ L_2/L_1 \to \tau}} \left|F_{C, L_1, L_2, d}^s - \exp\!\left(-\frac{1}{2a}\int_C |dv|^2\right)\right| = 0.
\end{equation}

\item \emph{Stage 2 (Cylinder $\to$ Torus).} Cut $\bT_{1, \tau}^2$ along $S_1 := \{x_1 = 0\}$ to form the cylinder $G_1 := (0, 1) \times (\bR/\tau\bZ)$. Set $\delta := 1/K_1 \in (0, 1/10)$ (so $9\delta < 0.9$) and define the cell-aligned cylindrical regions:
\begin{itemize}
\item the wider patch $W_1 := (-4\delta, 4\delta) \times (\bR/\tau\bZ)$, a proper open cylinder since $8\delta < 0.8 < 1$;
\item the cut patch $\cut\,W_1 := W_1 \setminus S_1 = ((-4\delta, 0) \cup (0, 4\delta)) \times (\bR/\tau\bZ)$, consisting of two disjoint cylinders;
\item the restored-edge pin region $H_1 := (-\delta, \delta) \times (\bR/\tau\bZ)$, containing both endpoints of every edge crossing $S_1$;
\item the guard band $p_1 := ([-3\delta, -2\delta] \cup [2\delta, 3\delta]) \times (\bR/\tau\bZ) \Subset W_1$, separated from $H_1$ and from $\partial W_1 = \{\pm 4\delta\} \times (\bR/\tau\bZ)$ by buffers of width $\delta$;
\item the artificial-boundary pin region $H_1' := ([-4.5\delta, -3.5\delta] \cup [3.5\delta, 4.5\delta]) \times (\bR/\tau\bZ)$, containing both sides of $\partial W_1$ and separated from $p_1$ by width $\delta/2$.
\end{itemize}
For fixed absolute primary data $u$ on $p_1$, write $K^s(u) := Z_{\open\,W_1}^s(u)/Z_{\cut\,W_1}^s(u)$ and $d_0 := K^0(0)$. Because $p_1 \Subset W_1$ separates the restored edges across $S_1$ from $\partial W_1$ and no observation cell crosses $p_1$, $K^s(u)$ takes the same value on $G_1 \to \bT$ as on $\cut\,W_1 \to W_1$. By~\cite[Lemma~2.8]{Ope26d} (which holds for any flat connection $\alpha_{m_1, m_2}$ without a single-valued lift on $W_1$), one has $0 < K^s(u) \le d_0$ for all $u$.

Under the centered (zero-winding) confined law on the two-cylinder graph $\cut\,W_1$, the Bayes-rule bound of~\cite[pp.~18--19]{Ope26d} gives
\[
1 \ge \bE_{\cut\,W_1, 0}\!\left[\frac{K^0}{d_0}\right] \ge \exp\!\Big(-D_{\cut\,W_1, L_1, L_2, d}(H_1, p_1)\Big).
\]
By Lemma~\ref{lem:cylinder}(3) on $\cut\,W_1$, the right-hand side converges to $1$ as $L_1, L_2 \to \infty$ ($L_2/L_1 \to \tau$) and then $d \downarrow 0$. Now invoke the algebraic patch-loss identity~\cite[(6), p.~19]{Ope26d},
\[
0 \le L_{W_1}^s := \sum_u \frac{Z_{\cut\,W_1}^s(u)}{Z_{\cut\,W_1}^0}\left(1 - \frac{K^s(u)}{d_0}\right) = F_{\cut\,W_1}^s - F_{W_1}^s\,\bE_{\cut\,W_1, 0}\!\left[\frac{K^0}{d_0}\right].
\]
Applying Stage~1~\eqref{eq:5.11} to $W_1$ and to the two disjoint cylinders of $\cut\,W_1$ (whose Dirichlet energies sum to $\int_{W_1}|dv|^2$), one obtains $\lim_{d\downarrow 0}\limsup_{L_1, L_2\to\infty} L_{W_1}^s = 0$, using neither a single-valued lift on $W_1$ nor inner $L_1, L_2 \to \infty$ limits.

Next set $G_1' := G_1 \setminus \partial W_1$, a union of three disjoint vertical cylinders. By~\cite[(3.6)]{Ope26d} and centered restoration comparison across $H_1'$, we sum $0 \le 1 - K^s(u)/d_0$ over $u$. Since the factor outside $W_1$ in $G_1'$ is a shifted-to-centered confined ratio at most $1$ by~\cite[Lemma~2.7]{Ope26d}, one obtains
\begin{align*}
0 \le L_{G_1}^s &:= \sum_u \frac{Z_{G_1}^s(u)}{Z_{G_1}^0}\left(1 - \frac{K^s(u)}{d_0}\right) \le e^{D_{G_1', L_1, L_2, d}(H_1', p_1)} L_{W_1}^s, \\
0 \le L_{G_1}^0 &:= \bE_{G_1, 0}\!\left[1 - \frac{K^0}{d_0}\right] \le e^{D_{G_1', L_1, L_2, d}(H_1', p_1)}\bE_{\cut\,W_1, 0}\!\left[1 - \frac{K^0}{d_0}\right].
\end{align*}
By Lemma~\ref{lem:cylinder}(3) on $G_1'$, $D_{G_1', L_1, L_2, d}(H_1', p_1) \to 0$ as $L_1, L_2 \to \infty$ and then $d \downarrow 0$. Hence both $L_{G_1}^s \to 0$ and $L_{G_1}^0 \to 0$ in the iterated limsup. Plugging these bounds into the restoration identity~\cite[(3.7)]{Ope26d},
\[
R_{\bT, L_1, L_2, d}^{\mathbf{s}}(v) = F_{\bT, L_1, L_2, d}^s = \frac{F_{G_1, L_1, L_2, d}^s - L_{G_1}^s}{1 - L_{G_1}^0},
\]
and applying Stage~1~\eqref{eq:5.11} to $C = G_1$ (noting $\int_{G_1}|dv|^2 = \int_{\bT_{1, \tau}^2}|dv|^2 = 4\pi^2(\tau m_1^2 + m_2^2/\tau)$), one deduces
\[
\lim_{d\downarrow 0}\limsup_{\substack{L_1, L_2 \to \infty \\ L_2/L_1 \to \tau}} \left|R_{\bT, L_1, L_2, d}^{\mathbf{s}}(v) - \exp\!\left(-\frac{2\pi^2}{a(b)}\left(\tau m_1^2 + \frac{m_2^2}{\tau}\right)\right)\right| = 0.
\]
Taking $\liminf_{L_1, L_2 \to \infty}$ in~\eqref{eq:5.10} at fixed $d$ and then letting $d \downarrow 0$ matches the upper bound~\eqref{eq:5.9}, completing the proof of~\eqref{eq:5.7}.
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:torus-jump}]
By~\eqref{eq:5.2}, $\Upsilon_{L_1, L_2}^{\tw}(b) = \frac{L_1}{L_2}\bE[m_2^2]$. Write $\bP(m_1, m_2) = \bP(0, 0)\, r_{L_1, L_2}(m_1, m_2)$, where $r_{L_1, L_2}(m_1, m_2) := Z_{L_1, L_2, b}^{\dual}(m_1, m_2)/Z_{L_1, L_2, b}^{\dual}(0, 0) \in (0, 1]$ by~\cite[Lemma~2.1]{Ope26a}. Lemma~\ref{lem:contour-mgf} ensures that the laws of $(m_1, m_2)$ are tight along $L_1, L_2 \to \infty$ with $L_2/L_1 \to \tau$, and that $\{m_2^2\}$ is uniformly integrable. Choose $M \ge 1$ large enough that $\bP(|m_1| + |m_2| \le M) \ge 1/2$ for all large $L_1, L_2$. Because $r_{L_1, L_2}(m_1, m_2) \le 1$, one has
\[
\frac{1}{2} \le \bP(0, 0)\sum_{|m_1| + |m_2| \le M} r_{L_1, L_2}(m_1, m_2) \le (2M + 1)^2\,\bP(0, 0),
\]
so $\bP(0, 0) \ge \frac{1}{2(2M + 1)^2} > 0$ uniformly.

Let $\mu$ be any subsequential weak limit of the law of $(m_1, m_2)$. Then $\mu(0, 0) \ge \frac{1}{2(2M + 1)^2} > 0$, and Proposition~\ref{prop:torus-ratios} determines every ratio $\mu(m_1, m_2)/\mu(0, 0) = \lim r_{L_1, L_2}(m_1, m_2)$. Normalization $\sum_{m_1, m_2}\mu(m_1, m_2) = 1$ fixes $\mu$ uniquely (regardless of the subsequence): one gets $\mu = \delta_{(0, 0)}$ for $0 < b < b_c$, whereas for $b \ge b_c$, using $a(b) = 4\pi^2\Upsilon(b)$,
\[
\mu(m_1, m_2) \propto \exp\!\left(-\frac{2\pi^2}{a(b)}\left(\tau m_1^2 + \frac{m_2^2}{\tau}\right)\right) = \exp\!\left(-\frac{\tau m_1^2}{2\Upsilon(b)}\right)\exp\!\left(-\frac{m_2^2}{2\tau\Upsilon(b)}\right).
\]
By uniform integrability of $m_2^2$ (Lemma~\ref{lem:contour-mgf}), $\bE[m_2^2] \to \bE_\mu[m_2^2]$. The $m_1$-sum cancels between numerator and denominator, which proves~\eqref{eq:1.8}.

Next, for any $\sigma^2 > 0$, Poisson summation gives
\[
\Theta(\sigma^2) := \sum_{m\in\bZ} e^{-m^2/(2\sigma^2)} = \sqrt{2\pi}\,\sigma\sum_{k\in\bZ} e^{-2\pi^2\sigma^2 k^2}.
\]
Differentiating $\log\Theta(\sigma^2)$ with respect to $\sigma^2$, one obtains
\[
\frac{\sum_{m\in\bZ} m^2 e^{-m^2/(2\sigma^2)}}{\sum_{m\in\bZ} e^{-m^2/(2\sigma^2)}} = 2\sigma^4\frac{\partial}{\partial(\sigma^2)}\log\Theta(\sigma^2) = \sigma^2\left(1 - 4\pi^2\sigma^2\frac{\sum_{k\in\bZ} k^2 e^{-2\pi^2\sigma^2 k^2}}{\sum_{k\in\bZ} e^{-2\pi^2\sigma^2 k^2}}\right).
\]
Put $\sigma^2 = \tau\Upsilon(b)$ and divide by $\tau$ to get~\eqref{eq:1.9}. Evaluating~\eqref{eq:1.9} at $\tau = 1$ and $b = b_c$, where $\Upsilon(b_c) = 2/\pi$, $2\pi^2\Upsilon(b_c) = 4\pi$, and $4\pi^2\Upsilon(b_c) = 8\pi$, yields~\eqref{eq:1.10} with numerical value $0.6365081781905168\ldots$ (terms with $|k| \ge 3$ contribute less than $10^{-45}$). Finally, for $\tau \ge 1$ the tail $\sum_{k\neq 0} k^2 e^{-2\pi^2\tau\Upsilon(b) k^2}$ is bounded by $2 e^{-2\pi^2\tau\Upsilon(b)}\sum_{k\ge 1} k^2 e^{-2\pi^2\Upsilon(b)(k^2 - 1)}$. Hence $\tau\sum_{k\neq 0} k^2 e^{-2\pi^2\tau\Upsilon(b) k^2} \to 0$ as $\tau \to \infty$, so $\lim_{\tau\to\infty}\Upsilon_\tau^{\tw}(b) = \Upsilon(b)$ for all $b \ge b_c$.
\end{proof}

\section{Low-Temperature Power-Law Spin Asymptotics and Full Imaginary-GFF Spin-Field Limit}\label{sec:low-temp}

Fix any $b > b_c$, and set $a := a(b) > 8\pi$ (Corollary~\ref{cor:basic-upsilon}(3)), $\alpha := \sqrt{a}$, $\omega := 2\pi/\alpha$, $K(b) := \Upsilon(b) = a/(4\pi^2) > 2/\pi > 1/(4\pi)$, and $\eta(b) := 2\pi/a = (2\pi\Upsilon(b))^{-1} \in (0, 1/4)$.

\subsection{Center Magnetization Without Logarithmic Factor and Exact Two-Point Power Law}\label{subsec:mag-two-point}

\begin{lemma}[General-$a$ Center Ratio and Free-Box Shape Comparison]\label{lem:shape}
For every fixed $b > b_c$ (indeed every $b > 0$ with $a(b) > 0$):
\begin{enumerate}
\item For all integer sequences $n, n' \to \infty$ with $n'/n \to d \in (0, \infty)$, $\lim M_{n'}(b)/M_n(b) = d^{-\pi/a(b)} = d^{-\eta(b)/2}$.
\item With $R_D(0, 0)$ the regular part of the continuum Dirichlet Green kernel $G_D(z, w) = \frac{1}{2\pi}\log|z - w|^{-1} + R_D(z, w)$ on $D = (-1, 1)^2$ at the center,
\begin{equation}\label{eq:6.1}
\lim_{r\to\infty}\frac{C_b(r)}{M_r(b)^2} = c_{\shape}(b) := \exp\!\left(\frac{4\pi^2}{a(b)} R_D(0, 0)\right) \in (0, \infty).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
All physical-law inputs in~\cite[Lemma~2.4]{Ope26e} and~\cite[Proposition~3.1, Lemma~3.2]{Ope26b} carry through at any fixed $b > 0$ with symbolic height coefficient $a = a(b) > 0$. Indeed, both fixed-boundary and free-box Fourier current dualities~\cite[Lemma~2.1]{Ope26b},~\cite[Lemma~2.1]{Ope26d} and affine comparisons~\cite[Lemmas~2.2--2.3]{Ope26c} hold for every $b > 0$. The free, fractional-mean, mixed-pin, and separated-pin Gaussian limits~\cite[Theorems~2.4, 2.5, 3.1, 3.2]{Ope26c} require only $a(b) > 0$. Keeping all holes and separating collars at positive macroscopic radius in each mesh limit, both the fixed-domain magnetic sector limit $\lim_{\nu\to\infty}\Phi_{G_\nu(U)}^\tau = \exp(-M_U(\vartheta_0)/(2a))$ and annular gluing stability~\cite[Theorem~3.1, Proposition~4.1, Corollary~5.5]{Ope26d} hold with symbolic $a = a(b) > 0$.

For Part~(1), fix a rectilinear disk accuracy $\varepsilon > 0$, a macroscopic nest bound $\eta > 0$, an annular ratio $\lambda > 1$, and an initial radius $\varrho_0$. We place identical centered nests of depth $J = \max\{i : \varrho_i \le \eta\min(n, n')\}$ inside $G_{2n}$ and $G_{2n'}$~\cite[Lemma~2.4]{Ope26e},~\cite[Section~3.4]{Ope26b}. Pass to any subsequence along which $\varrho_J/n \to t \in [\eta\min(1, d)/\lambda, \eta\min(1, d)]$; then the scaled nest radius in $G_{2n'}$ converges to $t/d$. The free-exterior bound~\cite[(28)]{Ope26b} gives
\[
\limsup_{\nu\to\infty}\left|\log\Phi_{\cen, \nu}^{\ext}(t_\nu) + \frac{2\pi\log(1/t) + 4\pi^2 R_D(0, 0)}{2a}\right| \le C(\varepsilon + t).
\]
Now subtract the identical-nest factorizations~\cite[(16)]{Ope26b} for $G_{2n}$ and $G_{2n'}$. Both $\log N_J$ and $4\pi^2 R_D(0, 0)/(2a)$ drop out, leaving $\log M_{n'}(b) - \log M_n(b) = -\frac{\pi}{a}\log d + o(1)$ up to an arbitrarily small geometric error once one chooses $\varepsilon, \eta$ small, then $\lambda$ large, and finally $\varrho_0$ large (after taking the lattice limits). By subsequence compactness, the full limit follows.

For Part~(2), take any fixed macroscopic outer square $Q_{R_{\out}}$ and integer $r \ge 1$. By~\cite[(17)]{Ope26b}, $C_b(r)$ is bracketed as $\Phi_{R_{\out}, r}^{\pin} \le C_b(r) \le \Phi_{R_{\out}, r}^{\fr}$, where $\Phi_{R_{\out}, r}^{\pin}$ pins the outer rim $F_{R_{\out}}$ and $\Phi_{R_{\out}, r}^{\fr}$ leaves it free. Given $\delta > 0$, pick $R_{\out}$ large, then $\eta, \varepsilon > 0$ small, then $\lambda$ large, and finally $\varrho_0$ large, always taking all thermodynamic and mesh limits at fixed $(R_{\out}, P, \lambda, \varrho_0)$ first. Place identical nests of depth $J = \max\{i : \varrho_i \le \eta r\}$ around $0$ and $e_1$ (and around $0$ in $D$). Along any subsequence with $\varrho_J/r \to t \in [\eta/\lambda, \eta]$, the pair exterior bound~\cite[Lemma~3.2 and (29)]{Ope26b} applies to both $\star \in \{\fr, \pin\}$ (since the limiting regular pair energy vanishes as $R_{\out} \to \infty$):
\[
\limsup_{\nu\to\infty}\left|\log\Phi_{\pair, R_{\out}, \nu}^{\ext, \star}(t_\nu) + \frac{4\pi\log(1/t)}{2a}\right| \le \delta.
\]
From~\cite[(16), (28), and (29)]{Ope26b}, one obtains $\log\Phi_{R_{\out}, r}^\star = 2\log N_J - \frac{4\pi\log(1/t)}{2a} + O(\delta) + o(1)$ and $2\log M_r(b) = 2\log N_J - \frac{4\pi\log(1/t) + 8\pi^2 R_D(0, 0)}{2a} + O(\delta) + o(1)$. Subtracting the second expression from the first cancels both $2\log N_J$ and $-\frac{4\pi\log(1/t)}{2a}$, so $\limsup_{r\to\infty}|\log(C_b(r)/M_r(b)^2) - \frac{4\pi^2}{a} R_D(0, 0)| \le C\delta$. Letting $\delta \downarrow 0$ gives~\eqref{eq:6.1} (as in~\cite[(30)]{Ope26b}).
\end{proof}

Throughout Sections~\ref{sec:gapped} and~\ref{sec:low-temp}, a single cutoff prescription (the normalized face-difference cutoff $\chi_s(w_f)$ on $[-s, s]$ of~\cite[(35)--(40) and Theorem~4.6]{Ope26b}) and a single gapped no-cosine bulk prescription (the $(t^{\true}, R^{\gap})$ weak map of~\cite[Proposition~8.3]{Ope26f} omitting the cosine coordinate) are used at one fixed dyadic block ratio $L \ge 4$.

At fixed $b > b_c$ with $\alpha = \sqrt{a(b)} > \sqrt{8\pi}$, parameters are fixed in the exact order of~\cite[Section~4.5, (58)--(59)]{Ope26b} and~\cite[Section~7.3]{Ope26e}:
\begin{enumerate}
\item Fix interaction, connection, and collar radii and ordinary regulator reserves $1 - c_* < h_1 < h_* < 1/p_2$, $1 < p_1 < p_2$, reserving a slightly weaker block weight and stronger regulator for shifted and sector activities, and fix the analytic derivative radius $h_0$ and imaginary strip widths for this fixed $\alpha$ (taking $h_0 > 4 C\alpha$ so that the imaginary contour shift of amplitude $\alpha$ is admissible in~\cite[(4.26)]{Ope26f}, or the uniform shift $2\sqrt{8\pi}$ when $a(b) \ge 32\pi$ as in~\cite[Proposition~8.3]{Ope26f}).
\item Fix one dyadic step factor $L \ge 4$ large enough simultaneously that: (a) the gapped no-cosine bulk map~\cite[Proposition~8.3]{Ope26f} contracts every non-gradient mode (including all nonzero charges $|q| \ge 1$) with rate $\|C_k\| \le \theta < 1$, (b) the neutral and charged wall and defect contractions below hold with rate $\theta_1 < 1$, and (c) the marked insertion small-input constant in~\cite[(7.18)]{Ope26e} satisfies $C/L < \frac{1}{3} L^{-2/3}$.
\item Fix the block weights $A_w$ large enough that large-support linear contractions hold and $\delta_A < \frac{1}{3} L^{-2/3}$ in~\cite[(7.18)]{Ope26e}.
\item Fix a background activity tube radius $\rho > 0$ small enough that Proposition~\ref{prop:gapped-init} and Theorem~\ref{thm:gapped-decay} hold on $K = \{b\}$, that $C_L\rho < \frac{1}{3} L^{-2/3}$ in~\cite[(7.18)]{Ope26e}, and that the defect scalar drift satisfies $\varepsilon_2 < (\log L)/6$ in Lemma~\ref{lem:paired-squares}(2).
\item Fix the coloring period $q$, then a large dyadic isolation scale $R_0$ with $P_0 = R_0^5$ so that~\cite[Theorem~4.6]{Ope26b} gives entry norm strictly below $\rho_{\ent} \ll \rho$, and a finite large-field threshold $U_{\bigsub}$.
\end{enumerate}

For each large integer $j$, put $n_j := L^j/2$, $M := 2 n_j = L^j$, and $L M = 2 n_{j+1} = L^{j+1}$, select an admissible dyadic observation side $s(j) \asymp j^3$ with $m = q R_0 s(j) = L^{j_0(j)}$~\cite[(59)]{Ope26b} (so $j_0(j) = O_L(\log j)$), and set the exact integer stopping offset and terminal block count
\begin{equation}\label{eq:6.2}
j - h := \big\lceil \log_L(j^{1/10})\big\rceil \in \bZ_{>0}, \qquad D_j := L^{j - h} \in \big[j^{1/10},\, L j^{1/10}\big), \qquad v := L^h = \frac{M}{D_j}
\end{equation}
(matching~\cite[(8.1)--(8.2)]{Ope26e}). Thus $h = j - O_L(\log j)$ is an exact integer, and both concentric dual free squares $G_M$ and $G_{L M}$ have $O_L(D_j^2)$ terminal blocks at stop scale $v = L^h$.

\begin{lemma}[Unified Cutoff Entry, Gapped Bulk Decay, and Paired-Square Exponential Bounds at $b > b_c$]\label{lem:paired-squares}
Fix $b > b_c$ with true reference $a = a(b) > 8\pi$ and the parameter hierarchy above. For every sufficiently large $j$, the ordinary and marked cutoff entry of~\cite[Theorem~4.6(i)--(ii)]{Ope26b} at side $s(j) \asymp j^3$ and the paired-square local partition maps on $G_M$ and $G_{L M}$ using the gapped no-cosine bulk prescription of~\cite[Proposition~8.3]{Ope26f} hold through the exact integer stop $h$, and there exist $C_b < \infty$ and $\tilde{\vartheta}_b \in (0, 1)$ (depending only on $b$ and $L$) such that:
\begin{enumerate}
\item \emph{(Exponential decay of bulk, wall, and defect backgrounds.)} Letting $p_k := |t_k^{\true}| + \|R_k^{\gap}\|$ denote the unbalanced gapped plane activity norm, $w_k$ the ordinary wall norm, and $d_k$ the pierced defect norm at scale $L^k$,
\begin{equation}\label{eq:6.3}
p_h + w_h + d_h \le C_b\tilde{\vartheta}_b^j, \qquad \max_{Q\in \{M, L M\}}\Bigl(\|K_{h, Q}^0\| + \|K_{h, Q}^l\|\Bigr) \le C_b\tilde{\vartheta}_b^j.
\end{equation}
\item \emph{(Exact background scalar cancellation.)} Writing $P_Q^\nu := \prod_{k = j_0(j)}^{h-1}\prod_B(1 + a_{k, Q, B}^\nu)$ ($\nu \in \{0, l\}$, $Q \in \{M, L M\}$) for the extracted background scalar products, every factor $1 + a_{k, Q, B}^\nu$ is real and positive, the sector ratios agree identically between the two squares,
\begin{equation}\label{eq:6.4}
\frac{P_M^l}{P_M^0} = \frac{P_{L M}^l}{P_{L M}^0} =: \rho_j > 0,
\end{equation}
and $|\log\rho_j| \le \varepsilon_2 j$ for a chosen constant $\varepsilon_2 \in (0, (\log L)/6)$.
\item \emph{(Common marked scalar and exponentially small residual insertion.)} Integrating the compulsory entry insertion $I_{j_0(j), Q} = J_{G_Q, m}$ through step $h$ gives the exact identity
\begin{equation}\label{eq:6.5}
\bE_{j_0(j):h}\bigl\{I_{j_0(j)}(K_{j_0(j), Q}^l, I_{j_0(j), Q}; \phi)\bigr\} = P_Q^l\Bigl\{\sigma_j Z_h(K_{h, Q}^l; \phi) + I_h(K_{h, Q}^l, I_{h, Q}; \phi)\Bigr\} \qquad (Q \in \{M, L M\})
\end{equation}
with a single real scalar $\sigma_M = \sigma_{L M} =: \sigma_j$ common to both squares, and residual insertion norm
\begin{equation}\label{eq:6.6}
\|I_{h, Q}\| \le C_{R_0} s(j)^{C_{R_0}} L^{-2(h - j_0(j))/3} \qquad (Q \in \{M, L M\}).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Unified ordinary and marked cutoff entry at $a = a(b)$.} By Theorem~\ref{thm:moving-entry}(1) (at fixed $b > b_c$ and $a' = a(b)$, zero mismatch),~\cite[Theorem~4.6(i)--(ii)]{Ope26b} holds with the normalized face cutoff $\chi_{s(j)}$ of~\cite[(35)]{Ope26b} for all large $j$ (where $M/(s(j) P_0) \asymp L^j/j^3 \to \infty$). Specifically:
\begin{itemize}
\item \emph{Site-level large-field reserve:}~\cite[Lemma~4.4, (47) and (57)]{Ope26b} derive the uniform reserve directly from the Bessel transform $\exp(b(\cosh t - 1))$ and $\chi_{s(j)}$ (without any strengthened quadratic term); the deterministic unit-junction circulation $\sigma_z(\tau) \in \{0, 2\pi\}$ in~\cite[(56)]{Ope26b} has zero Hessian and adds at most $C\log(2 + s(j))$ once at the compulsory component.
\item \emph{Good-box and pinned-law limits:} Every physical-law input of~\cite[Propositions~2.2--2.3 and Sections~4.6--4.7, (72)--(79)]{Ope26b} holds at fixed $b > b_c$ with reference $a = a(b) > 8\pi$ by~\cite[Lemma~2.1]{Ope26a} and~\cite[Theorems~2.4, 2.5, 3.1, and~3.2]{Ope26c}.
\item \emph{Activities, compulsory region, and copy identities:} On both $G_M$ and $G_{L M}$,~\cite[Theorem~4.6(i)--(ii)]{Ope26b} yields plane activities $K_m^0$, centered square activities $K_{G_Q, m}^0$, unit-sector background activities $K_{G_Q, m}^l$, and compulsory marked activities $J_{G_Q, m}$ obeying
\[
\|K_m^0\|, \|K_{G_Q, m}^0\|, \|K_{G_Q, m}^l\| \le C e^{-c R_0} \le \rho_{\ent}, \qquad \|J_{G_Q, m}\| \le C_{R_0} s(j)^{C_{R_0}}
\]
(see~\cite[(60)]{Ope26b}), with $J_{G_Q, m}(X) = 0$ unless $C_{\star, m} \subset X$ for a fixed compulsory set $C_{\star, m}$ of at most $C_{R_0}$ entry blocks containing the full inflation of a square of side $O(P_0)$ around the center source~\cite[(61)]{Ope26b}, a single positive entry scalar $c_{G_Q, m}$ shared between the centered and unit sectors~\cite[(39)--(40)]{Ope26b}, and exact shift-good and central plane-unit copy identities~\cite[(62)--(63)]{Ope26b}.
\end{itemize}

\smallskip\noindent
\emph{Exact gapped bulk decay in $(t^{\true}, R^{\gap})$.} Because $K_m^0$ is the exact same~\cite[Theorem~4.6(i)]{Ope26b} initialization analyzed in Proposition~\ref{prop:gapped-init} and Theorem~\ref{thm:gapped-decay} (at $K = \{b\}$ and the same fixed $L$),~\eqref{eq:4.3} applies directly to this plane history and yields, for all $k \ge j_0(j)$,
\[
|u_k| + \|B_k\| \le |u_\infty| + |u_k - u_\infty| + \|B_k\| \le C_b\Bigl((\theta'')^{k - j_0(j)} + e^{-c_2 s(j)^{3/2}}\Bigr).
\]
In the one-row gapped no-cosine scheme~\cite[Proposition~8.3]{Ope26f} (where $z$ is omitted and every nonzero charge $|q| \ge 1$ stays inside $R^{\gap}$), the balanced gradient coordinate is the single-row series $T_k = t_k^{\true} + \sum_{r\ge k} P_r^t C_{r:k} R_k^{\gap}$ of~\cite[(8.17)]{Ope26f} (needing only $\|C_r\| \le \theta < 1$, with no restriction on $\lambda$ at large $a(b)$), and the pure-Gaussian curve~\cite[Lemma~10.3, (10.6)]{Ope26f} satisfies $u_k = (T_k^g)^{-1}(T_k) = T_k + O(T_k^2)$ and $B_k = R_k^{\gap} - R_k^g(u_k) = R_k^{\gap} + O(u_k^2)$ uniformly on the small tube. Inverting this bounded analytic change of coordinates yields
\begin{equation}\label{eq:6.7}
p_k := |t_k^{\true}| + \|R_k^{\gap}\| \le C_b'\Bigl((\theta'')^{k - j_0(j)} + e^{-c_2 s(j)^{3/2}}\Bigr) \qquad \forall\, k \ge j_0(j).
\end{equation}

\smallskip\noindent
\emph{Paired-square local maps, wall/defect contraction, and scalar identities.} On $G_M$ and $G_{L M}$, run the paired-square partition maps of~\cite[Section~7]{Ope26e} and~\cite[Lemma~6.2]{Ope26b} using the identical gapped no-cosine bulk prescription above on every small bulk-good ordinary input and every small shift-good pierced input:
\begin{itemize}
\item \emph{Bulk-good and shift-good inputs:} On small bulk-good ordinary supports (with $H_0$-block wall clearance), we use the gapped plane prescription: extract the neutral constant and the single gradient term $\frac{t}{2} e_{0B}(\phi)$, without extracting any fundamental cosine $c_{\alpha B}$. Now consider a small shift-good pierced support, whose enlarged source-free enclosing rectangle $R$ avoids the center unit~\cite[Lemma~4.2, p.~24 and pp.~70--72]{Ope26b},~\cite[p.~15]{Ope26e}. Pick an integral gauge $g_R$ with $\partial g_R = l$ on $R$ and define the single-valued real lift in reference-field units by $\lambda_{Q, R} := (v_Q + g_R)/\alpha$; then $\nabla\lambda_{Q, R} = \eta_l/\alpha$ everywhere on $R$ with no branch cut. On any connected overlap of two such rectangles, the two gauges differ by an integer multiple of $2\pi$, so the lifts differ by an integer multiple of $\omega = 2\pi/\alpha$. By common-shift $\omega$-periodicity, the translated activities match cleanly across overlaps. We use the translated untwisted expectation and the translated fine-site gradient $\frac{t}{2} e_{0B}(\phi + \lambda_{Q, R})$, keeping its zero-field value inside the interaction and extracting the same untwisted field-independent scalar. On every fine collar, the scaled derivative estimate $m'|\nabla\lambda_{Q, R}| + (m')^2|\nabla^2\lambda_{Q, R}| \le C$ is absorbed by the fixed norm reserves~\cite[Section~7.2]{Ope26e}. By finite-range shell covariance copying and induction via~\cite[Proposition~4.8]{Ope26f}, shift-good pierced activities agree with translated ordinary activities, while central interior pierced activities agree with the plane centered-unit prescription shifted by $\gamma_Q = (v_Q - v_\infty)/\alpha$~\cite[(147)]{Ope26b}.
\item \emph{Wall inputs~\cite[Section~7.1]{Ope26e}:} On small ordinary wall inputs, we extract only the neutral constant. By evenness in $\phi$,~\cite[Lemma~4.5]{Ope26f} gives neutral point gain $C L^{-2}$; summing over $O_H(L)$ fine placements along a wall (and $O_H(1)$ at a corner) leaves $O_H(L^{-1})$. For nonzero charges $q \neq 0$, the free-wall reflected binary shell estimate~\cite[(7.9)]{Ope26e} supplies $\Gamma(x, x) \ge \frac{\log L}{2\pi} - C$ and $\|\Gamma(\cdot, x) - \Gamma(x, x)\|_{m', X} \le C$ uniformly in $L$. Applying the charge-contour bound~\cite[(4.26)]{Ope26f} with shift amplitude $\alpha = \sqrt{a(b)}$ (or uniform shift $2\sqrt{8\pi}$ when $a(b) \ge 32\pi$,~\cite[Proposition~8.3]{Ope26f}) gives point gain $C(a) L^{-a/(4\pi)}$ (or $C L^{-4}$), which is smaller than $L^{-2}$ because $a/(4\pi) > 2$; summing over $O_H(L)$ placements gives $O_{H, a}(L^{-1})$. Large wall inputs contract via $A_w$, and plane inputs reaching a wall output contribute $C_L p_k$. Thus~\cite[(7.10)]{Ope26e} holds:
\[
w_{k+1} \le \theta_1 w_k + C_L p_k + C_L(w_k + p_k)^2 \qquad (\theta_1 < 1).
\]
\item \emph{Defect inputs~\cite[Section~7.2]{Ope26e}:} Small defect inputs lie within $O_H(L^k)$ of the center mark (deep in the interior, since $L^k \le v/L = M/(D_j L) \ll M$) and extract only the plane centered-unit neutral constant $c_Q(F_Q) = \bE(F_Q)_0(\zeta - \gamma_Q)$~\cite[(7.11)]{Ope26e}. Even without evenness,~\cite[Lemma~4.5]{Ope26f} and~\cite[(7.12)]{Ope26e} give neutral gain $C L^{-1}$, while the charged gain is $C(a) L^{-a/(4\pi)} \ll L^{-2}$, and only $O_H(1)$ fine placements occur at a coarse block near the mark. Large defect inputs contract via $A_w$, so
\[
d_{k+1} \le \theta_1 d_k + C_L(p_k + w_k) + C_L(p_k + w_k + d_k)^2.
\]
\item \emph{Exponential decay~\eqref{eq:6.3}:} Insert~\eqref{eq:6.7} into the $w_k$ and $d_k$ recursions and pick $\vartheta_* \in (\max(\theta_1, \theta''), 1)$. With entry norm at most $\rho_{\ent}$, discrete Duhamel induction gives
\begin{align*}
w_k &\le C_{b, 1}\bigl(\vartheta_*^{k - j_0(j)} + e^{-c_2 s(j)^{3/2}}\bigr), \\
d_k &\le C_{b, 2}\bigl((k - j_0(j) + 1)\vartheta_*^{k - j_0(j)} + e^{-c_2 s(j)^{3/2}}\bigr)
\end{align*}
for all $j_0(j) \le k \le h$. Since $h - j_0(j) = j - O_L(\log j)$ and $s(j)^{3/2} \asymp j^{9/2} \gg j$, any choice of $\tilde{\vartheta}_b \in (\vartheta_*, 1)$ gives~\eqref{eq:6.3}.
\item \emph{Background scalar cancellation~\eqref{eq:6.4}:} On every shift-good block, $a_{k, Q, B}^l = a_{k, Q, B}^0$. Hence any nonzero difference $a_{k, Q, B}^l - a_{k, Q, B}^0$ comes from small defect inputs at the $O_H(1)$ blocks within $O(L^{k+1})$ of the center mark~\cite[(149)--(153)]{Ope26b}. By central plane-unit copying, both $a_{k, Q, B}^l$ and $a_{k, Q, B}^0$ at these interior blocks match the same plane constants in $Q = M$ and $Q = L M$, which gives~\eqref{eq:6.4}. Furthermore, $|a_{k, Q, B}^\nu| \le C(p_k + w_k + d_k) \le C\rho$ on the small tube~\cite[(151)]{Ope26b}, so shrinking $\rho$ after fixing $L$ guarantees $|\log\rho_j| \le \varepsilon_2 j$ for any given $\varepsilon_2 \in (0, (\log L)/6)$ (in fact $\sum_{k = j_0(j)}^{h-1} C_H(p_k + w_k + d_k)$ is uniformly $O_{L, b}(1)$ by~\eqref{eq:6.3}).
\item \emph{Marked insertion~\eqref{eq:6.5}--\eqref{eq:6.6}:} We extend the partition splitting algebra to $\bR[\varepsilon]/(\varepsilon^2)$ using degree-zero background localization and degree-one marked localization~\cite[Section~7.3, (7.16)--(7.17)]{Ope26e}. Each extracted marked constant $\beta_k$ is assigned to the coarse block containing the center mark, while the cumulative scalar $\sigma_k$ stays outside the linear insertion map $T_k(K)$ via $\sigma_{k+1} = \sigma_k + \beta_k$ and $I_{k+1} = T_k(K) I_k$. Every term in $\beta_k$ depends only on a small marked input and the interior background normalizer at the mark block, both of which coincide in $G_M$ and $G_{L M}$ by central copying; hence~\eqref{eq:6.5} holds with $\sigma_M = \sigma_{L M} =: \sigma_j$. By~\cite[(7.18)]{Ope26e}, $\|I_{k+1}\| \le (\frac{C}{L} + \delta_A + C_L\|K_k\|)\|I_k\| \le L^{-2/3}\|I_k\|$ without assuming $\|I_k\|$ is small. Iterating from $j_0(j)$ to $h$ with $\|I_{j_0(j), Q}\| \le C_{R_0} s(j)^{C_{R_0}}$ yields~\eqref{eq:6.6}.
\end{itemize}
\end{proof}

\begin{proposition}[Geometrically Summable Enlargement Ratio and Exact Center Magnetization]\label{prop:center-mag}
For every fixed $b > b_c$, there exists $\hat{\vartheta}_b \in (0, 1)$ such that for all sufficiently large $j$,
\begin{equation}\label{eq:6.8}
\log M_{n_{j+1}}(b) - \log M_{n_j}(b) = -\frac{\pi}{a(b)}\log L + O_{L, b}\big(\hat{\vartheta}_b^j\big).
\end{equation}
Consequently, there exists $A_{\XY}^{\magsub}(b) \in (0, \infty)$ such that $M_n(b) = A_{\XY}^{\magsub}(b)\, n^{-\eta(b)/2}(1 + o(1))$ along all integers $n \to \infty$.
\end{proposition}

\begin{proof}
Let $\widehat{M}_{Q/2}(b)$ denote the cutoff center magnetization ratio on $G_Q$ ($Q \in \{M, L M\}$) using the~\cite[(35)]{Ope26b} cutoff at side $s(j) \asymp j^3$, and put $E_Q := \|\eta_{l, Q}\|^2 = (2\pi)^2 G_{Q/2}(0, 0) > 0$~\cite[(8.13)]{Ope26e} and $H_Q := \exp(-E_Q/(2 a(b))) \in (0, 1]$. For $\varepsilon \in \{0, l\}$ and $Q \in \{M, L M\}$, let $Z_Q^\varepsilon := \bE_{*, Q} Z_h(K_{h, Q}^\varepsilon; \psi)$ and $J_Q := \bE_{*, Q} I_h(K_{h, Q}^l, I_{h, Q}; \psi)$ be the terminal Gaussian expectations at stop scale $v = L^h$~\cite[Section~8]{Ope26e}. Because $c_{G_Q, m}$ cancels between the two sectors of $G_Q$~\cite[(33), (39)--(40)]{Ope26b}, Lemma~\ref{lem:paired-squares}(2)--(3) gives~\cite[(8.7)]{Ope26e}
\begin{equation}\label{eq:6.9}
\widehat{M}_{Q/2}(b) = H_Q\rho_j\frac{\sigma_j Z_Q^l + J_Q}{Z_Q^0} \qquad (Q \in \{M, L M\}).
\end{equation}

Each factor in~\eqref{eq:6.9} is controlled via~\eqref{eq:6.3}:
\begin{enumerate}
\item \emph{Terminal partition expansion in each sector~\cite[Lemma~8.1, (8.3)--(8.6)]{Ope26e}:} Since the uniform terminal regulator bound $\bE_{*, Q}\prod_{a=1}^p G_h(X_a; \psi) \le C^{\sum |X_a|}$~\cite[(8.6)]{Ope26e} is independent of $D_j = M/v$, summing over the $O_L(D_j^2)$ terminal anchor blocks with~\eqref{eq:6.3} bounds the degree-$p$ term of $Z_Q^\varepsilon$ by $(C_{L, b} D_j^2\tilde{\vartheta}_b^j)^p$. As $D_j < L j^{1/10}$, $D_j^2\tilde{\vartheta}_b^j \to 0$ exponentially, yielding separately for each $Q \in \{M, L M\}$ and $\varepsilon \in \{0, l\}$
\begin{equation}\label{eq:6.10}
Z_Q^\varepsilon = 1 + O_{L, b}\big(D_j^2\tilde{\vartheta}_b^j\big) > 0, \qquad \log Z_Q^\varepsilon = O_{L, b}\big(D_j^2\tilde{\vartheta}_b^j\big), \qquad |J_Q| \le C_{L, b} D_j^2\|I_{h, Q}\|.
\end{equation}
(Unlike at $b = b_c$, where $\|K_{h, Q}^\varepsilon\| = O(j^{-1})$ required a four-term double-difference cancellation~\cite[Lemma~8.3]{Ope26e}, each $\log Z_Q^\varepsilon$ is exponentially small on its own.)
\item \emph{Lower bound on $M_{Q/2}(b)$, cutoff removal, positivity of $\sigma_j$, and removal of $J_Q$:} By Ginibre's monotonicity inequality for ferromagnetic XY spin correlations in $b$ together with~\cite[Lemma~2.4]{Ope26e} at $b = b_c$,
\[
M_n(b) \ge M_n(b_c) \ge c n^{-1/2} \qquad \forall\, n \ge 1,
\]
so $M_{Q/2}(b) \ge c' L^{-j/2}$ for $Q \in \{M, L M\}$. By~\cite[Lemma~4.4, (48)]{Ope26b}, removing the~\cite[(35)]{Ope26b} face cutoff shifts $M_{Q/2}(b)$ by at most $C|F(G_Q)| e^{-c s(j)^2} \le C L^{2j} e^{-c' j^6} \le C e^{-c'' j^6} \ll L^{-j/2} \le C M_{Q/2}(b)$, so $\widehat{M}_{Q/2}(b)/M_{Q/2}(b) = 1 + O(e^{-c'' j^6})$ and $\widehat{M}_{Q/2}(b) \ge \frac{1}{2} c' L^{-j/2}$ for large $j$. Combining~\eqref{eq:6.6},~\eqref{eq:6.10}, $H_Q \le 1$, $Z_Q^0 = 1 + o(1)$, $|\log\rho_j| \le \varepsilon_2 j$ with $\varepsilon_2 < (\log L)/6$, $j_0(j) = O_L(\log j)$, $j - h = O_L(\log j)$, $s(j) \asymp j^3$, and $D_j = O_L(j^{1/10})$ gives~\cite[(8.9)]{Ope26e}
\[
\left|H_Q\rho_j\frac{J_Q}{Z_Q^0}\right| \le \poly(j)\, e^{\varepsilon_2 j} L^{-2j/3} = \poly(j)\, L^{-(2/3 - \varepsilon_2/\log L) j}.
\]
Since $\frac{2}{3} - \frac{\varepsilon_2}{\log L} > \frac{1}{2}$, setting $c_3 := \frac{1}{2}(\frac{1}{6} - \frac{\varepsilon_2}{\log L})\log L > 0$ yields $|H_Q\rho_j J_Q / Z_Q^0| \le O(e^{-c_3 j})\widehat{M}_{Q/2}(b)$. Thus $H_Q\rho_j\sigma_j Z_Q^l / Z_Q^0 = \widehat{M}_{Q/2}(b)(1 + O(e^{-c_3 j})) > 0$; since $H_Q, \rho_j, Z_Q^l, Z_Q^0 > 0$, this forces $\sigma_j > 0$ and gives
\begin{equation}\label{eq:6.11}
\log M_{Q/2}(b) = -\frac{E_Q}{2 a(b)} + \log\rho_j + \log\sigma_j + \log Z_Q^l - \log Z_Q^0 + O\big(e^{-c_3 j}\big) \qquad (Q \in \{M, L M\}).
\end{equation}
\item \emph{Deterministic Green increment and telescoping:} Subtract~\eqref{eq:6.11} for $Q = M$ from the same identity for $Q = L M$; both $\log\rho_j$ and $\log\sigma_j$ drop out. We insert~\eqref{eq:6.10} together with the deterministic Green increment $E_{L M} - E_M = (2\pi)^2(G_{L n_j}(0, 0) - G_{n_j}(0, 0)) = 2\pi\log L + O_L(L^{-c_4 j})$ from~\cite[Lemma~8.4, (8.12)]{Ope26e}. Any fixed $\hat{\vartheta}_b \in (\max(\tilde{\vartheta}_b, L^{-c_4}, e^{-c_3}), 1)$ then satisfies~\eqref{eq:6.8}.
\end{enumerate}

Define $B_b(n) := \log M_n(b) + \frac{\pi}{a(b)}\log n$. By~\eqref{eq:6.8}, the differences $B_b(n_{j+1}) - B_b(n_j) = O_{L, b}(\hat{\vartheta}_b^j)$ are geometrically summable, so $B_b(n_j)$ converges to a finite limit $B_\infty(b) \in \bR$. For a general integer sequence $n \to \infty$, let $j(n)$ be the unique index with $n_{j(n)} \le n < n_{j(n)+1}$. Every subsequence of $n$ contains a further subsequence along which $n/n_{j(n)} \to d \in [1, L]$, and Lemma~\ref{lem:shape}(1) gives $B_b(n) - B_b(n_{j(n)}) \to 0$ along it. Thus $B_b(n) \to B_\infty(b)$ along all integers $n \to \infty$, and setting $A_{\XY}^{\magsub}(b) := e^{B_\infty(b)} \in (0, \infty)$ proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:low-temp}(1)--(3)]
Part~(1) is Proposition~\ref{prop:center-mag}. For Part~(2), combining Proposition~\ref{prop:center-mag} and Lemma~\ref{lem:shape}(2) gives
\[
\frac{C_b(r)}{r^{-\eta(b)}} = \frac{C_b(r)}{M_r(b)^2}\cdot\left(\frac{M_r(b)}{r^{-\eta(b)/2}}\right)^2 \longrightarrow c_{\shape}(b)\big(A_{\XY}^{\magsub}(b)\big)^2 =: B_{\XY}(b) \in (0, \infty).
\]
For Part~(3), by Theorem~\ref{thm:c1} and Section~\ref{subsec:large-b} ($\Upsilon(b) = b + O(1)$), $\eta(b) = (2\pi\Upsilon(b))^{-1}$ is $C^1$ and strictly decreasing on $(b_c, \infty)$ with $\eta(b) = (2\pi b)^{-1}(1 + O(b^{-1}))$ as $b \to \infty$. Expanding $\eta(b) = (2\pi\Upsilon(b))^{-1}$ around $\Upsilon(b_c) = 2/\pi$ via Theorem~\ref{thm:cusp-amp} yields
\[
\eta(b) = \frac{1}{4\bigl(1 + \frac{\pi}{2} C_{\NK}\sqrt{b - b_c} + o(\sqrt{b - b_c})\bigr)} = \frac{1}{4} - \frac{\pi}{8} C_{\NK}\sqrt{b - b_c} + o\!\left(\sqrt{b - b_c}\right),
\]
and multiplying by $A_{\XY}$ using Theorem~\ref{thm:amp-product} ($A_{\XY}\cdot C_{\NK} = 1$) gives~\eqref{eq:1.14}.
\end{proof}

\subsection{Full Imaginary-GFF Spin-Field Scaling Limit on All of \texorpdfstring{$(b_c, \infty)$}{(b\_c, infinity)}}\label{subsec:gmc}

For $x \in D_n^\circ$ and $\sigma \in \{-1, 1\}$, set $W_{b, n}^\sigma(x) := M_n(b)^{-1}\exp(\frac{G_n(x, x) - G_n(0, 0)}{2 K(b)}) e^{i\sigma\theta_x}$ and $S_{b, n}^\sigma(f) := n^{-2}\sum_{x\in D_n^\circ} f(x) W_{b, n}^\sigma(x)$ for $f \in C_c^\infty(D; \bC)$~\cite[(1.5)]{Ope26d}.

\begin{proposition}[Separated Multipoint Correlations and Integrable Two-Point Collision Bound]\label{prop:multipoint}
Fix $b > b_c$ and $K(b) = \Upsilon(b) > 2/\pi$.
\begin{enumerate}
\item For every $k \ge 1$, every $\sigma_1, \dots, \sigma_k \in \{-1, 1\}$, and every sequence $x_{1, n}, \dots, x_{k, n} \in D_n^\circ$ converging to pairwise distinct $z_1, \dots, z_k \in D$,
\begin{equation}\label{eq:6.12}
\lim_{n\to\infty}\bE_{n, b}^0\!\left[\prod_{i=1}^k W_{b, n}^{\sigma_i}(x_{i, n})\right] = \exp\!\left(-\frac{1}{K(b)}\sum_{1 \le i < j \le k}\sigma_i\sigma_j G_D(z_i, z_j)\right).
\end{equation}
\item For every compact $E \Subset D$, there exists $C_{E, b} < \infty$ such that for all $n \ge 1$, $x, y \in E \cap D_n^\circ$, and $\sigma, \tau \in \{-1, 1\}$,
\begin{equation}\label{eq:6.13}
0 \le \bE_{n, b}^0\big[W_{b, n}^\sigma(x) W_{b, n}^\tau(y)\big] \le C_{E, b}\big(|x - y| + n^{-1}\big)^{-1},
\end{equation}
and every finite product of $W_{b, n}^{\sigma_i}(x_i)$ has nonnegative expectation.
\end{enumerate}
\end{proposition}

\begin{proof}
Each step of~\cite[Sections~2--6]{Ope26d} works at any fixed $b > b_c$ with symbolic height coefficient $a = a(b) > 8\pi$. First, fixed-spin Fourier duality~\cite[Lemma~2.1]{Ope26d} and affine comparisons~\cite[Lemmas~2.7--2.8 and Corollary~2.9]{Ope26d} hold for every $b > 0$. Second, the planar Gaussian inputs~\cite[Theorems~2.3, 2.5, and~2.6]{Ope26d} are precisely~\cite[Theorems~2.4, 3.1, and~3.2]{Ope26c}, which require only $a(b) > 0$. Keeping all holes at positive macroscopic radius in each mesh limit, the planar sector limits, flat-pin decay, and annular gluing of~\cite[Sections~3--5]{Ope26d} depend on no other input. Consequently,~\cite[Lemmas~6.2--6.3, Proposition~6.4, Lemma~6.5, and Corollary~6.6]{Ope26d} give~\eqref{eq:6.12} upon putting $\frac{2\pi^2}{a(b)} = \frac{1}{2 K(b)}$, since the diagonal self-terms cancel in~\cite[(15)--(17)]{Ope26d}.

For~\eqref{eq:6.13}, each annular step in~\cite[Lemma~6.7]{Ope26d} carries decay ratio $\lambda^{-\pi/a(b)}$. Because $\frac{\pi}{a(b)} < \frac{1}{8} < \frac{1}{2}$, the decay is even slower than at criticality, leaving a wider margin above $\lambda^{-1/2}$ in~\cite[(18)--(20)]{Ope26d}. Hence~\cite[Lemma~6.7 and Proposition~6.8]{Ope26d} yield~\eqref{eq:6.13}, including coincident sites. Nonnegativity follows from the positive-weight current expansion.
\end{proof}

\begin{lemma}[Full-Integer Killed Green Diagonal Asymptotic]\label{lem:green-diag}
There exists a finite universal lattice constant $c_0 \in \bR$ such that, along all integers $m \to \infty$, the unscaled killed lattice Green function $G_m$ on $D_m^\circ$ satisfies
\begin{equation}\label{eq:6.14}
G_m(0, 0) = \frac{1}{2\pi}\log m + c_0 + o(1).
\end{equation}
\end{lemma}

\begin{proof}
Write $c(m) := G_m(0, 0) - \frac{1}{2\pi}\log m$. Along the geometric subsequence $n_j = L^j/2$,~\cite[Lemma~8.4, (8.14)]{Ope26e} gives $c(n_{j+1}) - c(n_j) = O_L(n_j^{-c_4})$ with $c_4 > 0$, so the limit $c_0 := \lim_{j\to\infty} c(n_j) \in \bR$ exists.

Now take any two integer sequences $m_k, n_k \to \infty$ with $m_k \ge n_k$ and $m_k/n_k \to d \in [1, \infty)$. Fix $r \in (0, 1/4)$, let $B_k(r) := \{v \in \bZ^2 : \|v\|_\infty \le \lfloor r n_k\rfloor\} \subset (-n_k, n_k)^2 \cap \bZ^2 \subset (-m_k, m_k)^2 \cap \bZ^2$, and set $u_k(v) := G_{m_k}(0, v) - G_{n_k}(0, v)$ in common lattice coordinates. On $B_k(r)^\circ$, both $G_{m_k}(0, \cdot)$ and $G_{n_k}(0, \cdot)$ have discrete Laplacian $\delta_{0, v}$, so their difference $u_k$ is discrete harmonic throughout $B_k(r)^\circ$, including at $v = 0$. On $\partial B_k(r)$, the scaled point $z_k = v/n_k$ lies on $\{z \in D : \|z\|_\infty = r\} + O(n_k^{-1})$ while $v/m_k = (n_k/m_k) z_k \to z/d$; both stay bounded away from $0$ and $\partial D$. By local uniform off-diagonal convergence of $G_n$ to $G_D$~\cite[Lemma~4.2]{Ope26f}, one has uniformly for $v \in \partial B_k(r)$ (with $z = v/n_k$)
\[
u_k(v) = G_D(0, z/d) - G_D(0, z) + o_{r, d}(1) = \frac{\log d}{2\pi} + \bigl(R_D(0, z/d) - R_D(0, z)\bigr) + o_{r, d}(1).
\]
By the discrete maximum principle on $B_k(r)$, $\limsup_{k\to\infty}|u_k(0) - \frac{\log d}{2\pi}| \le \sup_{\|z\|_\infty = r}|R_D(0, z/d) - R_D(0, z)|$. Letting $r \downarrow 0$ and using continuity of $R_D(0, \cdot)$ at $0$, one obtains $u_k(0) \to \frac{\log d}{2\pi}$, which says $c(m_k) - c(n_k) \to 0$. For an arbitrary sequence $m \to \infty$, pick $j(m)$ with $n_{j(m)} \le m < n_{j(m)+1}$ and apply this along any subsequence where $m/n_{j(m)} \to d \in [1, L]$. This shows $c(m) \to c_0$ and proves~\eqref{eq:6.14}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:low-temp}(4)]
By the Lee--Yang moment bound~\cite[Theorems~1 and~3, Remark~5]{NW19} (see also~\cite[Lemma~7.1]{Ope26d}), every ferromagnetic XY linear combination $W = \sum_x \lambda_x e^{i\theta_x}$ with $\lambda_x \ge 0$ satisfies $\|W\|_{L^p} \le C\sqrt{p}(\bE|W|^2)^{1/2}$ for all $p \ge 2$ and every $b > 0$. Since $K(b) = \Upsilon(b) > 2/\pi > 1/(4\pi)$, the full-variance imaginary Gaussian multiplicative chaos $V_{K(b), D}$ is well defined in $H_{\loc}^{-3}(D)$, and its mixed moments are obtained by integrating~\eqref{eq:6.12}~\cite{JSW20},~\cite[Lemma~7.2]{Ope26d} (with singularity exponent $\eta(b) < 1/4 < 2$, even deeper inside the $L^2$-subcritical range than at $b_c$).

We now follow~\cite[Section~7]{Ope26d}: combining~\eqref{eq:6.13} with the Lee--Yang bound gives~\cite[Lemma~7.3]{Ope26d}. Splitting $D^m$ into $\delta$-separated tuples and collision tubes yields convergence of all mixed smeared moments of $S_{b, n}$ to those of $V_{K(b), D}$~\cite[Proposition~7.4]{Ope26d}. Sub-Gaussian moment growth gives joint convergence on finite collections of complex test functions~\cite[Proposition~7.5]{Ope26d}, and localized $H^{-2}$ moment bounds yield full-sequence convergence $S_{b, n} \Rightarrow V_{K(b), D}$ in $H_{\loc}^{-3}(D)$~\cite[Proposition~7.6]{Ope26d}.

Finally, set $C_{\XY}^{\fld}(b) := e^{-c_0/(2\Upsilon(b))}\!/A_{\XY}^{\magsub}(b) \in (0, \infty)$. From Lemma~\ref{lem:green-diag},
\[
\exp\!\left(\frac{G_n(0, 0)}{2\Upsilon(b)}\right) = e^{c_0/(2\Upsilon(b))} n^{\eta(b)/2}\big(1 + o(1)\big)
\]
along all integers $n \to \infty$. Multiplying by Proposition~\ref{prop:center-mag} ($M_n(b) = A_{\XY}^{\magsub}(b) n^{-\eta(b)/2}(1 + o(1))$) shows that the deterministic ratio satisfies
\begin{equation}\label{eq:6.15}
\kappa_n(b) := C_{\XY}^{\fld}(b)\, M_n(b)\exp\!\left(\frac{G_n(0, 0)}{2\Upsilon(b)}\right) \longrightarrow 1 \qquad (n \to \infty).
\end{equation}
Because $S_{\XY, b, n} = \kappa_n(b) S_{b, n}$ for all $n \ge 1$, Slutsky's theorem implies $S_{\XY, b, n} \Rightarrow V_{\Upsilon(b), D}$ in $H_{\loc}^{-3}(D)$ along with convergence of all mixed smeared moments.
\end{proof}

\subsection{Completion of Theorem~\ref{thm:nk-jump}(2): Large-\texorpdfstring{$b$}{b} Asymptotic \texorpdfstring{$\Upsilon(b) = b + O(1)$}{Upsilon(b) = b + O(1)}}\label{subsec:large-b}

\begin{proof}[Proof of $\Upsilon(b) = b + O(1)$ as $b \to \infty$]
Fix any $b \ge b_0(\XY)$, where $b_0(\XY) < \infty$ is the threshold of~\cite[Theorem~7.6]{Ope26f}. Applying~\cite[Proposition~7.5 and Proof of Theorem~7.6, (7.21)]{Ope26f} to the single center source $k = 1$, $\varsigma_1 = +$, $x_1 = 0$ yields the positive one-point limit
\[
c_b^{-1} M_n(b)\exp\!\left(\frac{G_n(0, 0)}{2 K_{\XY}(b)}\right) = \bE_{n, b}^0\!\left[c_b^{-1} e^{G_n(0, 0)/(2 K_{\XY}(b))} e^{i\theta_0}\right] \longrightarrow 1 \qquad (n \to \infty),
\]
where $c_b \in (0, \infty)$ and $K_{\XY}(b) = \frac{b}{s + d_c^2/\mu}$ with $s + d_c^2/\mu = 1 + O(b^{-1})$~\cite[Proposition~7.3 and Theorem~7.6, (7.20)]{Ope26f}. Meanwhile,~\eqref{eq:6.15} (proved solely from Theorem~\ref{thm:gapped-decay} and Proposition~\ref{prop:center-mag}, without the large-$b$ asymptotic) gives $C_{\XY}^{\fld}(b)\, M_n(b)\exp(\frac{G_n(0, 0)}{2\Upsilon(b)}) \to 1$. Dividing these two positive limits eliminates $M_n(b)$ identically and yields
\[
c_b C_{\XY}^{\fld}(b)\exp\!\left(G_n(0, 0)\left(\frac{1}{2\Upsilon(b)} - \frac{1}{2 K_{\XY}(b)}\right)\right) \longrightarrow 1 \qquad (n \to \infty).
\]
Since $G_n(0, 0) = \frac{1}{2\pi}\log n + c_0 + o(1) \to +\infty$ by Lemma~\ref{lem:green-diag}, the left-hand side diverges or vanishes unless the coefficient of $G_n(0, 0)$ is zero. (Equivalently, dividing the separated two-point expectation by the product of the two one-point expectations in~\cite[(7.21)]{Ope26f} and~\eqref{eq:6.12} gives the normalization-independent limit $\exp(K^{-1} G_D(z, w))$ for both $K = K_{\XY}(b)$ and $K = \Upsilon(b)$.) Thus
\[
\Upsilon(b) = K_{\XY}(b) = \frac{b}{1 + O(b^{-1})} = b + O(1) \qquad (b \to \infty),
\]
completing the proof of Theorem~\ref{thm:nk-jump}.
\end{proof}

\section{Complete Counterpart for the Two-Dimensional Villain Model}\label{sec:villain}

\begin{proof}[Proof of Theorem~\ref{thm:villain}]
Periodizing the real Gaussian and integrating one Fourier coefficient yields the Fourier weights $\hat{v}_b(k) = (2\pi b)^{-1/2} e^{-k^2/(2b)}$ ($k \in \bZ$) of the Villain bond weight $v_b(\varphi) = \sum_{m\in\bZ} e^{-\frac{b}{2}(\varphi - 2\pi m)^2}$. Replacing $I_k(b)$ by $(2\pi b)^{-1/2} e^{-k^2/(2b)}$ in Lemma~\ref{lem:dir-duality} maps the two-dimensional nearest-neighbor Villain model at inverse temperature $b > 0$ identically to the nearest-neighbor discrete Gaussian height model ($J = J_{\nn}$, $v_{J_{\nn}}^2 = 1/4$, $-\Delta_{J_{\nn}} = \frac{1}{4} A$, $A_0 = -\Delta_{J_{\nn}}/v_{J_{\nn}}^2 = A$) at bare coupling
\begin{equation}\label{eq:7.1}
\beta := \pi^2 b, \qquad \kappa := \frac{\beta}{v_{J_{\nn}}^2} = 4\pi^2 b
\end{equation}
in the $2\pi$-scaled height normalization $h = 2\pi\tilde{h} \in 2\pi\bZ$~\cite[Section~1.2, (1.4), (1.17)]{Ope26f}. Index the finite-volume and thermodynamic discrete Gaussian stiffness coefficients $a_N^{\DG}(\kappa)$ and $a^{\DG}(\kappa)$ strictly as functions of $\kappa = 4\pi^2 b$, and extend~\cite[Theorem~1.1]{Ope26f} to all $\beta > 0$ by setting $\beta_{\eff}(J_{\nn}, \beta) := 0$ for $0 < \beta < \beta_c(J_{\nn})$ (with $\beta_{\eff}(J_{\nn}, \beta) = v_{J_{\nn}}^2 a^{\DG}(4\beta) = \frac{1}{4} a^{\DG}(4\beta)$ for $\beta \ge \beta_c(J_{\nn})$). By~\cite[Theorem~2]{Lam23}, $\xi_{\mathrm{Villain}}(b) = 2\,\xi_{\mathrm{Gauss}}(b)$ for every $b > 0$, so the Villain spin BKT threshold equals the discrete Gaussian height roughening threshold $\kappa_c := 4\pi^2 b_c^{\Vil} = 4\beta_c(J_{\nn})$~\cite[Corollary~3.9 and Proposition~3.10]{Ope26f}. By Lemma~\ref{lem:dir-duality}, for every $N \ge 2$ and every $b > 0$,
\begin{equation}\label{eq:7.2}
\Upsilon_{\Lambda_N}^{\Dir, \Vil}(b) = \frac{1}{4\pi^2} a_N^{\DG}(4\pi^2 b) \longrightarrow \frac{1}{4\pi^2} a^{\DG}(4\pi^2 b) = \frac{\beta_{\eff}(J_{\nn}, \pi^2 b)}{\pi^2} =: \Upsilon^{\Vil}(b).
\end{equation}

\smallskip\noindent
\textbf{1. Jump, $C^1$ regularity, strict increase, high-$b$ asymptotic, and square-root cusp.} By~\cite[Proposition~3.10 (3.34), Corollary~8.7 (8.29), Proposition~10.5 (10.9), and Corollary~10.12]{Ope26f}:
\begin{itemize}
\item $a^{\DG}(\kappa) = 0$ for $0 < \kappa < \kappa_c$ and $a^{\DG}(\kappa_c) = 8\pi$, giving $\Upsilon^{\Vil}(b) = 0$ for $0 < b < b_c^{\Vil}$ and $\Upsilon^{\Vil}(b_c^{\Vil}) = 2/\pi$;
\item $a^{\DG} \in C^1((\kappa_c, \infty))$, giving $\Upsilon^{\Vil} \in C^1((b_c^{\Vil}, \infty))$;
\item for all $\kappa_2 > \kappa_1 \ge \kappa_c$,~\cite[(3.34)]{Ope26f} yields $a^{\DG}(\kappa_1)^{-1} - a^{\DG}(\kappa_2)^{-1} \ge \kappa_1^{-1} - \kappa_2^{-1}$, which upon substituting $\kappa_i = 4\pi^2 b_i$ and $a^{\DG}(\kappa_i) = 4\pi^2\Upsilon^{\Vil}(b_i)$ gives $\Upsilon^{\Vil}(b_1)^{-1} - \Upsilon^{\Vil}(b_2)^{-1} \ge b_1^{-1} - b_2^{-1} > 0$ (the $4\pi^2$ factors cancel) and, upon differentiating on $(b_c^{\Vil}, \infty)$, $(\Upsilon^{\Vil})'(b) \ge \Upsilon^{\Vil}(b)^2/b^2 > 0$;
\item as $\kappa \to \infty$, $a^{\DG}(\kappa) = \kappa + O(e^{-c'\kappa})$~\cite[(8.29)]{Ope26f}, giving $\Upsilon^{\Vil}(b) = b + O(e^{-cb})$ as $b \to \infty$.
\end{itemize}

To derive the exact square-root cusp as $b \downarrow b_c^{\Vil}$, fix a dyadic step factor $L \ge 4$ and apply the cutoff-free local entry theorem~\cite[Theorem~9.1]{Ope26f} at $J = J_{\nn}$, $\kappa_h = \kappa_c$, and $a_h = a^{\DG}(\kappa_c) = 8\pi$. This gives a single fixed dyadic observation side $s$ ($m = q R s$), a fixed neighborhood $U \subset (0, \infty) \times \inter I$ of $(\kappa_c, 8\pi)$, and cutoff-free plane and compatible-torus entry activities $K_m(\kappa, 8\pi)$ with the reference held fixed at $a' = 8\pi$ (rather than moving along $(\kappa, a^{\DG}(\kappa))$ as in~\cite[Proposition~10.2]{Ope26f}). These activities are Banach-analytic in $\kappa$ on a fixed complex disk $|\kappa - \kappa_c| < r_0$ with all $\kappa$-derivatives bounded by~\cite[(9.5)]{Ope26f}. Work along the physical scale hierarchy $m_j := m L^j$ (reserving $u_j$ for the gradient coordinate) using the entry kernel without an independent microscopic piece~\cite[Lemma~8.1, p.~121]{Ope26f}. For $J = J_{\nn}$, $v_{J_{\nn}}^2 = 1/4$ and $Q = A/4$, hence $A_0 = A$ and $1 - Q/16 = 1 - A/64$; thus by~\cite[(9.11)]{Ope26f}, the entry-family covariances $C_{<m}^{\en} = A^{-1}(1 - P_m)$ and $\Gamma_{m_j}^{\en} = A^{-1}(P_{m_j} - P_{L m_j})$ coincide identically with those of~\cite[Lemma~5.3]{Ope26b} (where the proof of~\cite[(107) and (110)]{Ope26b} applies directly to $m_j = m L^j$ for fixed dyadic $m$ without needing $\log_L m \in \bZ$), giving
\begin{equation}\label{eq:7.3}
|H_j - H| + |b_j - b_*| \le C(1 + j)^{-2} \qquad (b_* = 2\log L,\ H = H_{\en} > 0).
\end{equation}

In the pure-Gaussian parity-resolved coordinates $(u_j, Z_j, B_{e, j}, B_{o, j})$ of~\cite[Lemma~10.3 (10.6) and Lemma~10.6 (10.13)--(10.16)]{Ope26f} at fixed reference $a' = 8\pi$ ($\lambda = 1$), put $x_j := b_* u_j$, $y_j := \sqrt{b_* H}\, Z_j$, and $W_j := (x_j, y_j)$. Along the critical trajectory $\kappa = \kappa_c$ (with $Z_j > 0$),~\cite[Lemmas~10.7--10.8, (10.18)--(10.19)]{Ope26f} show that $x_j, y_j \asymp j^{-1}$, $x_j/y_j \to 1$, and $\|B_j\| := \|B_{e, j}\| + \|B_{o, j}\| = O(j^{-2})$. Inserting~\eqref{eq:7.3} into~\cite[(10.13)--(10.14)]{Ope26f} gives
\[
x_{j+1} = x_j - y_j^2 + O(j^{-3}), \qquad y_{j+1} = y_j - x_j y_j + O(j^{-3}).
\]
Write $d_j := x_j - y_j$. Then $d_{j+1} = (1 + y_j) d_j + O(j^{-3})$. Because $y_j > 0$ and $d_m \to 0$ as $m \to \infty$, unrolling backwards gives $|d_j| \le C\sum_{r=j}^\infty r^{-3} = O(j^{-2})$. Plugging $x_j = y_j + O(j^{-2})$ into $y_{j+1} = y_j - y_j^2 + O(j^{-3})$ gives $y_{j+1}^{-1} - y_j^{-1} = 1 + O(j^{-1})$, and summing yields
\begin{equation}\label{eq:7.4}
W_j(\kappa_c) = \frac{(1, 1)}{j} + O\!\left(\frac{\log(2 + j)}{j^2}\right), \qquad \|B_j(\kappa_c)\| = O(j^{-2}).
\end{equation}

We now show that the critical temperature-response amplitude $P_{\DG}$ is finite and positive. Write $p_j := \partial_\kappa u_j(\kappa_c)$, $d_j' := \partial_\kappa Z_j(\kappa_c)$, $r_j := \partial_\kappa B_j(\kappa_c)$ (at fixed reference $a' = 8\pi$), and $V_j := \partial_\kappa W_j(\kappa_c) = (b_* p_j,\, \sqrt{b_* H}\, d_j')^\top$. By~\cite[Lemma~10.9, (10.23)]{Ope26f}, for all sufficiently large $j \ge j_1$ one has $p_j > 0$, $p_j \to \infty$, $d_j'/p_j \to -\frac{1}{2}\sqrt{b_*/H}$, and $\|r_j\| = o(p_j)$; in particular, $|V_j| \asymp p_j$ and $|V_{j+1}|/|V_j| \to 1$. Fix $\alpha \in (\theta_2, 1)$, where $\theta_2 \in (0, 1)$ is the remainder contraction factor in~\cite[(10.25)]{Ope26f}. Increase $j_1$ if necessary so that $|V_i| \le \alpha^{-1}|V_{i+1}|$ for all $i \ge j_1$, and thus $|V_i| \le \alpha^{-(j - i)}|V_j|$ for $j_1 \le i \le j$. Unrolling~\cite[(10.25)]{Ope26f} ($\|r_{i+1}\| \le \theta_2\|r_i\| + C Z_i|V_i|$ with $Z_i \asymp i^{-1}$) from $j_1$ to $j$ and splitting the sum at $m_j := \lfloor j/2\rfloor$, one obtains
\[
\|r_j\| \le \theta_2^{j - j_1}\|r_{j_1}\| + C|V_j|\sum_{i = j_1}^{m_j - 1} i^{-1}\theta_2^{j - 1 - i}\alpha^{-(j - i)} + \frac{2C}{j}|V_j|\sum_{i = m_j}^{j-1}\theta_2^{j - 1 - i}\alpha^{-(j - i)} = O\!\left(\frac{|V_j|}{j}\right),
\]
since $\theta_2/\alpha < 1$ and $|V_j| \to \infty$. Substituting~\eqref{eq:7.3},~\eqref{eq:7.4}, and $\|r_j\| = O(|V_j|/j)$ into the $\kappa$-derivative of~\cite[Lemma~10.6, (10.13)--(10.14)]{Ope26f} leads to the matrix recurrence
\begin{equation}\label{eq:7.5}
V_{j+1} = \left[I + \frac{1}{j}\begin{pmatrix} 0 & -2 \\ -1 & -1 \end{pmatrix} + O\!\left(\frac{\log j}{j^2}\right)\right] V_j.
\end{equation}
The matrix $\bigl(\begin{smallmatrix} 0 & -2 \\ -1 & -1 \end{smallmatrix}\bigr)$ has eigenvalues $+1$ and $-2$, with unstable eigenvector $q_u = (1, -\frac{1}{2})^\top$ and stable eigenvector $q_s = (1, 1)^\top$. Decompose $V_j = \xi_j q_u + \omega_j q_s$. From $d_j'/p_j \to -\frac{1}{2}\sqrt{b_*/H}$, it follows that $\xi_j > 0$ for large $j$ and $\omega_j/\xi_j \to 0$, so $|V_j| = O(\xi_j)$. Taking the inner product with $(\frac{2}{3}, -\frac{2}{3})$ annihilates $q_s$ and gives $\xi_{j+1} = (1 + \frac{1}{j} + O(\frac{\log j}{j^2}))\xi_j$. Therefore
\[
\frac{\xi_{j+1}/(j+1)}{\xi_j/j} = \frac{j}{j+1}\left(1 + \frac{1}{j} + O\!\left(\frac{\log j}{j^2}\right)\right) = 1 + O\!\left(\frac{\log j}{j^2}\right).
\]
Because $\sum_{j\ge 2} j^{-2}\log j < \infty$, the ratios converge to a finite positive limit $P_{\DG} \in (0, \infty)$:
\begin{equation}\label{eq:7.6}
\lim_{j\to\infty}\frac{V_j}{j} = P_{\DG}\, q_u, \qquad q_u = \big(1, -\tfrac{1}{2}\big)^\top.
\end{equation}

Now fix a small $\varepsilon > 0$, write $\delta := \sqrt{\varepsilon}$, and track the single cutoff-free analytic history initialized at $(\kappa_c + \varepsilon, 8\pi)$ via~\cite[Theorem~9.1]{Ope26f} (with fixed entry side $s$ and disk $|\kappa - \kappa_c| < r_0$ independent of $\varepsilon$). By~\cite[Proposition~10.2]{Ope26f}, one can place a slightly larger analytic tube around the critical plane and stopped-torus trajectory with positive clearance $\eta_{\cl} > 0$. Let $B < \infty$ bound the entry $\kappa$-derivative on $|\kappa - \kappa_c| \le r_0/2$~\cite[(9.5)]{Ope26f}, and let $M > 1$ bound the one-step derivative of both the plane map and the stopped-torus recursion throughout that larger tube.

Pick $r \in (0, r_0/2)$ with $B r < \eta_{\cl}$ and define the shrinking disk $|\kappa - \kappa_c| \le \rho_J := r M^{-J}$. By induction on $i = 0, 1, \dots, J$, every plane and stopped-torus iterate stays inside the larger tube at distance at most $B M^i|\kappa - \kappa_c| < \eta_{\cl}$ from the critical trajectory. Cauchy's estimate on $|\kappa - \kappa_c| \le \frac{1}{2}\rho_J$ therefore bounds the second $\kappa$-derivative of the $J$-th iterate (in both plane and stopped-torus coordinates) by $C\rho_J^{-2} \le C' M^{2J}$, just as in~\cite[Lemma~4.3, (4.20)]{Ope26a}. Choose $J := \lfloor c_*\log(1/\varepsilon)\rfloor$ with a fixed $c_* \in (0, (4\log M)^{-1})$. Then for all small $\varepsilon > 0$ one has $\varepsilon \le \frac{1}{2}\rho_J$ (since $\varepsilon M^J \le \varepsilon^{3/4} \to 0$) and Taylor remainder $\varepsilon^2 C' M^{2J} \le C'\varepsilon^{3/2} \ll \varepsilon$.

Along the critical trajectory $\kappa = \kappa_c$, the separate unbalanced torus remainder is $O(i^{-2})$ uniformly behind every later stop $h \ge i$ (by convolution against the squared copied singletons, which are $O(1/i)$). Its small coefficient in~\cite[(10.26)]{Ope26f} is $O(1/i)$, so its derivative forcing is $O(|V_i|/i) = O(1)$ by~\eqref{eq:7.6}. Meanwhile, differentiating the subtracted pure-Gaussian torus remainder $R_{i|h}^{\tor, g}(u_i)$ costs $O(|u_i|\,|p_i|) = O(1)$. The same split-sum recursion gives $\|\partial_\kappa B_{J|h}^{\tor}(\kappa_c)\| = O(1)$ uniformly in $h \ge J$. Applying Taylor's theorem at step $J$ together with~\eqref{eq:7.6} and $\|r_J\| = O(|V_J|/J) = O(1)$, one obtains
\[
W_J(\kappa_c + \varepsilon) - W_J(\kappa_c) = \varepsilon J\big(P_{\DG}\, q_u + o(1)\big), \qquad \|B_J(\kappa_c + \varepsilon) - B_J(\kappa_c)\| = O(\varepsilon),
\]
and $\|B_{J|h}^{\tor}(\kappa_c + \varepsilon) - B_{J|h}^{\tor}(\kappa_c)\| = O(\varepsilon)$ uniformly over every stop $h \ge J$ (hence $\|B_{J|h}^{\tor}(\kappa_c + \varepsilon)\| = O(J^{-2} + \varepsilon)$).

Because $J \asymp \log(1/\varepsilon) \ll \delta^{-1}$, one may run Proposition~\ref{prop:hyperbolic}(2)--(3) on this single cutoff-free history with $k_{\DG} := \sqrt{3 P_{\DG}} \in (0, \infty)$. We obtain the hyperbolic scaling limit $(x_j/\delta, y_j/\delta) \to (k_{\DG}\coth(k_{\DG} w), k_{\DG}\csch(k_{\DG} w))$ on compact $w = \delta j \in [w_0, W]$, and past $j_* = \lfloor W_0/\delta\rfloor$ the small-weighted Lyapunov contraction $M_{j+1} \le (1 - \frac{3}{4} k_{\DG}\delta) M_j$ holds for all $j \ge j_*$ all the way to $j \to \infty$ (there is no face cutoff and no finite horizon $J_{\max}$). Hence $M_j \to 0$ exponentially as $j \to \infty$. In particular, $u_j(\kappa_c + \varepsilon)$ converges to a limit $u_\infty(\kappa_c + \varepsilon)$ satisfying $|u_\infty(\kappa_c + \varepsilon) - \frac{k_{\DG}\delta}{2\log L}| \le \zeta_0\frac{k_{\DG}\delta}{2\log L}$ for every fixed $\zeta_0 \in (0, 1/16)$ and all small $\varepsilon > 0$, while~\eqref{eq:3.10} forces $\|B_{j|j}^{\tor}(\kappa_c + \varepsilon)\| \to 0$ as $j \to \infty$.

By the cutoff-free pure-Gaussian variance readout (Lemma~\ref{lem:torus-readout}(2) and~\cite[(100), (128)--(129)]{Ope26b}, with zero cutoff term) and the discrete Gaussian torus variance identity~\cite[Theorem~3.8]{Ope26f},
\[
a^{\DG}(\kappa_c + \varepsilon) = \lim_{j\to\infty}\frac{\Var_{\kappa_c + \varepsilon, n_j}^{\tor}(H_{n_j})}{g} = \frac{8\pi}{1 - u_\infty(\kappa_c + \varepsilon)} = 8\pi + \frac{4\pi\sqrt{3 P_{\DG}}}{\log L}\sqrt{\varepsilon} + o(\sqrt{\varepsilon}).
\]
Setting $\varepsilon = 4\pi^2(b - b_c^{\Vil})$ and dividing by $4\pi^2$ gives
\[
\Upsilon^{\Vil}(b) = \frac{2}{\pi} + C_{\NK}^{\Vil}\sqrt{b - b_c^{\Vil}} + o\!\left(\sqrt{b - b_c^{\Vil}}\right) \qquad (b \downarrow b_c^{\Vil}), \qquad C_{\NK}^{\Vil} := \frac{2\sqrt{3 P_{\DG}}}{\log L} \in (0, \infty).
\]
As the physical limit of $\Upsilon^{\Vil}(b)$, the constant $C_{\NK}^{\Vil}$ does not depend on the auxiliary choice of $L$.

\smallskip\noindent
\textbf{2. Prokof'ev--Svistunov--Hasenbusch twisted-torus jump.} The periodic Fourier duality~\eqref{eq:5.1}--\eqref{eq:5.2} holds for the Villain model with $(2\pi b)^{-1/2} e^{-k^2/(2b)}$ in place of $p_b(k)$. In the Villain twisted partition function
\[
Z_{L_1, L_2, b}^{\tw, \Vil}(\phi) = \int_{(\bR/2\pi\bZ)^{\bT_{L_1, L_2}^2}} \left(\prod_{e\parallel e_1}\sum_{k_e\in\bZ} e^{-\frac{b}{2}(\Delta\tilde{\theta}_e + \phi/L_1 + 2\pi k_e)^2}\right)\left(\prod_{e\parallel e_2}\sum_{k_e\in\bZ} e^{-\frac{b}{2}(\Delta\tilde{\theta}_e + 2\pi k_e)^2}\right)\prod_x \frac{d\tilde{\theta}_x}{2\pi},
\]
putting $\phi = i\lambda$ ($\lambda \in \bR$) gives $\operatorname{Re}(-\frac{b}{2}(\Delta\tilde{\theta}_e + 2\pi k_e + i\lambda/L_1)^2) = -\frac{b}{2}(\Delta\tilde{\theta}_e + 2\pi k_e)^2 + \frac{b\lambda^2}{2 L_1^2}$ on every horizontal bond. Summing over all $L_1 L_2$ horizontal bonds yields the sub-Gaussian MGF bound
\begin{equation}\label{eq:7.7}
\bE_{\bT_{L_1, L_2}^2, b}^{\Vil}\bigl[e^{-\lambda m_2}\bigr] \le \exp\!\left(\frac{b L_2}{2 L_1}\lambda^2\right) \qquad \forall\, \lambda \in \bR,\ L_1, L_2 \ge 2,
\end{equation}
and the symmetric bound holds for $m_1$. Thus $(m_1, m_2)$ is tight and $\{m_2^2\}$ is uniformly integrable along any sequence $L_1, L_2 \to \infty$ with $L_2/L_1 \to \tau$.

We now transfer Proposition~\ref{prop:torus-ratios} to the discrete Gaussian dual at $\kappa = 4\pi^2 b$:
\begin{itemize}
\item \emph{Upper bound for all $b > 0$:} In the proof of Proposition~\ref{prop:torus-ratios}, replace~\cite[Lemma~2.1]{Ope26a} by the discrete Gaussian affine/tilted comparison~\cite[Lemma~2.1]{Ope26f} and~\cite[Theorem~2.4]{Ope26c} by the free-rectangle discrete Gaussian limit~\cite[Theorem~2.2]{Ope26f} (valid for every $\kappa > 0$, including $a^{\DG}(\kappa) = 0$). On each cut edge $e^*$, the independent discrete Gaussian increment $J_{e^*} \in 2\pi\bZ$ (weight $\propto e^{-J_{e^*}^2/(2\kappa)}$) obeys $\log\bE[e^{w_{L, e^*} J_{e^*}}] \le \frac{\kappa}{2} w_{L, e^*}^2 = O(L_1^{-2})$ by symmetry and Gaussian comparison~\cite{RSD17},~\cite[Lemma~2.1]{Ope26f}. Hence the $O(M(L_1 + L_2))$ cut edges contribute $O(M\kappa/L_1) \to 0$. This gives~\eqref{eq:5.8}--\eqref{eq:5.9} for all $b > 0$, proving vanishing on $(0, b_c^{\Vil})$ and the matching upper bound for $b \ge b_c^{\Vil}$.
\item \emph{Matching lower bound for all $b \ge b_c^{\Vil}$:} Fix $\kappa = 4\pi^2 b \ge \kappa_c$, so $a^{\DG}(\kappa) = 4\pi^2\Upsilon^{\Vil}(b) \ge 8\pi > 0$. Although~\cite[p.~38]{Ope26f} states its observation convention for dyadic $s$, the arguments on~\cite[pp.~39--49]{Ope26f} (deterministic form approximation in Lemma~3.12, free-rectangle saturation and fractional mean via Theorems~2.2--2.3 and enclosure, local positive-width anchoring routes and coverings, and fixed box averages in (3.45)--(3.47) for hard-pin ratios) need no dyadic divisibility once macroscopic partitions are fixed, using coherent face rounding, the linear vertical pullback $\tau_L \to \tau$, and fixed positive pin separation. Therefore the planar free-component, mixed-boundary, real-Gaussian pin-determinant/locality, and separated hard-pin limits on every fixed cell-aligned geometry hold along arbitrary integer meshes $L_1, L_2 \to \infty$ with $L_2/L_1 \to \tau$.

Lemma~\ref{lem:cylinder} then transfers to zero-winding cylinders for the discrete Gaussian dual: use~\cite[Lemma~2.1, Theorem~2.2, and Proposition~3.13]{Ope26f} in Part~(1); use the direct lattice replica identity~\cite[(2.16)]{Ope26f} (without chain subdivision) and the $N_2$-th power of the discrete Gaussian increment characteristic function $(\bE_{\DG}[e^{i(q/N_2)\eta}])^{N_2} \in (0, 1]$ (which tends to $1$ for fixed $q$ by finite second moment) in place of the Bessel seam factor in Part~(2); and use the discrete Gaussian cable/band/separated-pin proof of~\cite[Propositions~3.13--3.16]{Ope26f} with the cylinder chart extension of Lemma~\ref{lem:cylinder}(3) in Part~(3). Running Stages~1 and~2 of Proposition~\ref{prop:torus-ratios} with widened patches $W_2, W_1$ in the iterated-limsup form of~\cite[(3.6)--(3.7)]{Ope26d} gives~\eqref{eq:5.7}, and hence~\eqref{eq:1.8}--\eqref{eq:1.10} for the Villain model.
\end{itemize}

\smallskip\noindent
\textbf{3. Full low-temperature spin asymptotics and imaginary-GFF scaling limit.} Fix $b > b_c^{\Vil}$, so $\kappa = 4\pi^2 b > \kappa_c$ and $a_{\Vil}(b) := a^{\DG}(4\pi^2 b) = 4\pi^2\Upsilon^{\Vil}(b) > 8\pi$, with $\eta_{\Vil}(b) := 2\pi/a_{\Vil}(b) = (2\pi\Upsilon^{\Vil}(b))^{-1} \in (0, 1/4)$. To keep the bulk and paired-square preparations matched, we use the single normalized cutoff preparation of~\cite[(35) and Theorem~4.6(i)--(ii)]{Ope26b} (endpoints $\pm s$, with one fixed dyadic step factor $L \ge 4$ large enough for both $L^{2 - a_{\Vil}(b)/(4\pi)} < 1$ and the paired-square local maps of~\cite[Proposition~7.1]{Ope26e} /~\cite[Lemma~6.2]{Ope26b}) together with the gapped no-cosine bulk prescription $(t^{\true}, R^{\gap})$ of~\cite[Proposition~8.3]{Ope26f} (matching Theorem~\ref{thm:gapped-decay} and Lemma~\ref{lem:paired-squares}). We apply this single prescription to both the bulk plane history and the paired magnetic squares $G_M, G_{L M}$ ($M = 2 n_j = L^j$, $s(j) \asymp j^3$, $D_j = L^{\lceil\log_L(j^{1/10})\rceil}$) of the discrete Gaussian dual at $\kappa = 4\pi^2 b$ and true reference $a' = a_{\Vil}(b) > 8\pi$:
\begin{itemize}
\item Every assumption of the single-temperature ordinary and marked cutoff entry~\cite[Theorem~4.6(i)--(ii)]{Ope26b} holds for the discrete Gaussian dual at $(\kappa, a_{\Vil}(b))$. Finite-volume affine comparisons and free-increment Gaussian domination follow from~\cite[Lemma~2.1]{Ope26f} (where the single-edge MGF $\bE[e^{t J_e}] \le e^{\frac{\kappa}{2} t^2}$ dominates the Bessel large-field reserve of~\cite[Lemma~4.4, (47)--(48)]{Ope26b} and gives the same cutoff error $O(n^C e^{-c s^2})$), while all fixed-temperature planar free, mixed-pin, separated-pin, and conditional guard-data limits come from~\cite[Theorems~2.2 and~3.8, Lemma~3.12, and Propositions~3.13--3.16]{Ope26f}.
\item Running the gapped bulk scheme of Theorem~\ref{thm:gapped-decay} and Lemma~\ref{lem:paired-squares} and matching cutoff histories pairwise against the discrete Gaussian torus variance limit $a^{\DG}(\kappa)$~\cite[Theorem~3.8]{Ope26f} at stops $n_{J_*(k)} = D_0 L^{J_*(k)}$ with $J_*(k) = j_0(k + 1) + \lfloor s_k^{3/2}\rfloor$ gives exponential bulk decay $|t_k^{\true}| + \|R_k^{\gap}\| \le C_b(\theta')^{k - j_0} + C_b e^{-c s^{3/2}}$ in the same $(t^{\true}, R^{\gap})$ prescription copied onto $G_M$ and $G_{L M}$.
\item Before the absolute-amplitude step, we run the identical-nest ratio proof of Lemma~\ref{lem:shape}(1) at fixed $\kappa = 4\pi^2 b > \kappa_c$ (using only the discrete Gaussian affine comparisons, mixed and separated pin limits, and planar sector limits above). That gives $M_{2n}^{\Vil}(b)/M_n^{\Vil}(b) \to 2^{-\pi/a_{\Vil}(b)} > 2^{-1/2}$ because $a_{\Vil}(b) > 8\pi > 2\pi$. Iterating from a large starting size and comparing each integer $n$ to its lower dyadic neighbor (with positivity $M_n^{\Vil}(b) > 0$) yields $M_n^{\Vil}(b) \ge c_b n^{-1/2}$ for all $n \ge 1$ directly at $b$, with no critical Villain magnetization lemma needed. Lemma~\ref{lem:shape}(2), Lemma~\ref{lem:paired-squares}, and Proposition~\ref{prop:center-mag} then carry over to the discrete Gaussian dual, giving finite positive constants $A_{\Vil}^{\magsub}(b), B_{\Vil}(b) \in (0, \infty)$ such that, along all integers $n, r \to \infty$,
\[
M_n^{\Vil}(b) = A_{\Vil}^{\magsub}(b)\, n^{-\eta_{\Vil}(b)/2}\big(1 + o(1)\big), \qquad C_b^{\Vil}(r) = B_{\Vil}(b)\, r^{-\eta_{\Vil}(b)}\big(1 + o(1)\big),
\]
along with $\eta_{\Vil}(b) = \frac{1}{4} - \frac{\pi}{8} C_{\NK}^{\Vil}\sqrt{b - b_c^{\Vil}} + o(\sqrt{b - b_c^{\Vil}})$ as $b \downarrow b_c^{\Vil}$ from Part~1.
\end{itemize}

Finally, put $C_{\Vil}^{\fld}(b) := e^{-c_0/(2\Upsilon^{\Vil}(b))}/A_{\Vil}^{\magsub}(b) \in (0, \infty)$ and define the Green-function-normalized Villain spin field on $D_n^\circ = (-1, 1)^2 \cap n^{-1}\bZ^2$ (with zero Dirichlet boundary angles on $\partial D_n$) by
\begin{equation}\label{eq:7.8}
S_{\Vil, b, n} := n^{-2}\sum_{x\in D_n^\circ} C_{\Vil}^{\fld}(b)\, e^{G_n(x, x)/(2\Upsilon^{\Vil}(b))}\, e^{i\theta_x}\delta_x.
\end{equation}
By Lemma~\ref{lem:green-diag}, $G_n(0, 0) = \frac{1}{2\pi}\log n + c_0 + o(1)$, so $\kappa_n^{\Vil}(b) := C_{\Vil}^{\fld}(b)\, M_n^{\Vil}(b)\, e^{G_n(0, 0)/(2\Upsilon^{\Vil}(b))} \to 1$ along all integers $n \to \infty$. Proposition~\ref{prop:multipoint} (separated multipoint correlations and the integrable two-point collision bound at $K = \Upsilon^{\Vil}(b) > 2/\pi > 1/(4\pi)$) transfers to the Villain / discrete Gaussian dual via~\cite[Lemma~2.1]{Ope26f} and the general-mesh integer-height proofs of~\cite[pp.~39--49]{Ope26f} (combining deterministic form approximation~\cite[Lemma~3.12]{Ope26f} with free saturation, local positive-width anchoring routes, and fixed box-average hard-pin ratios~\cite[(3.45)--(3.47)]{Ope26f} under coherent rounding and fixed positive pin separation).

Moreover,~\cite[Lemma~5.10]{Ope26f} (citing~\cite[Theorems~1 and~3, Remark~5, and Sections~4--5]{NW19}) gives the same Lee--Yang moment bound $\|W\|_{L^p} \le C\sqrt{p}(\bE|W|^2)^{1/2}$ for every finite Villain model with positive bond couplings and zero boundary angles. Repeating the proof of Theorem~\ref{thm:low-temp}(4), using~\cite[Lemmas~7.1--7.3 and Propositions~7.4--7.6]{Ope26d} and Slutsky's theorem with $\kappa_n^{\Vil}(b) \to 1$, yields full-sequence convergence $S_{\Vil, b, n} \Rightarrow V_{\Upsilon^{\Vil}(b), D}$ in $H_{\loc}^{-3}(D)$ together with all mixed smeared moments for every $b > b_c^{\Vil}$. This extends the Villain stiffness bridge $K_{\mathrm{Villain}}(b) = \beta_{\eff}(J_{\nn}, \pi^2 b)/\pi^2$ of~\cite[Theorem~1.3]{Ope26f} from $[b_0(\mathrm{Villain}), \infty)$ to the entire rough phase $(b_c^{\Vil}, \infty)$.
\end{proof}

\section{Discussion}\label{sec:discussion}

We close with three questions left open by Theorems~\ref{thm:nk-jump}--\ref{thm:villain}.

\begin{openquestion}[Higher Regularity and Real-Analyticity on $(b_c, \infty)$]\label{oq:analyticity}
By Theorems~\ref{thm:c1} and~\ref{thm:villain}(1), both $\Upsilon$ and $\Upsilon^{\Vil}$ are $C^1$ throughout the low-temperature phase. Are $\Upsilon(b)$ and $\Upsilon^{\Vil}(b)$ in $C^\infty$, or even real-analytic, on $(b_c, \infty)$ and $(b_c^{\Vil}, \infty)$? And do the non-universal prefactors $A_{\XY}^{\magsub}(b)$ and $B_{\XY}(b)$ in Theorem~\ref{thm:low-temp} enjoy the same regularity down to $b_c$?
\end{openquestion}

\begin{openquestion}[Cross-Transition Amplitude Product for the Villain Model]\label{oq:villain-amp}
For the cosine XY model, Theorem~\ref{thm:amp-product} gives $A_{\XY}\cdot C_{\NK} = 1$, while for the Villain model Theorem~\ref{thm:villain}(1) gives the cusp $\Upsilon^{\Vil}(b) = \frac{2}{\pi} + C_{\NK}^{\Vil}\sqrt{b - b_c^{\Vil}} + o(\sqrt{b - b_c^{\Vil}})$ with $C_{\NK}^{\Vil} = 2\sqrt{3 P_{\DG}}/\log L$. Does the high-temperature Villain correlation length satisfy $\lim_{b\uparrow b_c^{\Vil}}\sqrt{b_c^{\Vil} - b}\log \xi_{\mathrm{Villain}}(b) = 1/C_{\NK}^{\Vil}$? Can one also prove quantitative two-sided bounds on $C_{\NK}$ and $C_{\NK}^{\Vil}$?
\end{openquestion}

\begin{openquestion}[Non-Square Lattices and General Finite-Range Planar $O(2)$ Models]\label{oq:universality}
Do the universal jump $\Upsilon(b_c) = 2/\pi$, the square-root cusp with $A\cdot C_{\NK} = 1$, the twisted-torus jump~\eqref{eq:1.8}--\eqref{eq:1.10}, and the low-temperature imaginary-GMC scaling limit hold on triangular and hexagonal lattices, as well as for general finite-range ferromagnetic $O(2)$ spin models on $\bZ^2$?
\end{openquestion}

\section*{Acknowledgments}
We acknowledge correspondence with Jiwoon Park. This work was done overwhelmingly by AI models, under author's supervision and/or steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini.

\end{document}